\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=23pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx,graphicx,enumitem,xcolor,caption,fancyhdr,needspace}
\usepackage{titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref,bookmark}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\definecolor{Ink}{HTML}{142C40}
\definecolor{Teal}{HTML}{00675E}
\definecolor{Oxblood}{HTML}{973D23}
\definecolor{Slate}{HTML}{486177}
\definecolor{Paper}{HTML}{EDF6F4}
\hypersetup{colorlinks=true,linkcolor=Teal,citecolor=Teal,urlcolor=Teal,pdftitle={The Information Capacity of Autonomous Computation Under Persistent Noise},pdfauthor={Harjas Sandhu}}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{Teal}\leaders\hrule height\headrulewidth\hfill}}
\titleformat{\section}{\needspace{5\baselineskip}\sffamily\Large\bfseries\color{Ink}}{\color{Teal}\thesection}{0.7em}{}
\titleformat{\subsection}{\sffamily\large\bfseries\color{Teal}}{\thesubsection}{0.6em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{Ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{18pt plus 3pt}{7pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt}{2pt}
\titlespacing*{\paragraph}{0pt}{4pt}{0.55em}
\setlist{leftmargin=1.6em,topsep=3pt,partopsep=0pt,itemsep=2pt,parsep=1pt}
\newtheoremstyle{finding}{7pt}{6pt}{\normalfont}{}{\bfseries\color{Teal}}{.}{0.6em}{}
\theoremstyle{finding}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\EE}{\mathbb E}

\allowdisplaybreaks[1]
\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathcal R}
\newcommand{\CC}{\mathcal C}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\vlim}{\mathcal V_r}
\newcommand{\bn}{\operatorname{Bin}}
\newcommand{\gen}{\mathcal L}
\newcommand{\gain}{\Psi}
\newcommand{\rate}{\mathcal R}
\newcommand{\rnk}{\operatorname{rank}}
\newcommand{\ii}{\mathbf{1}}
\newcommand{\cut}{\mathcal C}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\UU}{\mathcal U}
\numberwithin{equation}{section}
\newcommand{\division}[2]{\clearpage\phantomsection\addcontentsline{toc}{part}{#1. #2}%
{\sffamily\bfseries\large\color{Teal}#1\quad #2\par}\vspace{-5pt}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The Information Capacity of Autonomous\\[2pt] Computation Under Persistent Noise\par}
\vspace{1.05em}
{\large Harjas Sandhu\par}
\vspace{0.35em}
The University of Queensland\\
\href{mailto:harjas.sandhu@student.uq.edu.au}{harjas.sandhu@student.uq.edu.au}
\end{center}
\vspace{0.55em}
\begin{center}
\textbf{Abstract}
\end{center}
\vspace{-0.25em}
\noindent
How much information can a finite machine keep in active use when every component, including the controller, is repeatedly overwritten? We consider autonomous local dynamics in three dimensions with independent unflagged uniform replacements at rate $\gamma$ and Poisson proposals of incidence at most $J$ per site. At fixed maximum support size $r$, optimizing over fixed finite alphabets, ranges and rules, we express the supremal information density as a limit of expected directed flows in finite contact networks. The same supremum holds for a single late read, simultaneous memory for $\exp(N^{1-o(1)})$ time and continuously readable programmed collision systems on a ring or square of side $k$ for $k$ layers in $k(\log k)^{1/3}(\log\log k)^{O(1)}$ time. A comparison with hidden null events gives an exponential converse. Overlapping path families sustain rank long enough for noisy processors to read and renew coded operands. Positive density is possible exactly when $\gamma<(r-1)J$. Optimizing also over finite $r$ gives $(J/(J+\gamma))^2$. The density counts both data and protected instructions. Repacking for a single public nonlinear reversible rule gives the same supremum entirely in data. Binary sites have zero late retrieval capacity when $2\gamma\ge(r-1)J$, even in part of the regime where larger letters support programmed computation. A linear deadline for the general ring remains open.

\section{Introduction}
A memory that can be read once, at the end of a long wait, might seem to need much less structure than a computer. The reader may know how to solve a large decoding problem. A computer must recover particular operands, choose what to do with them, and keep using the answers while its own machinery is failing. Even a signal saying that an update has finished must survive long enough for somebody to act on it.

Our question is how much of the available space each demand costs. Imagine drawing a wire for the lifetime of each stored symbol. A replacement cuts the wire. A joint operation lets information move between the participating wires. Counting paths gives a natural upper bound, but the paths are chosen with knowledge of the future. The principal result identifies the optimization in which this bound can be converted back into autonomous hardware. It builds on reliable cellular simulation~\cite{gacs86,gacs}, repair networks~\cite{dimakis,elishco} and finite-memory coding~\cite{finite}.
\clearpage
\section{From paths to reusable answers}
\paragraph{Two sites and one contact.}
Suppose the lower site is overwritten before the meeting and the upper one afterwards. The upper input can still reach the lower output. A controller that always keeps each symbol in place loses both inputs. Moving the meeting before both overwrites would leave no survivor, even though the event counts would be identical.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\draw[Ink,thick] (0,1)--(6.3,1) (6.7,1)--(9,1) (0,0)--(1.8,0) (2.2,0)--(9,0);
\draw[line width=3pt,Teal!25] (4.3,1)--(4.3,0);
\draw[Teal,very thick,->] (0,1)--(4.3,1)--(4.3,0)--(9,0);
\foreach \x/\y in {2/0,6.5/1}{\draw[thick,Oxblood] (\x-.09,\y-.12)--(\x+.09,\y+.12) (\x-.09,\y+.12)--(\x+.09,\y-.12);}
\node[left] at (0,1){$x$};\node[left] at (0,0){$y$};
\node[above,Teal] at (4.3,1){contact};
\node[below,Oxblood] at (2,0){reset};\node[above,Oxblood] at (6.5,1){reset};
\node[right,Teal] at (9,0){one path};
\end{tikzpicture}
\end{center}
A path does not tell the receiving site which symbol survived. More generally, a linear combination can preserve information if a reader knows all the replacements, yet become useless when their values are hidden. This distinction determines both halves of the proof.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,box/.style={draw=Teal!65,rounded corners=2pt,fill=Paper,align=center,minimum height=1.05cm,text width=4.05cm},path/.style={->,thick,Teal}]
\node[box] (a) {Finite contacts\\and broken wires};
\node[box,right=8mm of a] (b) {Overlapping paths\\preserve linear rank};
\node[box,right=8mm of b] (c) {Noisy processors\\read and renew stripes};
\node[box,below=10mm of c] (d) {Recursive correction\\and timing};
\node[box,below=10mm of b] (e) {Long memory or\\live computation};
\node[box,below=10mm of a] (f) {Recovery at one\\late instant};
\foreach \i/\j in {a/b,b/c,c/d,d/e,e/f}\draw[path](\i)--(\j);
\draw[->,thick,Oxblood,dashed](f)--node[right,font=\scriptsize]{converse}(a);
\end{tikzpicture}
\caption{Solid arrows construct a machine or weaken its task. The dashed arrow bounds recovery by testing a finite initial interval at a slightly higher break rate. The machine never sees the paths.}
\end{figure}

\paragraph{Why a rate margin matters.}
Slightly increasing the apparent replacement rate makes room for extra contacts after rescaling time. Their purpose is to connect paths selected on different time intervals. The extra contacts are useful in proportion to the duration times the rate margin. Hiding a small fraction of null events among true replacements costs only the duration times the \emph{square} of that margin. There is a range of durations in which the first quantity diverges and the second vanishes.

\paragraph{What fills the machine?}
On the ring each cell holds 15 register bits. An arbitrary permutation of their $2^{15}$ values costs so much to specify that the registers account for only $0.00338\%$ of the launch information. Does the equality survive when every bit credited to the computation is an operand? It does. With one public rule we can fit more cells in the same space. With two instructions chosen independently at each cell, $15/16$ of the information is data. In each case the next collision must consume the previous outputs, even if an outside reader could recompute them.

\paragraph{Why computation fits.}
A local processor can afford to decode a small stripe of its file. A larger array can afford to work on a few coded lanes while keeping the rest densely stored. An update changes so few lanes that two small banks of checks can identify either version of the full record throughout the write. There is a time cost for this reuse. The equality concerns space.
\clearpage
\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup
\clearpage
\section{The model and the capacity principle}\label{sec:law}

Fix $J,\gamma>0$ and an integer $r\ge2$. An ordinary contact can involve at most $r$ sites. A \emph{prototype} $G$ on $n$ sites assigns a nonnegative Poisson rate to each nonempty subset of size at most $r$. Sum the rates of all sets containing each site. The largest of these sums is $j(G)$ and must be at most $J$. The processes are independent. In addition, at each site make breaks at independent rate $g$.

Over time $[0,t]$ draw one forward wire at each site. At a contact make a common vertex on the participating wires. At a break terminate the current wire and start a new one without connecting them. Write $F_G(t,g)$ for the maximum number of paths between the two time faces that share no wire segment. They may use a common vertex. The wire segments, including those to the two faces, have capacity one. Put
\[
 f(t,g)=\sup_{G:\ j(G)\le J}\frac{\EE F_G(t,g)}{|G|},
 \qquad
 \vlim=\sup_{\delta>0}\inf_{t>0} f(t,\gamma(1+\delta)).
\]
Here $|G|=n$, allowed to be any finite positive size. There is no range restriction in this experiment. We will use a single finite prototype for each target below capacity. Its diameter after embedding may enter the hardware constants. The supremum comes \emph{inside} the long-time limit, as a fixed finite experiment eventually loses all paths. The function $f$ decreases weakly in both arguments by coupling.

\subsection{Physical assumptions and normalization}

Sites of a machine occupy distinct points of a finite subset of $\mathbb Z^3$. At site $i$ an independent Poisson process of rate $\gamma$ replaces the entire letter by a fresh uniform letter, with no flag. Letter sizes $q_i\le q$ are bounded by one fixed integer $q\ge2$. An ordinary proposal has a fixed support of size at most $r$ and bounded diameter. It uses only the letters there and independent fresh marks, with a fixed local rule. The incident proposal rate at each site is bounded by $J$, counting reads, refusals and writes. The supports and independent Poisson rates, including those used for thinning, are independent of all data. Static wiring is allowed, including size and position information, but cannot store a message or an answer. All persistent mutable fields suffer the same noise. No controller, event list or time signal is supplied during operation.

The launch encoder is independent of all subsequent tapes. Preparation and external snapshot decoding may be global. Neither may intervene during the run except for the separate choice test below. All logarithms are natural unless a base is indicated.

For $M_0$ possible messages on $N$ sites the density is
\[
                               \frac{\ln M_0}{N\ln q}.
\]
For families of machines use a lower limit. Take suprema in the nonnegative extended reals, assigning zero to an empty class. In particular, when the upper bound is zero, fixed alphabet and linear volume preclude even a family of the required computational jobs at vanishing density. Optimize over finite $q$, ranges and rule sets fixed before taking the size limit. Specifying an arbitrarily complex fixed table on a fixed number of letters is allowed. Neither the time to implement that primitive in another physical model nor the energy of a realization follows from this normalization.

Let $C_{\rm late}$ be the supremum for any unbounded sequence of sizes, with a single deterministic observation time tending to infinity, uniform messages and success bounded away from zero. The observer sees just the terminal letters. Allow a different decoder at each size. Let $C_{\rm mem}$ require storage for all sufficiently large sizes, with a single success event of probability $1-o(1)$ covering all messages and all instants up to a horizon
\begin{equation}
        \exp\big\{N\exp[-C\ln\ln N\cdot\ln\ln\ln N]\big\}        \label{eq:duration}
\end{equation}
for some fixed $C$. This uses a fixed instantaneous reader, without elapsed time.

\subsection{The programmed task}\label{sec:task}
On a ring of $k$ cells put three five-bit registers at each cell and supply an arbitrary permutation $p_i$ of their joint alphabet. Each layer applies the tables to the arriving registers and moves the three outputs by $-1,0,+1$ respectively. The program stays put. All $k^2$ collisions in $k$ layers must be performed. For example the reversible rule
\[
 (L,S,R)\longmapsto(R\oplus(L\wedge S),L,S)
\]
uses all five tracks of each operand. Its nonlinear outputs become inputs to later collisions. The tables need not agree even at neighboring cells.

Both registers and tables are encoded once at launch. Thus
\[
 \kappa=15+\log_2((2^{15})!),\qquad
 \log_2 M_0=k\kappa,\qquad \mathcal D=\frac{k\kappa}{N\log_2 q}.
\]
A program is protected information even if many of its entries are never consulted. The numerator counts it once. If we fix all programs publicly, only $15k$ bits of launch freedom remain. Scoring the very same physical system on registers alone would therefore multiply the displayed density by $15/\kappa$. Theorem~\ref{th:law} uses the full ensemble. \Cref{cor:library} changes the machine as well as the ensemble. The lookup implementing the interpretation of a table can be fixed, but the chosen table itself cannot be put in the wiring.

For $C_{\rm square}$ take a periodic square of side $k$, with four moving registers going to the axial neighbors and one stationary register. Fix positive bit widths with total $b_{\rm reg}$, use arbitrary permutations on the resulting alphabet, and replace $k\kappa$ in the numerator by $k^2(b_{\rm reg}+\log_2((2^{b_{\rm reg}})!))$. There are $k^3$ collisions. We also use $n$ for the side in the square construction.

\paragraph{What constitutes a successful job.}
View collisions as vertices of a directed acyclic graph. A snapshot must return a predecessor-closed set of completed collisions, the tables and all wire values crossing its boundary, including final outputs. An instantaneous decoder is a fixed rule for the design, independent of elapsed time, trajectory and message. There must be a causal, nondecreasing history of completed counts $C_i(t)$ recording each collision once. During publication the decoded counts $D_i(t)$ may satisfy $D_i(t)\le C_i(t)\le D_i(t)+1$. They agree at settled checkpoints. Each decoded cut must itself be correct. Later operations must physically use the calculated results. A reader that simply simulates from a stored launch would fail this condition.

Require this property from launch through a deterministic deadline, with the settled terminal answer present at that deadline. Use $N=O(k)$ sites on the ring and $O(k^2)$ on the square, for all sufficiently large $k$. The respective capacities $C_{\rm ring},C_{\rm square}$ use deadlines tending to infinity and bounded by
\begin{equation}
                 O\big(k(\log k)^{1/3}(\log\log k)^{c_*}\big)       \label{eq:time}
\end{equation}
for some fixed $c_*$. Success has probability $1-o(1)$ on one event for all launches and all observation times, including the two options below. This is a coupling on the same exogenous clocks and marks.

\paragraph{A continuation test.}
The autonomous run takes no further input. Also require a variant with a pause after the settled layer $\lfloor k/2\rfloor$. At a deterministic time after the settlement bound, deposit a repetition encoding of a single new bit once on dedicated noisy sites. Preparation up to the deposit is identical for both values. In the first resumed layer only, choice one applies a fixed Toffoli gate to three output bits at each site after the collision and before motion. Choice zero leaves the outputs alone. Following layers use the original program. Retain the choice with the resumed records. The input sites, copies and transfer operations are counted, with no additional term for the choice in $M_0$. The sole intervention writes no other sites. The construction uses $O(\log k\,(\log\log k)^{O(1)})$ copies and includes the pause and propagation in \eqref{eq:time}.

\begin{theorem}[A variational law]\label{th:law}
With the definitions above,
\[
 \boxed{\displaystyle
 C_{\rm late}=C_{\rm mem}=C_{\rm ring}=C_{\rm square}
 =\vlim
 =\lim_{\delta\downarrow0} f\big(\gamma^{-1}\delta^{-3/2},\gamma(1+\delta)\big).}
\]
More generally use any positive dimensionless duration $h(\delta)$ in place of $\delta^{-3/2}$ for which $\delta h(\delta)\to\infty$ and $\delta^2 h(\delta)\to0$. For fixed hardware and $\epsilon>0$, at density at least $\vlim+\epsilon$ the probability of recovering a uniform launch at a deterministic time tending to infinity is at most $e^{-cN}$ for all large $N$, for some $c>0$.
\end{theorem}

\begin{proposition}[A finite sufficient test]\label{prop:test}
Let $0<e<1/20$, $K=\lceil 100/e\rceil$. Suppose a finite $G$ with $j(G)\le J-\sigma$, $\sigma>0$, and a duration $2L$ satisfy
\[
        (\sigma/4)L\ \ge\ 1000 K/e^2,\qquad
        \EE F_G(2L,\gamma)/|G|>R+12e,\qquad R>0.
\]
Then density $R$ is realizable in all four senses of \cref{th:law}. Every $0<R<\vlim$ has a finite certificate of this form.
\end{proposition}

The test is strict in flow. Increasing $L$ slightly if necessary gives strictness also in duration by continuity. Sections~\ref{sec:converse} and~\ref{sec:glue} prove the two graph comparisons. The implementation in Appendices C--F is needed for the operational conclusion.

\subsection{Why the two formulas agree}

We first explain the proof given the finite test and converse below. Let $g=\gamma(1+\delta)$ and $\kappa=\gamma/g$. A prototype with incidence $J$ run for time $t$ at break rate $g$ has the same event order law as the prototype with all ordinary rates multiplied by $\kappa$ run for $t/\kappa$ at rate $\gamma$. This leaves $\sigma=J(1-\kappa)$. With $2L=h(\delta)/(\kappa\gamma)$, the product $(\sigma/4)L=(J/8\gamma)\delta h(\delta)$ tends to infinity. Thus any positive density strictly below the upper limit of the displayed finite experiments has a certificate. The same argument using a fixed $\delta>0$ and sufficiently large $t$ works for each $R<\vlim$. Conversely for each fixed $\delta_0>0$ and $\delta<\delta_0$,
\[
                  f(h(\delta)/\gamma,\gamma(1+\delta))
                           \ \ge\ \inf_t f(t,\gamma(1+\delta_0)).
\]
To conclude equality with $\vlim$ one must also bound the upper limit of the finite experiments by $\vlim$. The graph result of \cref{sec:glue} gives this directly. Apply it to any strict finite certificate with a little unused incidence. The resulting contact network still has incidence $<J$, and sustains the claimed flow for arbitrarily large finite times as its size grows. Rescale its rates and time to a slightly higher break rate, within $J$. Thus $\vlim\ge R$ for each such certificate. This avoids interchanging a supremum and the two limits.

Every constructed computational family gives a single late read by taking the autonomous version and inverting the final reversible map, with all programmed information retained. Alternatively, take the branch leaving the program unchanged. The encoded intervention on this branch is independent of the initial message and arrives after any fixed initial test interval. The intervention version thus obeys the same upper bound by \cref{lem:kl}. Storage gives a late read immediately. The converse in \cref{sec:converse} then proves the remaining inequalities.

For computable rate ratios the strict lower certificates can be searched by enumeration. The expectation at a finite $n,t$ is continuous in all the rates and the duration by Poisson coupling. One may slightly shrink the ordinary rates, rationally approximate, and take rational $L,e,\sigma$ using slack. For a given instance sum over ordered event types conditional on the total count, then bound the omitted Poisson probability using $0\le F\le n$. Very large graphs and very rare sequences can make this expensive. Enumeration from below does not supply convergence rates or a matching tractable upper search.
\section{What the variational value implies}\label{sec:bounds}
Write $\CC_r$ for the common value and put $\rho=J/(J+\gamma)$. For independent $X\sim\bn(r,p)$ and $Y\sim\bn(r,x)$ define
\begin{equation}
 \RR_r=\operatorname{area}\{(p,x)\in(0,1)^2:\EE\min(X,Y)>rpx/\rho\}.
 \label{eq:benchmark}
\end{equation}
Let $\pi_r$ be the largest solution in $[0,1]$ of $\pi=\rho(1-(1-\pi)^r)$.
\begin{theorem}[Capacity and contact size]\label{th:arity}
For every fixed $r\ge2$,
\[
 \RR_r\le\CC_r\le\min\{\pi_r^2,\ \rho^2-\sup_{v\ge0}d_r(v)\},
 \qquad \CC_r>0\ \Longleftrightarrow\ \gamma<(r-1)J ,
\]
where $d_r$ is the explicit cut saving in \eqref{eq:penalty}. For fixed $J,\gamma>0$,
\begin{equation}
 \sup_{2\le r<\infty}\CC_r=\rho^2,\qquad
 \CC_r=\rho^2-\frac{\rho(1-\rho)}r+o(1/r).
 \label{eq:sharp}
\end{equation}
The supremum over arities is strict at each finite arity. With only singleton proposals the capacity is zero.
\end{theorem}
\begin{proof}
Use the uniform experiment in \cref{th:uniform} with $\lambda=J$ and replacement rate $\gamma(1+\delta)$. At each fixed time the supremum over finite sizes dominates the limiting plateau by monotonicity in time. Thus its infimum does too. Let $\delta$ decrease to zero and use continuity in \cref{def:root}. At $\delta=0$ the integral there is exactly \eqref{eq:benchmark}, by taking vertical sections. The upper estimates use an interior cut even for a reader given the tape (\cref{sec:tree,th:penalty}). Concavity gives $\pi_r<\rho$ and positivity exactly at $r\rho>1$, the same condition as for the area. The expansions follow by \cref{lem:limit}. The same squeeze gives the same threshold and leading correction for a late reader with all exogenous tapes.
\end{proof}

\subsection{How much of the capacity can be data?}

\begin{corollary}[Public libraries and register density]\label{cor:library}
Fix either geometry of \cref{sec:task}, and let $b_{\rm reg}$ be the register width per cell, equal to 15 on the ring. Fix for all sizes a public library of $L\ge1$ distinct permutations of the cell alphabet. Each cell independently admits every register string and every library index at launch. Its instruction stays there for the whole job and must be recoverable at every cut. With all the timing, physical use and continuation requirements unchanged, the suprema of joint density and of density credited to registers alone are respectively
\[
                 \CC_r,\qquad
                 \frac{b_{\rm reg}}{b_{\rm reg}+\log_2 L}\,\CC_r .
\]
In particular $L=1$ gives the full value in data, and $L=2$ on the ring gives $15\CC_r/16$ in data with one independently programmable bit per cell.
\end{corollary}
\begin{proof}
Write $K$ for the number of cells. From the terminal cut read the instructions, undo the last motion, undo the extra gate if used in this layer and invert each selected permutation. Repeat down to the launch. On the autonomous run this is a late reader of $K(b_{\rm reg}+\log_2 L)$ bits, so \cref{th:law} bounds the joint density. The same argument works on any correct cut by reversing maximal completed vertices first. For the continuation variant one can also fix choice zero and use \cref{lem:kl} before the independent deposit. The register numerator is always $Kb_{\rm reg}$, giving the second upper bound even when only registers are credited.

For the lower bound use the finite test at any positive $R<\CC_r$. The grouped representation and its exact cost in \cref{sec:layout} apply directly to this library. The proof of \cref{sec:ring,sec:square} below implements the selected gates on moving values, including the resumed layer. Hence the same designs approach both bounds. The construction uses the space freed by shortening the instructions.
\end{proof}

\paragraph{An instruction with a visible downstream effect.}
For five-bit words let $f_0(X,Y)=X\wedge Y$ and $f_1(X,Y)=X\vee Y$ bitwise. Set
\[
 P_s(X,Y,Z)=(Z\oplus f_s(X,Y),X,Y),\qquad
 P_s^{-1}(U,V,W)=(V,W,U\oplus f_s(V,W)).
\]
Both maps $P_s$ are nonlinear since each first output bit contains a product. Start a three-cell ring with triples $(1,0,0),(0,0,0),(0,1,0)$ and indices $(s,0,0)$, using only the low bit. After the first collision and motion the triples are $(0,1,1),(0,0,0),(s,0,0)$. The second collision at cell two puts $s$ in its stationary register. The third sends it right, giving cell zero the third register $s$ after motion. Thus an instruction matters beyond the cell that chose it. This example uses three ordinary layers.

On the square take five five-bit words in west, stationary, east, north and south order. One pair of rules is
\[
 (X,Y,Z,U,V)\longmapsto
 (Z\oplus f_s(X,Y)\oplus(U\wedge V),X,Y,V,U).
\]
The last four outputs recover the operands of both Boolean functions, so the first recovers $Z$. Fixing $s=0$ everywhere gives a concrete data-only job in either geometry.

\subsection{The cost of finite contacts}
\paragraph{Two races.}
For a symbol to matter across a midtime, the nearest event on its left should be an ordinary proposal, and likewise on its right. Otherwise its value is already independent of the message or it is about to disappear unseen. The two races explain the square of $\rho$. Many paths trying to use the same contact face an additional restriction. The first correction in \eqref{eq:sharp} measures that competition.

\paragraph{An explicit comparison at arity two.}
For $\alpha=\gamma/J<1$, the uniform rate is $1-\alpha+\alpha\ln\alpha$. The pair cut in \cref{th:cut} gives the upper bound $1-\alpha-\alpha\ln((1+\alpha)/(2\alpha))$. At $\alpha=1/4$ this brackets the capacity between $0.4034$ and $0.5210$ after outward rounding. Allowing arbitrarily large finite contacts gives $0.64$. The area formula evaluates a particular design. The variational formula optimizes over all finite designs.

\paragraph{Which designs could do better?}
If repeated partners are rare, uniform mixing already gives a sharp comparison. For a duration $T$, let $\eta_{ij}$ be the integrated incidence of proposals touching both $i$ and $j$. If $n^{-1}\sum_{i<j}\eta_{ij}^2\to0$, even deterministic changes of the rates cannot improve the limiting expected flow at fixed $T$ over full uniform contacts. Full designs attain the comparison. Theorems~\ref{th:compare} and~\ref{th:growing} give the duration qualifications. In particular, a strict improvement at growing times requires recurrent pairs in every sufficiently long fixed window. This condition does not establish that any such improvement is possible.

\subsection{Entropy inside a reliable computation}\label{sec:entropy}
The two races also restrict what a nearly optimal machine can look like between launch and readout. The following statement needs no assumption about the energy of an update.

\begin{proposition}[Interior entropy]\label{prop:entropy}
Consider a run without intervention. Let $M$ be a uniform launch of entropy $h$ nats, recovered at deterministic time $T$ with error probability $\epsilon$. Write $X_t$ for the complete state, $a_i=\ln q_i$, $A=\sum_i a_i$, $D_t=A-H(X_t\mid M)$ and $\rho_u=\rho+(1-\rho)e^{-(J+\gamma)u}$. At every deterministic $0<t<T$,
\begin{equation}\label{eq:entropy}
 \frac{[(1-\epsilon)h-\ln 2]_+}{\rho_{T-t}}\le D_t\le\rho_t A .
\end{equation}
Along a sequence with $N\to\infty$, if $J,\gamma$ stay fixed, $t,T-t\to\infty$, $\epsilon\to0$ and $h/(N\ln q)\to\rho^2$, then
\[
 \frac{A}{N\ln q}\to1,\qquad
 \frac{H(X_t\mid M)}{A}\to1-\rho,\qquad
 \frac{H(X_t)}{A}\to1-\rho+\rho^2 .
\]
\end{proposition}
\begin{proof}
Let $j_i$ be the ordinary incidence at $i$ and set
\[
 p_i(u)=1-\int_0^u\gamma e^{-(j_i+\gamma)v}\,dv\le\rho_u .
\]
This is the probability that the first incident event within duration $u$ is a proposal or there is no event. The same formula applies looking backwards. Fix a site order, suppress the time subscript on $X=X_t$, and put $d_i=a_i-H(X_i\mid M,X_{<i})$. Then $d_i\ge0$ and $\sum_i d_i=D_t$.

Expose the independent future tape. Keep the set $S$ of sites passing the forward test through $T$. All discarded symbols will be replaced before any use. Hence $X_S$ and the tape determine the final state. For each fixed set $s$,
\[
 I(M;X_s)\le\sum_{i\in s} a_i-H(X_s\mid M)\le\sum_{i\in s}d_i,
\]
since in the restricted chain fewer predecessors are conditioned upon. The tape is independent of $(M,X)$, so Fano's inequality and averaging give
\[
 [(1-\epsilon)h-\ln2]_+\le\EE_S I(M;X_S)\le
 \sum_i p_i(T-t)d_i\le\rho_{T-t}D_t .
\]
Here the average uses the fixed-set information for each possible set. No factorization of the mask law is needed.

Now condition only on event times and supports up to $t$, including which events are replacements, leaving their fresh letters hidden. If the last event at $i$ is a replacement, this letter is uniform even given the message and all other current letters. There was no subsequent incident proposal, even a refused one. Dropping the schedule from the conditioning can only increase entropy. Thus
\[
 H(X_i\mid M,X_{-i})\ge(1-p_i(t))a_i,\qquad
 d_i\le p_i(t)a_i .
\]
Summing proves the upper bound. In fact the same proof bounds the Fano numerator by $\sum_i p_i(T-t)p_i(t)a_i$.

Under the limiting assumptions, $A\le N\ln q$ and \eqref{eq:entropy} force $A/(N\ln q)\to1$ and $D_t/A\to\rho$. By data processing and Fano, $h\ge I(M;X_t)\ge (1-\epsilon)h-\ln2$. Adding this information to the conditional entropy gives the last limit.
\end{proof}

There is little freedom in how the deficit is distributed. In every chain order $\sum_i|d_i-\rho a_i|=o(A)$, since $d_i\le\rho_t a_i$ and the total slack is $o(A)$. Also $\sum_i (J-j_i)a_i=o(A)$, by $D_t\le\sum_i p_i(t)a_i$ and the positive lower bound on the derivative of $j/(j+\gamma)$ on $[0,J]$. Convergence of $p_i(t)$ to that function is uniform.

By \cref{th:arity} this asymptotic regime requires varying the arity. For example, choose successive fixed designs at rates tending to $\rho^2$ and then sizes sufficiently large within each design for both error and rate loss to vanish. This is a necessary condition along such reliable runs. For positive average success alone we give two different strong converses, one sensitive to the alphabet below and one for the variational law in \cref{sec:converse}.
\subsection{A binary store versus a programmable ring}\label{sec:binary}

Even after charging the full alphabet, larger letters can give a strict advantage. There are two losses on a binary wire. The observer does not know whether its letter was replaced while the wire was idle. Whatever information survives that interval must still travel through other noisy wires.

\begin{corollary}[Alphabet separation]\label{cor:binary}
At $\gamma/J=1/4$ any binary machine of fixed finite arity has late retrieval density at most
\[
 \frac{16}{25}+\frac{\pi^2/30-13/25}{\ln 2}
       <0.364427 .
\]
At arity two the density is less than $0.256238$. With a sufficiently large fixed finite alphabet, pair proposals suffice for the two-instruction ring of \cref{cor:library} at register density strictly greater than $0.3782$, with all instructions also protected.

More generally, for $(r-1)J/2\le\gamma<(r-1)J$, binary late retrieval has zero capacity at arity $r$, whereas the two-instruction ring has positive register capacity with larger letters at the same arity.
\end{corollary}

The binary upper bounds count \emph{all} message bits and allow even one late read with positive average success. Both sides divide by $N\log_2 q$. A large letter puts many bits under one replacement and allows one proposal to process them jointly. Nothing here equates the cost of building or operating the two sorts of site.

We prove a finite-alphabet converse. Write $\pi_r(a)$ for the survival probability in \cref{sec:tree} with replacement rate $a$ in place of $\gamma$, and set
\[
 A_r(a)=1-(1-\pi_r(a))^r,\qquad
 \mathsf d_q(z)=\frac{1+(q-1)z}{q}\ln(1+(q-1)z)
       +\frac{(q-1)(1-z)}q\ln(1-z).
\]
Use $0\ln0=0$. For independent rate-$J$ exponentials $E_1,E_2$, let
\[
 B_q=\frac{\EE \mathsf d_q(e^{-\gamma(E_1+E_2)})}{\ln q}.
\]
\begin{theorem}[Hidden noise on idle wires]\label{th:idle}
With a fixed alphabet bound $q$, late retrieval density is at most
\begin{equation}\label{eq:idle}
       B_q\, A_r(\gamma)\, A_r((1+2/q)\gamma) .
\end{equation}
At any fixed positive excess, average success is exponentially small in $N$ for all sufficiently late observations. In particular $B_q<\rho^2$ for every fixed finite $q$.
\end{theorem}

\begin{proof}
We first prove an information bound on a fixed interval. We then show why even very small success probabilities force almost the full message entropy to cross such an interval on a suitable subcode.

\paragraph{The cut.}
Use an interval $[-b,b]$ starting at launch, with the time origin translated. Condition on the ordinary proposal times and supports, including every potential touch regardless of acceptance. On wire $i$ take the last touch before zero and the first after zero, truncating at the two faces. Call the distances $U_i,V_i$, the letter just after the left touch $X_i$ and the letter just before the right touch $Y_i$. Use the face letter at a truncation. Joint contacts have simultaneous inputs and simultaneous outputs. Distinct Poisson events have no ties almost surely.

The whole vector $X$ is independent of the intervening reset tapes conditional on the schedule and launch. Indeed one may stop updating each wire at its left endpoint while constructing $X$ in chronological order. No later event on the left can query a stopped wire. On the right, insert each $Y_i$ as the first input on its wire and process events chronologically, using fresh randomness after each wire's right endpoint. All inputs needed at a joint event are available. In particular no controller can transmit anything from a waiting wire. The channel across the cut is therefore a product, even for correlated inputs. Its factors are
\[
 K_z(x,\cdot)=z\delta_x+(1-z)U,\qquad z_i=e^{-\gamma(U_i+V_i)},
\]
with $z=z_i$ and $U$ uniform on the site's alphabet. No reset times, flags or letters inside these intervals have been revealed.

For a $k$-letter factor with $k\ge2$ the divergence of each row from uniform is $\mathsf d_k(z)$, so this is the capacity in nats, attained by uniform input. It increases with $z$ and with $k$, as seen by differentiating in $z$ to get
$(1-1/k)\ln((1+(k-1)z)/(1-z))$. Set $\mathsf d_1=0$ for a singleton. By strict convexity $\mathsf d_q(z)<z\ln q$ in the interior, which proves $B_q<\rho^2$. By subadditivity, even a selected set of outputs carries at most the sum of its individual capacities if the selection is fixed independently of the channel uses.

\paragraph{Which inputs can matter?}
Expose also the ordinary random marks and the entire reset tapes \emph{before} each left endpoint. Denote this information together with the schedule by $F$. It is independent of the message $M$. Let $L_i$ indicate a path from the left face to the left endpoint, through the contact there if present. When $L_i=0$, $X_i$ is fixed given $F$, by forward evaluation from the resets. For each fixed $F$ and set $S$ the conditional information satisfies
\[
             I(M;Y_S\mid F=f)\le\sum_{i\in S}L_i \mathsf d_q(z_i).
\]
Indeed condition on $X$ in the subtracted entropy and bound the first entropy by the sum of marginal entropies. A constant input gives zero difference.

\paragraph{Which outputs can matter?}
On the remaining right-hand graph work backwards from the full final state. We use the strong data processing method of Evans and Schulman~\cite{es} and the percolation recursion of Polyanskiy and Wu~\cite[Theorem 5]{pw}. A singleton letter carries zero information and may be dropped. For $2\le k\le q$, on a gap of length $v$ the $k$-state channel with $z=e^{-\gamma v}$ contracts mutual information by a factor at most
\[
       \frac{z^2}{z+2(1-z)/k}\ \le\ z^{1+2/k}
          \ \le\ e^{-a v},\qquad a=(1+2/q)\gamma .
\]
The first factor is the unrestricted Potts channel coefficient of Gu and Polyanskiy~\cite[Proposition 38]{gp}. The next inequality is weighted arithmetic--geometric mean.

Here is a verification of the needed upper estimate. Put $c=(1-z)/k$. For an interior probability vector $p$ and a tangent vector $u$ with $\sum u_i=0$,
\[
         \sum_i\frac{u_i^2}{zp_i+c}
            \le\frac1{z+2c}\sum_i\frac{u_i^2}{p_i}.
\]
After clearing the common factor it suffices that
$\sum_i u_i^2(1-2p_i)/(p_i(zp_i+c))\ge0$. Only an entry $p_1>1/2$ can give a negative term. For the others use $1-2p_i\ge2p_1-1$, $zp_i+c\le zp_1+c$ and $\sum_{i>1}u_i^2/p_i\ge u_1^2/(1-p_1)$. Integrating the Hessian of $\sum p_i\ln p_i$ on a segment, with output tangent $zu$, proves the relative entropy contraction, with boundary cases by limits. Average over conditional input laws against their marginal for mutual information. The same argument applies conditionally on side information independent of the fresh gap noise given the input.

At a contact replace any requested outputs by all its inputs, using data processing. On a requested gap with input $D$, output $D'$ and other current letters $C$, the chain rule gives, throughout at fixed $F$,
\[
 I(M;C,D')\le(1-e^{-av})I(M;C)+e^{-av}I(M;C,D).
\]
Use reverse topological order, so $C$ contains no descendant using that gap noise. Equivalently retain the gap independently with probability $e^{-av}$ and otherwise delete the request. Duplicate requests merge. Stop at $Y$, without applying this estimate on a crossing channel. Expanding these convex combinations bounds the final information by the mean information in $Y_S$ for the resulting random set $S$. These auxiliary coins are independent of the actual channel. Equivalently $R_i=\mathbf1_{\{i\in S\}}$ indicates a path from the right endpoint to the right face with fresh rate-$a$ breaks beyond the endpoint. Thus, for the state $Z$ at the right face,
\begin{equation}\label{eq:usable}
          I(M;Z)\le I(M;Z\mid F)\le\sum_i\EE[L_iR_i \mathsf d_q(z_i)].
\end{equation}

\paragraph{Two independent halves.}
At a given site, the two waits are independent capped exponentials of its incidence, with zero incidence giving the cap. Conditional on a first touch at distance $u<b$ and its support, the unexplored exterior in that direction has the original independent increments. From the contact at most $r$ wires start the exterior search. As in \cref{sec:tree}, domination by a branching process started with $r$ particles bounds its survival to distance $b-u$. The left search uses $\gamma$, the right search $a$. They are independent across the two halves for this one site. No independence across sites is used.

When both waits are at most $b/2$, bound each survival probability by its branching estimate for duration $b/2$. These bounds tend to $A_r(\gamma)$ and $A_r(a)$. Otherwise $\mathsf d_q(z_i)\le e^{-\gamma b/2}\ln q$. After removing the survival factors this way, we may bound the mean of $\mathsf d_q$ by using the smaller waits $\min(E_j,b)$. Letting $b$ grow proves the claimed bound for $I(M;Z)/(N\ln q)$ up to an error tending uniformly to zero. Fano's inequality suffices now for vanishing error.

\paragraph{From rare success to high information.}
We give the details because an information bound alone would lose a factor equal to the success probability. Fix $b$ first. Suppose along a subsequence success is $s_N=\exp(-o(N))$ at times beyond the right face. By the Markov property a deterministic decoder of $Z$ can do at least as well. For this decoder choose a deterministic launch state for each message maximizing its success. At least a fraction $s_N/2$ of messages have success at least $s_N/2$. Use a uniform message on that subset, losing $o(N)$ nats.

For each such message couple the ordinary run to a run conditioned on decoder success. This is the product-space coupling behind Marton's blowing-up argument~\cite{marton}. Assign every proposal process with its marks to one fixed site in its support and each reset process to its site. The $N$ resulting tapes are independent under the ordinary law. One may use independent uniform seeds for the local transition kernels, so these finite marked histories are standard Borel spaces and the conditional couplings exist. The conditioned law has relative entropy at most $\ln(2/s_N)$ from that law. In order, maximally couple each conditioned tape given its conditioned predecessors to the original marginal, using a fresh coupling given both pasts. The chain rule for divergence, Pinsker's inequality and Cauchy--Schwarz give expected number of unequal tapes at most
\[
                    \sqrt{N\ln(2/s_N)/2}=o(N).
\]

A changed tape may contain many events. Mark every site within one proposal range of any changed tape's site for the whole interval. Outside this set divergences propagate only along time-ordered paths of ordinary proposals in the original run. For a fixed integer $h$, the sites within $h$ further ranges of the marked set have expected count $o(N)$ by the fixed lattice range. Any other final disagreement requires a backward path of at least $h$ proposals. From a given site the expected number of such ordered prefixes is at most $(2bJr)^h/h!$, by integrating on the ordered simplex and counting at most $r$ input choices per touch. This bound uses the original marginal, even though the changed set is adaptive. Let $N$ tend to infinity and then $h$ to infinity. The expected Hamming distance of the two terminal states is $o(N)$.

The conditioned state $Z'$ decodes the message exactly. If the mean disagreement fraction is $\delta_N$, then
\[
 H(M\mid Z)\le H(Z'\mid Z)\le
 N\big[-\delta_N\ln\delta_N-(1-\delta_N)\ln(1-\delta_N)+\delta_N\ln q\big]=o(N)
\]
by encoding the mismatch indicators and changed letters. Thus the original channel on the subset carries at least $\ln M_0-o(N)$ nats. Choose $b$ so that the uniform error in \eqref{eq:usable} is smaller than half the fixed excess. This contradicts the information bound. Absence of any such subsequence proves exponential decay.
\end{proof}

\paragraph{A direct check without the exterior factors.}
For the bound $B_2$ alone one can even dispense with the lattice range. Condition just on the ordinary schedule. Set $S_0=\sum_i \mathsf d_{q_i}(z_i)$. Resampling the rate-$\lambda_e$ clock of a support changes this sum by at most $r\ln2$ and only if one copy has an event, of probability at most $4b\lambda_e$. Independent resampling and $\sum_e\lambda_e\le NJ$ give $\operatorname{Var} S_0=O_b(N)$. Given that schedule and $X$, compare $Y$ with independent fair bits on the binary wires, retaining singleton letters. On this marginal experiment the log likelihood increments under the true law are independent, with values $\ln(1\pm z_i)$ of probabilities $(1\pm z_i)/2$. Their sum has mean $S_0$ and variance $O(N)$ since $u\ln^2 u$ is bounded on $[0,2]$. Under the comparison law the downstream simulation is independent of the message. Splitting at $\EE S_0+\delta N$ and using Chebyshev gives success at most $o(1)+e^{\EE S_0+\delta N}/M_0$ for fixed $\delta>0$. The likelihood comparison uses neither intervening flags nor their values.

\begin{proof}[Proof of \cref{cor:binary}]
With $x=\gamma/J$, integrate $\mathsf d_2'(z)=\operatorname{atanh}z$ termwise from zero. All powers have nonnegative coefficients. Taking the two Laplace transforms by monotone convergence gives
\[
 B_2=\frac1{\ln2}\sum_{j\ge1}\frac1{2j(2j-1)(1+2jx)^2}.
\]
At $x=1/4$ the summand before normalization is
\[
 -\frac1{2j}+\frac{16}{25(2j-1)}+\frac9{50(j+2)}+\frac1{5(j+2)^2}.
\]
Writing $H_n=\sum_{i=1}^n1/i$, the first three terms summed to $n$ give $(16/25)(H_{2n}-H_n)-(9/50)H_2+o(1)$. The last gives $(\pi^2/6-5/4)/5$ in the limit. Adding and dividing by $\ln2$ gives the stated expression. Summing the original series through 512 terms leaves at most $2/(3\cdot512^3)$ before normalization. Indeed the summand is at most $2/j^4$. Using the first 16 terms of $\ln2=2\operatorname{atanh}(1/3)$ with the geometric tail bound gives $0.3644262<B_2<0.3644263$. For pairs $A_2(a)=1-(a/J)^2$ when $a<J$, so the two exterior factors give $45/64$. In contrast \cref{th:arity,cor:library} give a register supremum at least
\[
             \frac{15}{16}\left(\frac34-\frac{\ln2}{2}\right)
                     >0.3782122 .
\]
Choose a target strictly between $0.3782$ and this lower bound. Finally $A_r(2\gamma)=0$ at and above $2\gamma=(r-1)J$, while \cref{th:arity} gives positivity below $\gamma=(r-1)J$ with optimized finite alphabets.
\end{proof}
\section{Hidden replacements buy an activity margin}\label{sec:converse}

We need a converse at a \emph{slightly larger} break rate. A comparison of graph flows by just counting extra breaks would lose too much over a long experiment. We use the fact that an unmarked uniform replacement channel has full support.

\begin{lemma}[A finite comparison]\label{lem:kl}
Consider $M_0$ uniform messages, encoded independently of the subsequent tapes. Test an initial interval of length $t$ in the physical model. At a fixed later time let the average success probability of identifying the message be $s$. After the test, any further evolution and reading depend on the message only through the terminal state of the test. Put $g=\gamma(1+\delta)$ and $p=\delta/(1+\delta)$. For the proposal graph $G$ of this machine,
\begin{equation}
      s\ln M_0\ \le\ \EE F_G(t,g)\ln q + Ngt(q-1)p^2+\ln 2.    \label{eq:finite}
\end{equation}
In addition for any fixed $q,J,r,\gamma,\delta,t$ and $\epsilon>0$, if
\begin{equation}
  \frac{\ln M_0}{N}\ \ge\
         \frac{\EE F_G(t,g)}{N}\ln q + gt(q-1)p^2+\epsilon,     \label{eq:excess}
\end{equation}
then $s\le \exp(-c N)$ for all large $N$ with $c>0$ depending only on these constants.
\end{lemma}

\begin{proof}
Pool the actual replacement process with a fresh independent process of null operations of rate $\gamma\delta$ at each site. Reveal the pooled positions and times, hiding the identities. Independently at each mark on site $i$, the conditional output given the input $x$ has distribution
\[
    P_i(y\mid x)=p\,{\bf1}_{\{x=y\}}+(1-p)/q_i.
\]
For comparison replace every such output by $U_i$, uniform on the site's alphabet. Use the same rates in the two experiments. Call their joint laws $P$ and $P^0$, keeping the message, initialization coins, ordinary proposal graph and marks, pooled graph, every realized output letter and subsequent independent read coins. Keep no unobserved real-versus-null identity. The continuation and decoder may be combined into a randomized map out of the final state. The real apparatus has its prescribed law after averaging.

Given the graphs, in the comparison law fix all external randomness including the replacement values and initialization map. For a cut of the wire graph of size $F$, the $F$ letters on the cut determine all terminal letters. Indeed remove the cut and compute the part unreachable from the launch, in time order, with these letters treated as boundary inputs. All new starts at breaks are fixed. The integral max-flow min-cut theorem supplies a cut of size $F=F_G(t,g)$. Thus the conditional comparison probability of correct identification is at most $\min(1,q^F/M_0)$, also after averaging over the fixed randomness. Revealing the graph alone causes no dependence on the uniform message.

On the same fixed graphs the conditional relative entropy is bounded by the sum of the per-mark bounds, by the chain rule. For every possible input,
\[
   D(P_i(\cdot\mid x)\|U_i)
          \le\chi^2(P_i(\cdot\mid x),U_i)=(q_i-1)p^2.
\]
Here $\ln z\le z-1$ gives the inequality. Apply data processing to the event of success. With $s_{\rm gr}$ its conditional probability under $P$ and $m$ the number of pooled marks, this yields
\[
   s_{\rm gr}(\ln M_0-F\ln q)-\ln 2 \le m(q-1)p^2.
\]
Use $s_{\rm gr}F\le F$ and $\EE m=Ngt$ to obtain \eqref{eq:finite}.

\paragraph{Exponential tails.}
Write $Z=\ln(dP/dP^0)$. Given the graphs this is a sum of log ratios at the $m$ marks, each between $\ln(1-p)$ and $\ln(1+(q-1)p)$. The conditional means under $P$, given the past and ordinary randomness, are at most $(q-1)p^2$. For each fixed $a>0$ the bound
\[
                 P\{Z>Ngt(q-1)p^2+aN\}\le e^{-\Omega_a(N)}
\]
follows by a Poisson upper tail at $Ngt$ plus a small fixed multiple of $N$, then the bounded-difference martingale inequality conditional on the graph. The summands need not be independent. There is no conditional restriction here on actual letter values of any future mark.

Also
\[
      \Pr\{F_G(t,g)>\EE F_G(t,g)+aN\}\le e^{-\Omega_a(N)}.
\]
For completeness, pool the ordinary and break events. Their count has Poisson mean $\lambda\le N(J+g)t$. Conditional on a given count use independent types and times. Inserting or deleting one event changes $F$ by at most $r$, by discarding the paths using its support there and retaining the others. A resampled type and time cost at most $2r$. The conditional mean is $r$-Lipschitz in the count by coupling, so differs from the unconditional mean by at most $r(|m'-\lambda|+\sqrt{\lambda})$ at count $m'$. Restrict to $|m'-\lambda|\le aN/(4r)$ and apply bounded differences to the independent events. The excluded count tail is exponentially small, uniformly in the graph.

On the event $Z\le Ngt(q-1)p^2+aN$ and $F\le\EE F+aN$, bound the success probability by integrating the likelihood ratio against $P^0$. The comparison cut bound gives at most
\[
    \exp\{Ngt(q-1)p^2+aN+(\EE F+aN)\ln q-\ln M_0\}.
\]
Take $a(1+\ln q)<\epsilon/2$ and add the two exceptional probabilities. This proves the second assertion.
\end{proof}

With $t=h(\delta)/\gamma$, the extra price in nats per site is at most
\[
                      (q-1)h(\delta)\delta^2/(1+\delta).
\]
For each fixed hardware choice this tends to zero. Apply \cref{lem:kl} at a sufficiently small \emph{fixed} $\delta$ along a sequence realizing the lower limit in \cref{th:law}. The growing observation time eventually contains the chosen interval. A strict density excess above the lower limit thus gives exponentially small success, including after independent postprocessing of the state. This proves the converse.

\paragraph{Two qualifications.}
If the observer receives a tape distinguishing the real resets from the added marks, the comparison used here is unavailable. The geometric bounds of \cref{sec:tree,sec:cut} still apply to that stronger observer. Also, the order of optimization over finite alphabets matters. A claim uniform in growing $q$ would require controlling its contribution before sending $\delta$ to zero. The construction below chooses a possibly enormous alphabet and then keeps it fixed.

\paragraph{What is specific to uniform noise.}
If a known fresh replacement law at each site has minimum letter probability at least $b>0$, the same upper comparison uses $1/b-1$ instead of $q-1$, by the same $\chi^2$ calculation. The cut still holds. This observation alone gives no implementation theorem for a different noise law.
\section{Joining paths from consecutive experiments}\label{sec:glue}

Assume the finite test of \cref{prop:test}. All constants in it, including $n=|G|$, are fixed. Make a cluster of $B$ sites with $\lfloor B/n\rfloor$ independent copies of $G$ and fewer than $n$ leftover sites. Breaks keep rate $\gamma$ everywhere. Add one family of independent uniform pair contacts at incidence $\beta=\sigma/4$ on each site, by assigning rate $\beta/(B-1)$ to each unordered pair. We allow a further independent family of ordinary contacts of bounded arity provided the resulting incidence is at most $J$.

At each contact of size $l$ apply an independent uniform $l$-by-$l$ matrix over $\FF_Q$ to the $l$ participating coordinates of a column. At a break write zero. The field size $Q$ is a fixed, sufficiently large power of two. Write $A(s,t)$ for this product. A contact matrix can be singular.

\begin{lemma}[Long linear transfer]\label{lem:transfer}
For some $c>0$ and all sufficiently large $B$, with probability at least $1-e^{-c B}$, every subinterval of $[0,\exp(cB)]$ has
\begin{equation}
                    \rk A(s,t)\ \ge\ (R+5e) B.                \label{eq:rank}
\end{equation}
In particular its contact graph has at least this much flow. The same conclusion holds with or without the further family just allowed. The constants may be chosen common to both.
\end{lemma}

\begin{proof}
For the rank of the whole interval it suffices to preserve all nonzero vectors from a random subspace. Take a $B$-by-$a_*$ matrix $D$ of independent uniform entries, where $a_*=\lceil(R+5e)B\rceil$. Consider every trajectory $A(0,t)Dv$ with $v\in\FF_Q^{a_*}\setminus\{0\}$. The proof uses $D$ as an auxiliary variable only.

\paragraph{Overlapping path lists.}
Use the windows $W_j=[jL,(j+2)L]$ for integers $j\ge0$. Use sufficiently many to include an entire overlap \emph{after} the proposed terminal time. Ties with deterministic boundaries have probability zero. On each $W_j$, use only prototype contacts and breaks to choose a list of
\[
                            m_B=\lfloor(R+11e)B\rfloor
\]
disjoint paths through that window. A path on a site at an added contact continues straight on that site. It is a path of the graph regardless of the matrix actually chosen. By the mean assumption and independence over the copies, the probability that no such list exists for a particular window is $e^{-\Omega(B)}$. Indeed each copy gives a number in $[0,n]$ with mean $>(R+12e)n$, and leftover sites cost at most $n$. Use the bounded summand inequality with $n$ fixed. Select lists by a deterministic tie rule conditional on the prototype and break tapes. Lists in adjacent windows need not be independent.

In their overlap $I_j=[(j+1)L,(j+2)L]$ superimpose the lists of $W_j,W_{j+1}$, with each path retaining its index, even at a coincidence. The multiplicity on each site at each ordinary time is at most two. Divide $I_j$ into $K$ subintervals of length $L/K$. Require the following property on each such subinterval.
\begin{quote}
For any two disjoint groups of indices each of size at least $eB$, if the two groups occupy disjoint sets of sites throughout the subinterval apart from event instants, at least $B$ of the added pair contacts in this subinterval join their occupied sets.
\end{quote}
Given the selected lists, each qualifying group occupies at least $eB/2$ sites. Hence the count for a fixed qualifying pair of groups is Poisson with mean at least
\[
                 \frac{\beta L}{K(B-1)}(eB/2)^2\ge 250 B .
\]
By the Poisson lower tail and the union bound over at most $3^{2B}$ assignments of indices to the groups or neither, the property fails with probability $e^{-\Omega(B)}$ per subinterval. This test depends on contacts but uses no matrix entries and does not preselect groups by their values.

\paragraph{Charging losses on all trajectories.}
On a fixed trajectory mark a charge for each zero output coordinate of a contact whose input vector is nonzero. In $W_0$ charge also each zero coordinate at initialization. No charge is assessed for a break. Along each of our paths a change from nonzero to zero has to incur a charge, since it traverses no break. Simultaneous changes to zero on different paths of one list use different output slots.

Given the graphs and a fixed $v\ne0$, the probability that any prescribed $d$ output slots or initial positions all receive charges is at most $Q^{-d}$. At initialization $Dv$ has independent uniform entries. At each contact the rows applied to a specified nonzero input yield independent uniform outputs, conditional on the past. If the input is zero there are no charges. In a later window this argument permits an arbitrary entering state.

In each window with probability $1-e^{-\Omega(B)}$ the number of output slots, including the initial coordinates if relevant, is at most $C_L B$ for a fixed constant $C_L$. Use the Poisson bound with duration $2L$, incidence $J$ and arity $r$. On graphs satisfying this count the probability of at least $a_*+\lceil eB\rceil$ charges in a specified window on \emph{some} trajectory is at most
\[
                         Q^{a_*} 2^{C_LB} Q^{-a_*-\lceil eB\rceil}.
\]
Choose $Q$ so $e\ln Q>C_L\ln 2+1$. Thus outside events exponentially unlikely per window, for every trajectory the total number of charges on that window is strictly less than
\[
                             d_B=a_*+\lceil eB\rceil .
\]
For large $B$, $d_B<B$ and $m_B-4eB>d_B$. These are the only numerical margins needed below. The choices are independent of the growing duration.

\paragraph{Agreement of the two lists.}
Color path values according as they are zero or nonzero. In an overlap each of its two lists has fewer than $d_B$ changes from nonzero to zero. Changes in the reverse direction number at most the first count plus the number of paths of that list. Thus across both lists there are at most $6B$ changes. On some subinterval of this overlap fewer than $eB$ indices change, since $K\ge100/e$. The subinterval can depend on $v$.

If both colors had at least $eB$ stable indices, the corresponding occupied sets would have to be disjoint at every ordinary time. The pair property would then give at least $B$ distinct contacts with a nonzero input and a zero output, since both paths stay on their respective sites at these contacts. This contradicts the charge bound. Thus one of the colors occupies all but at most $2eB$ indices across the two lists at a chosen ordinary instant of this overlap. The number includes indices that changed. In particular \emph{each} list has at most $2eB$ exceptions to that same color.

In the first overlap the common color must be nonzero. If it were zero, at least $m_B-2eB$ paths in the first window would have been zero initially or have changed to zero at least once. Their distinct charges exceed the allowed total. If the color is nonzero in one overlap and zero in the next, the one list spanning both selected instants has at least $m_B-4eB$ changes to zero between them. Again this is impossible. Hence each nonzero trajectory has a nonzero coordinate even in the last chosen overlap. A zero column vector could never recover under the linear evolution. This proves rank at least $a_*$ at the terminal time simultaneously for all $v$.

\paragraph{Duration and subintervals.}
The probability bounds before taking the union over windows are $C_1 e^{-c_1 B}$ with fixed $C_1,c_1>0$. Choose $c$ small enough to absorb the window count through $\exp(cB)$, including a bounded extension for the last overlap. If the rank of the actual product were deficient, no auxiliary $D$ could have passed the test. Integrating it and the extension out proves the bound on the original interval. Every subinterval has rank at least the rank of the whole product by factorization. Cutting the graph limits the linear rank to at most its flow by the cut factorization in \cref{lem:kl}. This includes the one-sided states at the event times.
\end{proof}

Only the graph conclusion is needed to show that finite certificates bound $\vlim$ from below. With just the prototype and one pair family, $j\le J-3\sigma/4$. Multiply all rates by any fixed $1+\delta'>1$ sufficiently close to one. For each fixed $t$, growing clusters at the original rates sustain the certified mean fraction through $(1+\delta')t$. Hence $f(t,\gamma(1+\delta'))\ge R$ for every $t$, proving the claim. No rate increment depending on $B$ and no interchange of the field and time limits has been used.
\section{How the construction uses the flow}\label{sec:argument}

Here we give the assembly argument for \cref{prop:test}. The estimates and protocols in Appendices C--F prove its component assertions. The same finite witness is used throughout. It is important that none of the later levels needs to rerun the flow experiment on a growing physical support.

\paragraph{An expendable processor.}
For a large integer $M$ put $B=M^{10}$ sites in one cluster. Use the transfer estimate with the prototype and two families of additional pair contacts. The second family supplies paths from every surviving ancestor to every reachable site sufficiently later (\cref{lem:rect}). A third family, used solely for control, makes the ancestry of copied instructions coalesce (\cref{lem:coal}). This consumes $3\sigma/4$ of the reserved incidence. The rest pays for attempts, reads charged at both endpoints and the optional input channel.

Split $2^M$ bits into $B^2$ stripes. A site stores one equation per stripe, including its coefficients. It can also afford to solve a bounded number of stripes in full, since this adds only an $O(B^{-1})$ fraction to the leading storage cost. On a reliable portion of the trajectory the cluster learns an operand by collecting equations. To change it, the cluster replaces the equations of the affected stripe. \Cref{lem:persist} supplies rank between writes. A held copy of the affected stripe covers the interval when its rows are being regenerated. The controller can fail during a write. Its order of operations ensures that a tentative write which affects the data is already backed by an agreed value. This gives access to one addressed bit per step with visible, delayed publication of short port words.

A cluster eventually loses its entire contents. For example an interval of unit length without an ordinary proposal touching it, but with a replacement at every site, has probability at least $e^{-JB}(1-e^{-\gamma})^B$. We therefore need both a small error probability on short intervals and the ability to restart from arbitrary damage. The tests in \cref{sec:joint} give both, uniformly in the file and incoming words. In particular, good operation resumes with possibly wrong data. Restoration of their meaning is a job for the next level.

\paragraph{From recovery to memory.}
At each level put a controller called the pilot and a row of workers inside a simulated processor. The pilot can lose its own clock. Workers count only sufficiently persistent signs and guard successive instructions with blank intervals. They agree on a coherent decoding even after a return from damage, and correct a bounded number of omissions on each traversal. The simulated step again needs only one addressed data read and at most one write. The cost of the work area, wiring access and coding is included in \cref{lem:recursive}.

Let $V$ be the number of clusters in a stack, $w$ the number of addressed bits it offers, and $T_0$ its slot length in internal units. Uniformly in height,
\[
  \frac{w}{BV\log_2 q}\ \ge\ (1-o_M(1))(R+2e).
\]
The small losses are summable over levels. Bad-slot probabilities fall as $\exp(-V^{1-o(1)})$ at fixed hardware, while $T_0$ grows polynomially in $V$. The sharper exponent and rounding of the last height in \cref{sec:pack} give \eqref{eq:duration} at every sufficiently large size. This finishes the storage construction and hence also gives a late read.

\paragraph{From memory to operations.}
For the computational tasks use much shorter stacks. Arrange $P=\Theta(\log k\,(\log\log k)^{A+1})$ of them in a cube, with each stack serving as a module. Here $A$ is a sufficiently large fixed exponent. Components execute concurrently. A bounded number of physical connections per module must carry coded symbols and support a clock. The transport and pulse estimates of \cref{lem:bus,lem:pulse} limit the number of exceptional positions over each required time window, even during an indefinitely long wait.

A lane stores one coded bit per module. Its message occupies a grid of fixed dimension $d$. Moving one digit of the module address brings each line of the grid into a contiguous short group. A single fault there might spoil the entire line. Instead the group continuously repeats a short serial computation, and the recipients vote separately over time (\cref{lem:local}). The cost of a badly affected line can then be charged to many interruptions. Line operations restore the code, change coordinates, or switch a small box of the message to a code suitable for multiplication. The operations take a fixed power of $\log P$ long-distance exchanges. One exchange takes $P^{1/3}(\log P)^{O(1)}$ time.

\paragraph{Why the reader can follow a write.}
Suppose only one bit per module changes. Keep the old checks, prepare new checks, overwrite the bit, and finally switch a repeated selector. A module read halfway through the switch can be within correcting distance of either record when paired with its corresponding checks. Picking a different version independently at each module could destroy a whole lane. The decoder therefore chooses one version by a common vote before correcting locally. \Cref{lem:twosides} extends the argument to a fixed number of changing bits and to transient errors in the physical readout. Subsequent arithmetic uses the guarded new lanes directly.

\paragraph{Notation across scales.}
The bounds $J,\gamma,r$ always describe the physical model. The duration $2L$ in the finite test is local to that experiment. Appendix C uses $L$ for a phase count and $w$ for a mixing interval. Appendix D uses $P,\ell$ in the pilot clock. In Appendices E and F the corresponding spatial quantities are
\[
 \underbrace{BV}_{\text{sites per stack}},\quad
 \underbrace{w}_{\text{bits per stack}},\quad
 \underbrace{P=\ell^d}_{\text{stacks per block}},\quad
 \underbrace{m^d}_{\text{groups per lane}} .
\]
Here the line code has length $\ell$ and dimension $m$. In the layout $L$ counts public instructions and $g$ counts cells per group. The $W$ in timing estimates is a lag, while $W$ in the layout is a row length.

\paragraph{Joint choice of parameters.}
Choose the grouping and the tolerated fractional losses in \eqref{eq:dense} with slack between $R$ and $R+e$. Choose $d$ above the absolute serial time exponent, then the code rates and hence their positive decoding radii. The line algorithms have an absolute polynomial exponent independent of those rates. Choose the recursive circuit bounds and $M$ large enough for the processor estimate, summable rate loss and systematic snapshot accuracy. The stack height coefficient in \cref{sec:contract} supplies the required powers of $\log P$ in work and ports. Choose the outer exponent $A$ after bounding the powers of $\log P$ in the schedules and error counts. Finally increase $k$. The growth of $P$ changes none of those exponents. This order keeps the physical alphabet and range fixed. For memory the height is selected separately as a function of $N$.

The sweep and neighbor induction in \cref{sec:ring,sec:square} spends $P^{1/3}(\log P)^{O(1)}$ time per layer, with a single extra propagation phase. The input uses $2PBV$ additional sites including receipt, and does not give a clock to the system. The instantaneous record determines the crossing wires. In reverse topological order each completed collision can be inverted using its outgoing wires, table and the known branch. This explains why even an intermediate cut contains the launch information.

\section{Relation to earlier results and limits}

\paragraph{Reliable computation.}
G\'acs developed reliable simulation by cellular automata~\cite{gacs86,gacs}, and G\'acs and Reif constructed a three-dimensional real-time reliable array~\cite[Theorem 2.1]{gr}. The latter simulates a one-dimensional trajectory with a transverse plane of replicas per simulated cell and controls the error probability at each space-time point. The comparison with \cite[Theorems 6.1 and 7.6, Corollary 7.21]{gacs} is particularly close. That work includes constant-factor space for a long input, a bound on error at a specified output site and time, and an extension to continuous-time dynamics. Here the specification instead asks for the whole logical cut on one common event at all times and prices the complete physical alphabet against a fixed proposal incidence. We use an organized launch and immutable geometry. There is no assertion of self-organization from an unprepared medium. McCann and Pippenger~\cite{mccann} study the related dependence of one-bit fault tolerance on neighborhood degree. A degree per round and a maximum simultaneous proposal size with a per-site rate budget impose different restrictions.

\paragraph{Coded operations and repair.}
Spielman's fault-tolerant computation and the work of Rachlin and Savage~\cite{spiel,rsavage} address how to compute on protected representations. Tensor code switching also appears in Anshu et al.~\cite[Sections 1.3 and 3.3]{abgnv}. Here we restrict the low-rate representation to portions of a coded lane, then account for routing, repeated execution and live publication. Expander-based memories with faulty correction hardware were studied by Chilappagari and Vasi\'c~\cite{expander}. Information-flow graphs for distributed repair are central to Dimakis et al.~\cite[Theorem 1]{dimakis}, who trade storage per node against repair bandwidth for reconstruction from a prescribed number of nodes. Elishco and Barg~\cite[Theorem 2]{elishco} use the order of Poisson failures to bound time-averaged dynamical storage capacity with heterogeneous repair budgets. Luby~\cite{luby} gives repair-rate lower bounds. Our replacements are unannounced. Any repairer has to be part of the same noisy population, and an attempted read costs activity even if it is declined. A repair bandwidth cannot be substituted directly for $J$.

\paragraph{Persistent binary noise.}
Tanabe~\cite[eqs.~(1)--(6)]{tanabe} obtains a sharp storage and dissipation theory under a different activity constraint. A uniform binary replacement at rate $\gamma$ has the flip generator with rate $\lambda=\gamma/2$. In his model a repair jump changes at most one storage bit. For each bit the sum of outgoing rates changing it is bounded by $b$ at each full state. Those rates may depend on the entire configuration. Auxiliary-only transitions are unrestricted, the generator may depend on time and the reader uses only the designated storage bits. The rate is message bits per storage bit. Reliability controls decoding error uniformly in time over a long horizon.

With $u=1/(2+b/\lambda)$ the limiting storage rate is $1-H_2(u)$, where $H_2$ is binary entropy in bits. His achievability argument also controls the probability of any decoder change from a correctly decoded initial state. Tanabe bounds the conditional entropy deficit at finite times, derives a lower bound on channel-resolved entropy production involving time-averaged information and endpoint terms, and obtains the optimal long-time dissipation tradeoff with logarithmic divergence at the rate limit. The coding construction uses rates biased toward a nearest codeword and can consult a global decoder. The cost of physically implementing that decoder is outside the storage-bit rate constraint.

Here a single proposal may update several letters, but it is local and every site it consults pays incidence even on refusal. All mutable auxiliaries count, are noisy and may be read at a snapshot. For memory and computation one event must work simultaneously for all launches and times. Thus identifying the flip generators does not identify the repair budgets or the two capacity formulas. \Cref{prop:entropy} uses only the two local event races. We assign no dissipation to proposals.

\paragraph{Information loss on a wire.}
The argument of \cref{th:idle} combines a cut through independent noisy channels with the contraction estimates of \cite{es,pw,gp}. Its asymmetry matters. On the incoming side one can expose the past reset tape up to each last proposal. After the cut one can instead contract information backwards from the reader. The intervening channel keeps its full symmetric-channel capacity estimate. For the strong converse we apply product-space coupling to the independent site histories. Kosut and Kliewer~\cite{kk} use a causal blowing-up method for network strong converses. Here a fixed observation interval and the bounded spatial range let us control the spread of disagreements by counting ordered paths.

\paragraph{Flow and coding.}
The cut bound is an application of integral network flow~\cite{ff}. Algebraic transfer, random linear coding and projection tests have a substantial literature~\cite{ho,haeupler,finite,packet}. In particular, testing each nonzero direction and bounding the chance of losing it are established techniques. Here a count of losses over the entire run would be too large. The overlapping windows in \cref{lem:transfer} let the argument restart its count without requiring a fresh copy of the data. The linear reference evolution serves as a rank witness. Its unassisted use on the entire letter would fail. With even a fixed fraction of replacement values hidden independently, \cref{sec:code} bounds the surviving information for linear rules by an exponentially decreasing fraction of the physical capacity. Selection, decoding and regeneration in the actual dynamics are nonlinear.

\paragraph{Scope of the equality.}
The reduction identifies suprema. It does not transform every good store into a computer at the same settings. A particular finite graph eventually goes blank, so the size supremum in the experiment must precede the long-time limit. The optimum for a given small alphabet and range may be much lower. Revealing the true reset tape invalidates the hidden-mark comparison. Whether that disclosure can improve the exact optimized value at a fixed arity is a separate question.

The information numerator is the logarithm of the number of possible launches. It counts neither the number of evaluations nor the number of bits moved. For the ring, $k^2$ updates divided by $N$ sites and the allowed time gives a guaranteed rate on the scale of the reciprocal of the growing overhead in \eqref{eq:time}. No positive constant throughput follows. Whether the fully programmed ring admits $O(k)$ time in $O(k)$ volume remains open. No gate, energy or manufacturing cost is assigned inside a fixed local rule, which may be extremely large. The asymptotic density supplies no estimate of practical efficiency.

\section*{Acknowledgements and AI use}
\phantomsection
\addcontentsline{toc}{section}{Acknowledgements and AI use}
The mathematical ideas, constructions, proofs, and source manuscripts were developed with AI assistance in Codex. GPT-6 in Codex consolidated the arguments, developed the finite-alphabet comparison and prepared this manuscript, with additional AI assistance for adversarial mathematical review. Human input was minimal and consisted primarily of setting the research objectives and providing occasional feedback.
\division{A}{Uniform contacts and information bounds}
\section{The contact experiment}\label{sec:setup}

Take $n$ sites holding one symbol each from an alphabet of size $Q$. Independently at rate $\gamma>0$ per site its entire symbol is replaced by an independent uniform one. At total rate $\lambda n/r$, a uniform ordered sample of $r$ distinct sites meets, for a fixed $r\ge2$ and $\lambda>0$. Each site therefore participates at rate $\lambda$. Contact and reset processes are independent Poisson processes. At a contact the outputs can use all $r$ old symbols. The only retained state consists of the $n$ symbols. First we analyze uniform sampling. In this appendix the contact incidence is $\lambda$, so that the calculation can also be used with a rate margin.

\paragraph{The observer.}
The input is given once in a length-$n$ encoding. The reader at time $T$ sees the entire terminal word and an exogenous tape identifying all contacts, any exogenous choices of rules and every replacement, \emph{including its value}. The tape carries no information about the input by itself. Neither the encoder nor the contact rules need to know future events in the positive results. This experiment measures what the medium can carry with that side information. A tape recording the action of an unknown input-dependent controller would be a much stronger resource. We do not supply it. The reader here has more information than the physical processor.

\paragraph{Two quantities on one realization.}
Draw a unit-capacity wire along each site in time. A replacement breaks the wire. A contact pools its incoming wires at one vertex and makes all outgoing wires available. A maximum flow from all initial wires to the terminal wires counts disjoint paths, where paths may share a contact but cannot share a wire segment. Denote its value by $F_n(T)$. This quantity bounds communication by arbitrary rules. In a second experiment use a finite field with $Q$ elements, and at a contact multiply the $r$-vector by an invertible matrix $M$. The matrix has any prescribed fixed law independent of the contacts, sites and previous states, sampled afresh at each contact. A deterministic matrix is included. The terminal word has the form
\[
                              A_T x+b_T
\]
on the initial word $x$, with offset known from the tape. Let $F_n(T)=\rnk A_T$ in this second experiment. The symbol $F_n$ will be used for either quantity, with its associated local rule specified.

\begin{theorem}[Law for uniform contacts]\label{th:uniform}
For either experiment let $\rate$ be the number determined by the local table in \cref{sec:formula}. For every $\epsilon>0$ there are $T_0<\infty$ and $c>0$ such that for large $n$, except with probability at most $e^{-cn}$,
\begin{equation}
       \left|F_n(T)/n-\rate\right|\le\epsilon
               \quad\text{simultaneously for } T_0\le T\le e^{cn}.
                                                        \label{eq:plateau}
\end{equation}
For a linear law every fixed rate strictly below $\rate$ can be carried through this horizon by a fixed launch code and read with the tape, choosing the tolerance and exponent for that rate. At any fixed rate strictly above $\rate$, average success on uniform inputs is exponentially small for $T\ge T_0$, choosing $T_0$ for that excess. For unrestricted rules the flow rate is an upper bound. Every strictly lower positive rate is achievable through the stated horizon over any sufficiently large fixed finite field.
\end{theorem}

Rates are measured in input symbols per physical site. The upper bound is for recovery of the whole word. Constants may depend on $r,\lambda,\gamma$, the mixing law and the requested slack. The exponential time exponent is \emph{not} uniform as the slack tends to zero. At any fixed finite $n$ all information is eventually lost almost surely. Indeed an interval with no contacts and a replacement at each site has positive probability, independently over disjoint intervals of unit length.

\subsection{What the two-site rule predicts}

Define
\[
      \Phi(a)=
       \begin{cases}
           1-a+a\ln a,&0<a<1,\\
           0,&a\ge1,
       \end{cases}
       \qquad \Phi(0)=1 .
\]
For a two-by-two invertible matrix let $w$ be its number of nonzero entries and $\theta=(\mathbb E w-2)/2$. The table gives
\begin{equation}
              \rate=\Phi\!\left(\frac{\gamma}{\lambda\theta}\right)
                  \quad(\theta>0),\qquad
                  \rate=0\quad(\theta=0).                     \label{eq:pair}
\end{equation}
Use $\theta=1$ for maximum flow. Here are three examples with the same per-site contact rate, with $\gamma/\lambda=1/4$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Rule on an ordered pair & $\theta$ & Limiting fraction\\
\midrule
$(x,y)\mapsto(y,x)$ & 0 & 0\\
$(x,y)\mapsto(x+y,y)$ over $\FF_2$ & $1/2$ & $0.153426$\\
$(x,y)\mapsto(x+y,x-y)$ over $\FF_3$ & 1 & $0.403426$\\
\bottomrule
\end{tabular}
\end{center}

For a uniform invertible matrix over $\FF_Q$, a column is uniform on nonzero vectors and $\theta=(Q-1)/(Q+1)$. Thus using a more random matrix need not help. With $\theta=1$ the threshold is $\lambda=\gamma$. Just above it the surviving fraction is quadratic in $1-\gamma/\lambda$, with leading coefficient $1/2$. Merely knowing whether one path can persist omits that rate prediction.

\section{Rank of a subset and loss of a site}\label{sec:rank}

At any time define $f(S)$ for each subset of sites $S$ to be the maximum flow to that set, or the rank of the corresponding rows of the transfer matrix. In both cases $f(\varnothing)=0$, adding one element increases the value by zero or one, and the increase cannot grow on enlarging the existing set.

For the flow version one can use linear algebra directly. At every outgoing wire of a contact put a row of different algebraically independent coefficients multiplying the incoming values. Work over a rational function field. A minor of order $d$ for $d$ disjoint paths can be made a signed permutation determinant by specializing coefficients to route the paths. Thus the generic transfer has at least that rank. The directed integral max-flow min-cut theorem supplies a wire cut of the same size as the maximum number of paths. The map to the specified terminals factors through the cut, proving the other inequality. This reasoning works for all subsets simultaneously. The large field in this argument is only a representation of a rank function. It will not be needed by the contact mechanism attaining the limiting fraction.

For a fixed state of this rank process let
\[
             f_k=\binom nk^{-1}\sum_{|S|=k} f(S),\qquad
             d_l=f_{l+1}-f_l\quad(0\le l<n).
\]
The letter $F_n$ of \cref{th:uniform} is $f_n$ on this path. By adding sites in a uniform order, $1\ge d_0\ge\cdots\ge d_{n-1}\ge0$. For a set $S$ of size $l<n$ use
\[
     t(S)=\frac{\#\{i\notin S:f(S+i)>f(S)\}}{n-l}.
\]
Thus $\mathbb E t(S)=d_l$ for uniform $S$. Call these $i$ active relative to $S$. In the row representation these are the nonzero images in the quotient by the span of the rows indexed by $S$.

\begin{lemma}[Dependence of additional rows]\label{lem:dep}
Choose $S$ uniform of size $l$ and an ordered sample of $r$ distinct sites outside $S$, $l+r\le n$. The expected number of active sampled rows minus the expected dimension they span modulo $S$ is
\[
                  r d_l-(f_{l+r}-f_l)
                     \le r(d_l-d_{l+r-1}).
\]
\end{lemma}
\begin{proof}
Each row is individually active with probability $d_l$. Adding them sequentially gives the sum of the next $r$ increments. These increments decrease.
\end{proof}

This identity permits correlated rows, parallel rows and entirely arbitrary earlier histories. It will allow a small average correction for algebraic dependencies. A claim of conditional independence of all active rows would be false.

\paragraph{Reset drift.}
Let $\gen$ denote the infinitesimal generator on a fixed current rank representation, with the linear case using the actual matrix. The reset contribution to $\gen f_k$ is exactly $-\gamma k d_{k-1}$, since a uniformly chosen element of the observed $k$-set stops contributing. The contact contribution is nonnegative in the flow experiment. A finite-field contact may lower the rank on some subsets even if the contact matrix is invertible. In both experiments $f_n$ is nonincreasing on a path, and $f_k(0)=k$.

\section{Calculating the fraction from one contact}\label{sec:formula}

Locally in this calculation $J$ denotes a subset, with incidence still written $\lambda$. Let $J\subseteq[r]$ retain each output row independently with probability $p$, and $H\subseteq[r]$ retain each input column independently with probability $x$. Use independent tests and an independent matrix. For maximum flow use $a(J,H)=\min(|J|,|H|)$. For the linear rule use $a(J,H)=\rnk M_{J,H}$. Define
\begin{align}
   C_j(x)&=\mathbb E[a(J,H)\mid |J|=j]-jx,\qquad 0\le j\le r,\nonumber\\
   \gain(p,x)&=\frac1r\sum_{j=0}^r
                     \binom rj p^j(1-p)^{r-j} C_j(x)
                  =\frac1r\mathbb E a(J,H)-px .              \label{eq:psi}
\end{align}
In the first line use a uniform $j$-set, including at endpoints of the polynomial extension. Both $C_0,C_r$ vanish. All $C_j$ are nonnegative concave polynomials vanishing at 0 and 1. Indeed the rank of a subset of columns has decreasing mean increments, so its binomial average has nonpositive second derivative by the Bernstein polynomial identity. Its endpoints are zero and $j$ before subtracting $jx$. The same reasoning with rows proves concavity of $\gain$ in $p$ separately. The maximum-flow rule has both properties by the same argument with a truncated count.

For $p,x>0$ form the polynomial with its continuous endpoint extensions
\[
                      G(p,x)=\frac{\gain(p,x)}{p x}.
\]
It is nonincreasing in each argument. Let $W$ denote the number of nonzero entries in a uniform column of the matrix, using $W=r$ for flow. Then
\begin{equation}
      G(p,0)=\mathbb E\sum_{a=1}^{W-1}(1-p)^a,\qquad
                        G(0,0)=\mathbb E W-1 .                \label{eq:critical}
\end{equation}
This follows by selecting just one column to first order in $x$. A sampled row hits that column with probability $1-(1-p)^W$. Unless every column always has weight one, $G(p,0)$ decreases strictly to zero on $[0,1]$. In the nontrivial case $G(p,x)$ is strictly decreasing in $x$ for $p<1$. For fixed $p$ it is a nonincreasing polynomial positive at zero and zero at one, and cannot be constant on any interval. This also holds at $p=0$ by the row version of \eqref{eq:critical}.

\begin{definition}[Surviving fraction]\label{def:root}
Put $\alpha=\gamma/\lambda$. If $G(p,0)\le\alpha$ set $h_\alpha(p)=0$. Otherwise let $h_\alpha(p)$ be the unique $x\in(0,1)$ with $G(p,x)=\alpha$. Then
\begin{equation}
                        \rate=\int_0^1 h_\alpha(p)\,dp .       \label{eq:rate}
\end{equation}
\end{definition}

The curve is continuous and nonincreasing in $p$, and is continuous in $\alpha>0$. This follows directly from uniqueness and continuity including at a zero root. In particular $\rate>0$ precisely for $\gamma<\lambda(\mathbb E W-1)$. The weights give the threshold. The rate itself can use all the submatrix ranks. The contact matrix with $r=2$ has only the term $j=1$ and one retained column contributing to $G$, giving $G=\theta(1-p)(1-x)$ and \eqref{eq:pair} by integration.

\paragraph{Implementing the best local table.}
Every minor of the $r\times r$ Cauchy matrix $M_{ij}=1/(a_i-b_j)$ is nonzero if the $2r$ elements are distinct. Indeed a nonzero linear combination of $k$ functions $1/(z-b_j)$ has numerator of degree at most $k-1$ after putting it over a common denominator. The numerator cannot vanish identically, by evaluating at each $b_j$ after clearing denominators. It cannot vanish at $k$ distinct selected $a_i$ either. Thus any fixed field of size at least $2r$ suffices for the flow table. For two sites the displayed ternary rule works already.

Any matrix table is bounded term by term by the flow table. The theorem will prove that the formula from these small tests gives the extensive rank surviving an unbounded sequence of operations on the same data.

\section{Why the one-contact calculation works}\label{sec:drift}

Write $p_k=k/n$ and let $P_j(k)$ be the probability that exactly $j$ of a uniform ordered $r$-tuple belong to a fixed $k$-set. Use the letter $c$ or $C$ with subscripts for positive constants which may change with the fixed parameters. For $r\le k\le n-r$, set
\[
               \delta_k=d_{k-r}-d_{k+r-1}\ge0 .
\]
The total of these differences over $k$ is bounded by $2r$. The actual contact drift satisfies
\begin{align}
       \gen f_k={}&-\gamma k d_{k-1}+
       \frac{\lambda n}{r}\sum_{j=1}^{r-1} P_j(k)
                       \mathbb E_{|S|=k-j}C_j(t(S))+\epsilon_k,
                                                              \label{eq:drift}\\
       |\epsilon_k| \le{}&
         C n\left(\delta_k+
                           \frac{d_{k-r}}{n-k}\right).        \label{eq:err}
\end{align}
We will use these inequalities a fixed fraction away from the endpoints, apart from the explicitly treated small indices.

\begin{proof}
Choose both the observed $k$-set and contact uniformly and independently. Given their intersection size $j$, the untouched observed set $S$ is uniform of size $k-j$. The contact is then ordered uniformly outside it, with a uniform set of $j$ observed positions in this order. The cases $j=0,r$ contribute zero. Replace the nonzero contacted rows modulo $S$ temporarily by linearly independent rows. If the old dimension defect relative to that many independent rows was $a$, the old and new observed dimensions each change by at most $a$. This follows by applying the linear map taking the formal basis to the original quotient rows, whose kernel has dimension $a$. For flow, the new dimension is the minimum of $j$ and the rank of the contacted rows modulo $S$, by the generic independent coefficients. The same defect bound applies. By \cref{lem:dep} the expected defect is at most $r\delta_k$.

For independent active rows, the rank gain equals the rank of the matrix on the observed output positions and active columns, less the number of old active observed positions. Conditional on $S$, the active indicators are sampled without replacement. Replacing them by independent indicators of mean $t=t(S)$ changes the expectation of this bounded statistic by at most $C_r t/(n-k)$. To see the factor $t$, draw sites with replacement and whenever a draw repeats a previously retained site replace it by a uniform unused one. This gives an ordered sample without replacement. At each step the chance of a repeat is at most $r/(n-|S|)$, and conditional on a repeat each of its old and new sites has uniform marginal by exchangeability of the indices. Only a changed active indicator matters. Sum over the $r$ steps. With independent indicators the mean gain is $C_j(t)$. Averaging and multiplying by the contact rate proves the estimates.
\end{proof}

The binomial approximation
\[
         |P_j(k)-\tbinom rj p_k^j(1-p_k)^{r-j}|\le C_r/n
\]
follows from the ordinary collision bound for $r$ samples from $n$ points. Since $|C_j(t)|\le C_r t$, using it in \eqref{eq:drift} costs at most $C d_{k-r}$ in drift.

\begin{lemma}[Jump bounds]\label{lem:jumps}
Each jump of $f_k$ has size at most $r$. At indices in \eqref{eq:drift}, the sum of rates times expected squared jumps is at most $C n d_{k-r}$. At all indices it is at most $Cn$.
\end{lemma}
\begin{proof}
For each contact, the square of the average change is bounded by the average squared change over observed sets. A change requires an active contacted row relative to the untouched set. Given $j$ its probability is at most $r d_{k-j}$ by a union bound. Each squared change is at most $r^2$. The reset contribution is at most $\gamma k d_{k-1}$. The last bound follows also from total intensity.
\end{proof}

This variance bound will be used near the flat part of the rank curve. Replacing it everywhere by $Cn$ would introduce an uncontrolled term at small marginal rank.

\section{Upper bound on what survives}\label{sec:upper}

This part controls the upper tail independently of the exponential lifetime argument. It only needs a sufficiently large constant testing time for each fixed excess rate.

\begin{proof}[Proof of the upper half of \cref{th:uniform}]
For a fixed $0<\kappa<1/4$ consider $\kappa n\le k\le(1-\kappa)n$. By concavity of $C_j$, the monotone increments and \eqref{eq:drift},
\begin{equation}
      \gen f_k\le
        n\big[\lambda\gain(p_k,d_{k-1})-\gamma p_k d_{k-1}
                  + C_\kappa(\delta_k+1/n)\big].
                                                         \label{eq:upperdrift}
\end{equation}
Here we moved each mean $d_{k-j}$ to $d_{k-1}$ by the bounded derivatives of the fixed polynomials.

Stop at a fixed time $L$. With probability at least $1-e^{-c n}$, simultaneously at every index the integral of the drift differs from the actual change in $f_k$ by at most $\xi n L$, for any chosen $\xi>0$ and fixed $L>0$. Indeed the compensated jumps are bounded by $r$ and have sum of squared sizes times rates at most $Cn$. The exponential moment at parameter $\theta$, $|\theta|\le1/r$, is at most $\exp(C'\theta^2 n L)$ by $e^y-1-y\le e y^2/2$ for $|y|\le1$. Applying both signs and a union bound over $n$ indices proves the assertion.

Denote the average over $[0,L]$ by an overbar, and set $x_k=\overline{d_{k-1}}$. The change in $f_k$ is at least $-n$. Apply concavity a second time, over time, to get
\[
     \gamma p_k x_k-\lambda\gain(p_k,x_k)\le
                        1/L+\xi+C_\kappa(\overline{\delta_k}+1/n).
\]
On $\kappa\le p\le 1-\kappa$, $h_\alpha(p)+\epsilon'\le x\le1$, the function on the left has strictly positive minimum whenever the set is nonempty. This follows from the defining root and compactness. Take $L$ large and $\xi$ small. Since $\sum_k\overline{\delta_k}\le 2r$, all but $O_{\kappa,\epsilon'}(1)$ interior indices then satisfy $x_k\le h_\alpha(p_k)+\epsilon'$. Use $x_k\le1$ elsewhere. Monotonicity in time of $f_n$ gives
\[
        f_n(L)\le\overline{f_n}
                      =\sum_k x_k\le
                        n(\rate+2\kappa+\epsilon'+o(1)).
\]
Choose $\kappa,\epsilon'$ small compared with the desired tolerance. The same upper bound holds simultaneously for all later times.
\end{proof}

The argument also covers zero predicted rate, including the critical point where a uniform lower bound on the derivative at zero would fail. We used a positive excess over the root.

\section{Persistence for exponentially many contacts per site}\label{sec:lower}

A lower bound on expected rank for a fixed time would be insufficient. Here we control losses on an entire trajectory. Suppose $\rate>0$. Choose $\beta>\alpha$ with $\beta<G(0,0)$ close enough that $\int h_\beta$ is within the desired tolerance of $\rate$. Write $p_*\in(0,1)$ for the root $G(p_*,0)=\beta$. Put
\[
      m=\lfloor p_* n\rfloor,\qquad
      H_k=n\int_0^{k/n} h_\beta(p)\,dp,\qquad
      g_k=f_k-H_k,\qquad
      g_{\min}=\min_{0\le k\le m}g_k .
\]
Initially all $g_k\ge0$. We prove that a fixed loss $\zeta n$ below this curve is exponentially unlikely on a sufficiently short exponential time interval. The constants depend on $\beta$ and the chosen $\zeta>0$. We can take $\zeta$ arbitrarily small at fixed $\beta$.

\subsection{Control at a low point of the profile}

\begin{lemma}[Active fraction on a random observed set]\label{lem:frac}
For each sufficiently small $\tau>0$ choose a sufficiently small $\delta>0$. At any state with $g_{\min}\le-\zeta n/2$, every $1\le k\le m$ satisfying $g_k\le g_{\min}+\delta n$ has $k\ge\zeta n/4$. For each $1\le j<r$, uniformly over these states and indices,
\begin{equation}
   \Pr_{|S|=k-j}\{t(S)>h_\beta(k/n)+\tau\}\le e^{-c n}.         \label{eq:tail}
\end{equation}
\end{lemma}
\begin{proof}
Use $f_k\ge0$, $H_k\le k$ and $\delta<\zeta/4$ for the first assertion. Put $l=k-j$, $a=\lfloor\sigma n\rfloor$ with a small fixed $\sigma<\zeta/8$. Expose a uniform random order of sites up to position $l$, with prefixes $S_i$. Since $g_{l-a}\ge g_{\min}$ and $f_l\le f_k$,
\[
           f_l-f_{l-a}\le H_k-H_{l-a}+\delta n
                     \le a(h_\beta(k/n)+\tau/4)
\]
for sufficiently small $\sigma$, then sufficiently small $\delta$, and all large $n$. This uses uniform continuity and $j=O(1)$.

If the last active fraction exceeds $h_\beta(k/n)+\tau$, every one of the last $a$ conditional probabilities of rank increase is at least $h_\beta(k/n)+3\tau/4$ for small enough $\sigma$. Indeed the sites still active at the end were all active earlier by decreasing rank increments. Their denominator increases by at most $a$ when looking back, with $n-l\ge(1-p_*)n$. The actual sum of these $a$ increments differs from the sum of their conditional probabilities by at most $a\tau/8$ except with probability $e^{-\Omega(n)}$, by bounded martingale differences. Separately the ranks on $S_l$ and $S_{l-a}$ are each within $a\tau/8$ of their means except with the same type of probability. For the latter, expose a sample without replacement one site at a time. Couple two possible next choices by transposing those two labels in the remaining order. The final sets differ by at most one exchange and hence their ranks by at most one, giving bounded differences. The upper and lower estimates on the rank increment are incompatible on the intersection of these high-probability events. This proves \eqref{eq:tail}.
\end{proof}

\begin{lemma}[Drift with an absolute margin per active row]\label{lem:margin}
Under the same low-point hypotheses, with $\tau$ and then $\delta$ sufficiently small, there are fixed constants $c_1,c_2,C>0$ such that
\begin{equation}
        \gen f_k\ge c_1 n d_{k-1}-C n\delta_k-e^{-c_2 n}.       \label{eq:margin}
\end{equation}
\end{lemma}
\begin{proof}
Write $p=k/n$ and $b=h_\beta(p)+\tau$, taking $\tau$ small enough that $b<1$. The inequality $G(p,b)\ge(\alpha+\beta)/2$ holds uniformly on $[\zeta/4,p_*]$ by continuity and the zero-root equality at $p_*$. Since $C_j$ is concave, nonnegative and vanishes at zero, \eqref{eq:tail} gives
\[
     \mathbb E_{|S|=k-j} C_j(t(S))
         \ge \frac{C_j(b)}{b}\,(d_{k-j}-e^{-cn})
         \ge \frac{C_j(b)}{b}\,d_{k-1}-C_r e^{-cn}.
\]
Use the binomial weights in \eqref{eq:drift}, which yields leading drift
$n p d_{k-1}(\lambda G(p,b)-\gamma)$. The approximation errors in \eqref{eq:err} and the binomial comparison are bounded by $Cn\delta_k+C' d_{k-1}$ because $d_{k-r}\le d_{k-1}+\delta_k$ and $p_*$ stays below one. The last term is absorbed by the positive margin for large $n$.
\end{proof}

\subsection{Adding the small losses across the curve}

\begin{proof}[Proof of the lower half of \cref{th:uniform}]
Set
\[
       w_k=e^{-a g_k},\qquad Z=\sum_{k=1}^m w_k
\]
with $a>0$ a small constant, unrelated to the sample length in \cref{lem:frac}. At the indices of \cref{lem:margin}, use \cref{lem:jumps} and the exponential Taylor remainder with $ar\le1$:
\[
  \gen w_k\le w_k\left[-a c_1 n d_{k-1}
         +a C n\delta_k+C'a^2 n d_{k-r}+a e^{-c_2n}\right].
\]
Take $a$ sufficiently small. Replacing $d_{k-r}$ by $d_{k-1}+\delta_k$ keeps at least half the negative coefficient. At all other indices the crude bound $|\gen w_k|\le C n w_k$ suffices.

Extend $d_i=d_0$ for $i<0$, and $d_i=0$ for $i\ge n$. Consecutive weights have ratios between $e^{-a}$ and $e^a$, since the two profiles have increments in $[0,1]$. For $m+r<n$ we have
\begin{equation}
    \sum_{k=1}^m w_k(d_{k-r}-d_{k+r-1})
       \le C_r + C_r a\sum_{k=1}^m w_k d_{k-1}.               \label{eq:telescope}
\end{equation}
To see this, put $D_k=d_{k-1}$ and expand the difference as the sum of $D_j-D_{j+1}$ for $k-r+1\le j\le k+r-1$. For $1\le j\le m$ the total weights multiplying this difference are at most $(2r-1)e^{ar}w_j$. For $m<j\le m+r-1$ one cannot simply discard their positive contribution. Combine them with the $j=m$ term using the same bound times $w_m$ and $D_m$ in place of the last difference. This gives an upper bound $(2r-1)e^{ar}$ times
\[
              w_1D_1+\sum_{j=2}^m(w_j-w_{j-1})D_j .
\]
Indeed the tail differences telescope to at most $D_m$. Now $w_1\le e^a$ and $w_j-w_{j-1}\le(1-e^{-a})w_j$, proving \eqref{eq:telescope}.

When $g_{\min}\le-\zeta n/2$, all indices outside the low-point set have total weight at most $n e^{-a\delta n}Z$, as the minimum is attained at a positive index. We may therefore extend the negative term to all indices with an exponentially small relative error. Sum the displayed drift estimates and absorb the second term of \eqref{eq:telescope} by further decreasing $a$. The factor $C_r$ can be chosen uniformly for $0<a\le1/r$. We obtain $\gen Z\le C n+e^{-c_3 n} Z$. In the other region $Z\le n e^{a\zeta n/2}$, so globally
\[
                 \gen Z\le C n^2 e^{a\zeta n/2}+e^{-c_3 n}Z .
\]
Stop at the first $Z\ge e^{a\zeta n}$. The same upper drift bound holds after stopping. Since $Z(0)\le n$, integrating to $e^{c_4 n}$ for sufficiently small $c_4<\min(c_3,a\zeta/4)$ and applying Markov's inequality shows the probability of stopping is exponentially small. This bound needs no independence of tests at different times.

On the remaining paths $f_n\ge f_m\ge H_m-\zeta n$ throughout the interval. The missing integral at the right of $m/n$ costs at most one in $H_m$. Taking $\beta$ close enough to $\alpha$, then $\zeta$ small, proves the desired lower bound. At rate zero the lower bound is automatic.
\end{proof}

The proof combines a local concentration statement over subsets with a weighted estimate along the entire curve. The former alone would leave a possible finite-field loss at each contact. The latter pays for all those losses using differences of successive marginal ranks.

\section{When the rank can actually carry a message}\label{sec:code}

\begin{proof}[Coding conclusions of \cref{th:uniform}]
At any fixed tape, a flow cut of $d$ wires limits the terminal word to at most $Q^d$ possibilities as the launch input varies. Simulate downstream with the cut values supplied, using the already given replacements and exogenous choices. For the linear case the same count holds with $d=\rnk A_T$ by taking the size of the affine image. Thus even an arbitrary stochastic encoder has probability at most $\min(1,Q^d/M)$ of recovering one of $M$ equally likely messages conditional on the tape. This and the upper tail prove the converse, including a fixed positive excess over the limiting rate.

Take $a=\lfloor nR\rfloor$ message symbols for $0<R<\rate$. At launch multiply by a random $n\times a$ matrix $D$ with independent uniform entries, independent of the tape. For any realized transfer with rank at least $a+\delta n$, the probability over the matrix that $A_T D$ has nonzero kernel is at most $Q^{-\delta n}$. For each fixed nonzero input difference, $D$ sends it to a uniform word. Apply a union bound over differences. Choose $T$ the last time in the guaranteed interval. Fix one matrix with failure probability over the tape at most the joint bound. When $A_TD$ is injective all earlier transfers are injective too. Decode at any desired time by subtracting the known offset and solving a linear system. Failure here is a single event for all messages and all earlier times, including times preceding $T_0$. The Cauchy construction has the flow gain table and thus the same supremum. This proves the claims.
\end{proof}

The existence choice for $D$ depends on the dimensions and parameters. Sampling a fresh matrix is also a randomized encoder with the stated joint guarantee if the matrix is public. This is not an assertion of fast, local or autonomously protected decoding. The matrix $A_T$ itself can be obtained by carrying rows of length $n$ and replaying the contacts from the supplied tape. Storing these rows at each site would violate the experiment. They are computed by the reader only.

\paragraph{The case of missing reset values.}
The reader above needs something the medium need not possess. Consider any of these linear rules, even on an arbitrary topology. Reveal the entire ordinary contact tape and all reset flags, but withhold the actual value of each replacement independently with probability $\eta>0$. For a launch message $X$ independent of the tapes and terminal symbols $Y_T$, we have in nats
\[
            I(X;Y_T,\text{disclosed tape})\le
                        n\ln Q\,e^{-\eta\gamma T}.
\]
Here is a direct linear proof. Pull all measurable linear functionals of the output back toward the input, retaining those combinations that annihilate the independent unknown noise terms seen so far. At a hidden replacement at $i$ restrict the subspace to functionals with zero coefficient at $i$. This lowers its dimension by one whenever the subspace uses that coordinate. Known overwrites and the transpose of each contact map cannot increase dimension. A subspace of dimension $d$ uses at least $d$ coordinates. The backward rate of dimension loss is thus at least $\eta\gamma d$. Conditional on the disclosed tape the hidden values generate uniform noise on their image subspace. Quotienting by this image is sufficient, and the pulled-back dimension bounds the number of input symbols that quotient can carry. Integrating proves the assertion.

Even the best fully mixing linear rule in \eqref{eq:pair} consequently fails at every fixed positive rate when such a fraction stays hidden and $T\to\infty$. This is a statement about independent missing values. A specially computed summary of the final offset could have a different size and effect. Producing a protected summary would itself be a task.

\section{A topology-sensitive upper bound for pair contacts}\label{sec:spatial}

Suppose now that the unordered pair $\{i,j\}$ meets at rate $w_{ij}=w_{ji}$, with $w_{ii}=0$ and $\sum_j w_{ij}\le\lambda$. No symmetry of the layout is required. Use the flow rank, giving an upper bound for any carried data. Let $\cut:[0,1]\to\mathbb R_+$ be a continuous concave function with $\cut(0)=\cut(1)=0$ satisfying
\[
             \sum_{i\in A,j\notin A} w_{ij}
                          \le n\,\cut(|A|/n)
                         \quad\text{for every }A .
\]
For families of systems a common majorant suffices. For $0<p<1$ define
\begin{equation}
      u(p)=\max\{x\in[0,1]:\gamma x\le(1-p)\cut(x)\}.           \label{eq:profile}
\end{equation}

\begin{theorem}[Cut profile]\label{th:cut}
As $n,T\to\infty$, $\mathbb E f_n(T)/n$ has upper limit at most $\int_0^1u(p)\,dp$. Moreover for any fixed excess over this bound the probability of exceeding it is exponentially small in $n$ as soon as $T$ exceeds a sufficiently large fixed time.
\end{theorem}
\begin{proof}
At a fixed state of the rank process let $S$ sample each site independently with probability $p$, and let $F(p)=\mathbb E_S f(S)$. Set
\[
    \xi_i=f(S\cup\{i\})-f(S\setminus\{i\}),\qquad
               x(p)=F'(p)/n=\mathbb E_S\sum_i \xi_i/n .
\]
The derivative follows by differentiating the multilinear expectation. At a pair, hold the sampled sites outside it fixed. In the quotient by those rows let $a,b$ indicate whether the two rows are nonzero. If both or neither are sampled, contact gives no change. With just one sampled, the new possible rank is one if either is active. Thus the mean gain is $p(1-p)\mathbf 1_{\{a\ne b\}}$. When $a\ne b$ the two $\xi$ values differ, irrespective of inclusion of the pair. When both rows are active but parallel, the two $\xi$ values can differ without any gain. Consequently
\[
         \gen F(p)\le n p\big[(1-p)\cut(x(p))-\gamma x(p)\big] .
\]
Indeed the instantaneous cut between the values zero and one of $\xi$ bounds the sum of the gains, concavity takes the expectation, and resets cost exactly $\gamma p F'(p)$.

Average over a duration $L$, take expectations and apply concavity. With $y(p)$ the expected time average of $x(p)$, the inequality gives
\[
                   \gamma y(p)-(1-p)\cut(y(p))\le 1/(pL).
\]
For each fixed $p>0$ the largest allowed value approaches $u(p)$ as $L\to\infty$ by compactness. Since $f_n$ is nonincreasing and $F(1)-F(0)=f_n$, integration gives the expected bound.

For the exponential assertion use finitely many equally spaced points $p$ strictly between zero and one. The compensated drift at any one point has jumps bounded by two and total rate $O(n)$. The same exponential estimate as in \cref{sec:upper} gives the time-average inequality with an arbitrarily small fixed additional error for $L$ large enough, with exponentially small exceptional probability. The pathwise time average of $x(p)$ is nonincreasing in $p$ by decreasing rank increments. Bound its integral by left-endpoint sums, using one on the first subinterval. The function $u$ is also nonincreasing, so these bounds tend to the stated integral. Take a fine fixed partition first, then sufficiently small errors and sufficiently large $L$. This proves the assertion for all $T\ge L$.
\end{proof}

\paragraph{Two computable choices.}
Every such pair graph admits $\cut(x)=\lambda\min(x,1-x)$. For $0<\alpha=\gamma/\lambda<1$, the bound is
\[
                   1-\alpha-\alpha\ln\frac{1+\alpha}{2\alpha}.
\]
In fact the upper root is $(1-p)/(1-p+\alpha)$ for $p<1-\alpha$, and zero for larger $p$. The value at equality is immaterial to its integral. For $\alpha\ge1$ the bound is zero. This gives a topology-independent threshold obstruction for systems consisting solely of pair contacts and independent replacements.

If $w$ is regular of row sum $\lambda$ and its smallest eigenvalue is at least $-\delta\lambda$, use $\cut(x)=\lambda(1+\delta)x(1-x)$. Subtract $x\mathbf 1$ from the indicator of $A$ in its Laplacian quadratic form to obtain this bound. The result is $\Phi(\gamma/(\lambda(1+\delta)))$. It is close to the uniform-contact law when $\delta$ is small. There is no claim here that the complete graph maximizes rank among all allowed graphs.
\section{A necessary supply of ancestors and descendants}\label{sec:tree}

\subsection{Counting messages through an event graph}

Write $m=J+\gamma$. Take a fixed interior interval $[-b,b]$ of the physical history. At a site a wire runs forward in time, breaking whenever a replacement occurs. Pool all incoming and outgoing wires at each ordinary proposal, even if that event would in fact do nothing. Add a source at the left boundary and a terminal at the right. Thus there is a directed arc of unit capacity between consecutive ordinary vertices along a site exactly when no reset intervenes, with the same convention at the boundaries. There can be multiple arcs. We may give the terminal reader all clocks, proposals, labels, random choices and fresh replacement values through the whole job. These are independent of the message. A directed cut of cost $d$ in this interval therefore gives at most $q^d$ distinguishable terminal messages for that fixed tape. Only arcs from the source side to the terminal side need to be supplied. A reset can inject a known value even into the terminal side.

Let $F$ be the maximum integral flow, equal to the minimum cut. A bound on $\mathbb E F/N$ for sufficiently large fixed $b$ gives a strong converse. Indeed $F$ concentrates within any fixed fraction of $N$ of its mean except with probability $\exp(-\Omega_b(N))$. Pad the superposition with null events to a homogeneous Poisson count of mean $2bmN$. Inserting one proposal or reset changes $F$ by at most $r$. A routing losing that event can discard all paths crossing the affected wires, and all remaining paths survive. Conditional on the count, changing one marked point thus changes the optimum by at most $2r$. Bounded differences, the Poisson count tail and the bound $r$ on consecutive conditional mean differences give the assertion. Combining with the conditional count $q^F$ proves exponentially small success at fixed excess density for uniform messages. A later subexponential interval of possible stopping snapshots costs a subexponential list factor on typical tapes by the list argument below. There is no auxiliary timing output channel. Indeed a fixed snapshot reader has at most one output per configuration visited. Over a deterministic interval of length $e^{o(N)}$ the number of events plus one is $e^{o(N)}$ except with exponentially small probability, by the Poisson tail at total intensity at most $Nm$.

\subsection{Branching bound}

At the central cut an occupied flow wire must have some ancestor at the left boundary and some descendant at the right. The events for these two directions are independent. Trace all possible descendants from a single site. With $h$ currently reachable sites, replacements kill them at total rate $\gamma h$ and proposals touching them occur at rate at most $Jh$. Each proposal adds at most $r-1$ sites. This count is dominated by a continuous-time branching process starting at one, in which each particle dies at rate $\gamma$ or splits into $r$ at rate $J$. For instance, match each reached site to a particle, charge a touching proposal to one such particle with padding of its remaining rate, and use any excess particles as independent surplus. The time-reversed ancestor experiment has the same bound.

The nonextinction probability of that process is the largest fixed point $\pi_r$ of $\pi\mapsto\rho[1-(1-\pi)^r]$. This follows by conditioning on the first event and taking the decreasing limit of the probabilities of survival to a given generation. The linear rate bound gives nonexplosion. The probability of a living particle at time $b$ therefore tends to $\pi_r$. Summing the two-sided bound over sites and taking $b$ sufficiently large proves the upper bound $\pi_r^2$. Strict concavity gives a positive solution exactly for $r\rho>1$, and then the solution is strictly less than $\rho$. At $r=1$ no new site can be reached and the limiting rate is zero.

For comparison the curve $\Psi_r(p,x)/(px)$ in \eqref{eq:psi} extends continuously to the closed square and is nonincreasing in both variables. For example, conditional on one binomial, taking the mean of the other count truncated at that value gives a concave polynomial in its success probability, by decreasing successive increments. Subtract the linear term and divide by that probability. Its maximum at $(0,0)$ is $r-1$, by taking the event with one selected position on each side to first order. This proves $\RR_r>0$ precisely at the same strict inequality. The matching autonomous statement will follow from the construction.

\section{A cut that accounts for competition at contacts}\label{sec:cut}

The branching estimate becomes exponentially close to $\rho^2$ at large $r$. The actual penalty from finite arity is larger. Paths sharing a recent contact compete for its available inputs and outputs. Here we use a family of cuts which can move an event to the other side of the cut depending on its available legs.

\begin{theorem}[Finite-arity penalty]\label{th:penalty}
For $P,F'$ independent with distribution $\bn(r,\rho)$, put
\begin{align}
   d_r(v)
     =2\rho\int_0^v \mathbb E\Big[
       \rho(e^{-x}-1)
       +e^{-v-x}(F'/r-\rho)-e^{-v+x}(P/r-\rho)
                       \Big]_+\,dx .                           \label{eq:penalty}
\end{align}
Here the positive part is \emph{inside} the expectation. At any growing read time, the density upper bound in \cref{sec:tree} can be replaced by
\[
                             \rho^2-\sup_{v\ge0}d_r(v).
\]
This holds for any incidence geometry, even without a lattice restriction.
\end{theorem}

\begin{proof}
Pad with null singleton operations to make the ordinary incidence at every site exactly $J$. Use the graph on $[-b,b]$ with $b>w>0$ and distinguish the inner strip $[-w,w]$. Events outside this strip will keep their chronological assignment to the cut, namely source side before zero, terminal side after zero. For each site $i$ set $P_i$ to one if the incoming leg at $-w$ comes from an ordinary vertex or the source boundary without a reset, and zero otherwise. Define $F_i$ by the reverse test at $w$. Condition on the two exterior strips only.

Let $e$ index supports of positive ordinary rates $\nu_e$, with $h_e=|e|\le r$. Write $P_e=\sum_{i\in e}P_i$ and $F_e=\sum_{i\in e}F_i$. For events of type $e$ at time $t$ inside the strip choose a deterministic assignment $y_e(t)$ in $\{0,1\}$ depending only on these exterior data, with one denoting the source side. Let
\[
                      y^0(t)=\ii_{\{t<0\}},\qquad
                      \delta_e(t)=y_e(t)-y^0(t).
\]
An arc from a vertex with value $y$ to one with value $z$ has cost $y(1-z)$. Expand this bilinear expression around the chronological assignment.

\paragraph{The linear terms.}
Conditional on an event of type $e$ at $t$, the linear coefficient of $\delta_e(t)$ is the expected number of its arcs going to the chronological terminal side, less the expected number of arcs into it from the chronological source side. At $-w<t<0$ this is
\begin{align}
  c_e(t)={}&h_e\rho(e^{mt}-1)
       + e^{-m(w-t)}(F_e-h_e\rho)- e^{-m(w+t)}(P_e-h_e\rho).
                                                            \label{eq:cost}
\end{align}
Indeed at site $i$ the expected outgoing contribution is
$\rho(e^{mt}-e^{-m(w-t)})+e^{-m(w-t)}F_i$, by the next ordinary event racing the resets. The incoming contribution is $\rho(1-e^{-m(w+t)})+e^{-m(w+t)}P_i$. For $0<t<w$ reverse time and interchange $P_e,F_e$, negating the result. No independence across participating sites is needed in these calculations.

\paragraph{The interaction terms.}
For two distinct events at $s<t$ on site $i$, the probability of the connecting arc, with those events inserted and the rest of the interior still Poisson, is $e^{-m(t-s)}$. This counts a separate arc on each shared site. Define
\[
                          Z_i(t)=\sum_{e\ni i}\nu_e\delta_e(t).
\]
The conditional mean change in the cut cost is exactly
\begin{align}
 &\sum_e \nu_e\int_{-w}^w c_e(t)\delta_e(t)\,dt
 -\frac12\sum_i\int_{-w}^w\int_{-w}^w
              e^{-m|s-t|}Z_i(s)Z_i(t)\,ds\,dt .                \label{eq:quadratic}
\end{align}
The insertion rule for the single and double sums follows also by conditioning on the Poisson count and distinguishing one or two ordered points. Multiplying the Poisson mass for count $l$ by $l$ or $l(l-1)$ gives the mass for $l-1$ or $l-2$ times the mean or its square. The other points are independent with their original law. This applies when both endpoints have the same type, with distinct times. There is no diagonal mass.

The integral subtracted in \eqref{eq:quadratic} is nonnegative for each site. In fact
\[
             e^{-m|s-t|}
       =\int_{-\infty}^{\min(s,t)}
                  2m e^{-m(s-u)} e^{-m(t-u)}\,du ,
\]
so the quadratic form is an integral of squares. Thus interactions cannot increase the mean cost relative to the linear expression, even though moving a particular pair of vertices can be harmful. The use of \emph{only the exteriors} to choose the functions is important here. It leaves the arc probabilities in the interior unchanged.

Choose $y_e(t)$ minimizing the linear term pointwise. Before zero the saving is $[c_e(t)]_+$, and after zero its time-reversed analogue. The expected savings add by time symmetry. We next bound them by binomial expectations irrespective of the rate graph.

\paragraph{Correlated exterior legs.}
Each vector $(P_i)$ is associated, meaning two increasing functions have nonnegative covariance. Indeed all tests are increasing when the nearest exterior ordinary time at each support moves closer to the boundary and when the nearest reset at each site moves farther away. These are independent scalar variables before the site tests, with a fixed convention for absent events. Association follows by induction on the variables from the one-variable covariance identity using an independent copy. The other exterior has the same property and the two are independent. Each indicator has mean $p_b=\rho+(1-\rho)e^{-m(b-w)}$.

For associated Bernoulli indicators of common mean $p_b$, their sum of length $h$ dominates $\bn(h,p_b)$ in convex order. To see this for a convex function $g$, write the expectation on adding the last bit $I$ to the previous sum $S$ as
\[
              \mathbb E g(S)+\mathbb E I\,[g(S+1)-g(S)] .
\]
The increment is increasing in $S$, so the expression is at least that obtained with an independent last bit. Repeat on the shorter sum, since averaging a translate preserves convexity. Apply this result separately to $P_e,F_e$ in the positive part of \eqref{eq:cost}. Divided by $h_e$, the resulting convex expression in a pair of independent binomial proportions has expectation at least that for $r$ trials. Indeed a size-$(h+1)$ sample mean is the average of its $h$-element leave-one-out means, using paired independent indicators. Jensen's inequality gives monotonicity.

Finally $\sum_e \nu_e h_e=NJ$. The chronological cut has expected cost $N(\rho+(1-\rho)e^{-mb})^2$ by the two independent tests at zero. Divide by $N$, let $b$ be sufficiently large at fixed $w$, and use the preceding lower bound on the saving with $p_b\to\rho$. Substitute $x=-mt$ before zero, $v=mw$, giving precisely \eqref{eq:penalty}. The concentration argument in \cref{sec:tree} applies to the minimum cost itself for each sufficiently large \emph{fixed} $b$. Choose $v$ for the desired fixed slack before this last step. This proves the theorem.
\end{proof}

\section{The first loss at large arity}\label{sec:large}

We now match the correction in \cref{th:penalty} to the achievable fraction. Throughout this calculation $J,\gamma$ are fixed and strictly positive. Write
\[
          \sigma=\sqrt{\rho(1-\rho)/r},\qquad Z\sim N(0,2).
\]

\begin{lemma}[Two calculations give the same coefficient]\label{lem:limit}
As $r\to\infty$,
\[
      \liminf\frac{\sup_{v\ge0}d_r(v)}{\sigma^2}\ge1,\qquad
                   \lim\frac{\rho^2-\RR_r}{\sigma^2}=1 .
\]
\end{lemma}

\begin{proof}
In \eqref{eq:penalty} take $v=A\sigma/\rho$ for fixed $A>0$ and set $x=y\sigma/\rho$. The variable inside the positive part divided by $\sigma$ converges in distribution to $Z-y$ by the binomial central limit theorem. Second moments are bounded uniformly on this fixed interval, so the expectations converge and can be integrated in $y$. This gives
\[
      \liminf\frac{\sup_v d_r(v)}{\sigma^2}
                  \ge 2\int_0^A\mathbb E[Z-y]_+\,dy .
\]
Let $A\to\infty$. The right side tends to $\mathbb E[(Z_+)^2]=1$, where the square is taken before expectation.

For the other calculation the region in \eqref{eq:rate} is contained in $(0,\rho)^2$, since the expected minimum divided by $r$ is at most $\min(p,x)$. Take the half of this square with $p\le x$. Points excluded from \eqref{eq:rate} satisfy
\begin{equation}
             \frac1r\mathbb E [X-Y]_+\ge p(1-x/\rho),
             \qquad X\sim\bn(r,p),\quad Y\sim\bn(r,x)           \label{eq:gap}
\end{equation}
with independent variables. This follows by writing the minimum as $X-[X-Y]_+$. The portion $x\le3\rho/4$ is entirely included for large $r$. Indeed at $p=x=3\rho/4$ the strict inequality for inclusion holds in the limit, and the normalized gain is monotone in each variable. For $p<\rho/2$ and $x>3\rho/4$ we have
\[
 \mathbb E [X-Y]_+\le \mathbb E X\ii_{\{X>Y\}}
     =rp\,\Pr\{1+\bn(r-1,p)>Y\}\le rp e^{-c r}.
\]
Here and below the exponential estimates follow from bounded independent summands. Thus excluded points in this portion have $1-x/\rho\le e^{-cr}$, of negligible area.

On the remaining portion write $x=\rho-\sigma y$, $p=x-\sigma z$ with $y,z\ge0$. The area element is $\sigma^2 dy\,dz$. Divide \eqref{eq:gap} by $\sigma$. For fixed $y,z$ the two sides converge to $\mathbb E[Z-z]_+$ and $y$, respectively. This follows by the independent binomial central limit theorem with probabilities tending to $\rho$, and bounded second moments. For domination, the normalized left side is at most $C e^{-c z^2}$ uniformly. Integrate the upper tail for $(X-Y)/(r\sigma)$, whose mean is $-z$ and whose deviation by $t$ has probability at most $e^{-c t^2}$, using $r\sigma^2=\rho(1-\rho)$. The right side is at least $y/2$. Hence the indicator of exclusion is bounded by $\ii_{\{0\le y\le 2C e^{-c z^2}\}}$, integrable on the quadrant. The equality boundary of the limiting test has area zero. By dominated convergence and symmetry the total lost area divided by $\sigma^2$ tends to
\[
                        2\int_0^\infty\mathbb E[Z-z]_+\,dz=1 .
\]
\end{proof}

The calculation compares two different mechanisms. In the converse, contacts within temporal distance of order $r^{-1/2}/m$ of the cut can have an imbalance of order $\sqrt r$ in their available legs. In the construction, two independent local rank counts compete near the corner $p=x=\rho$. The coefficients agree. Once the lower bound $\CC_r\ge\RR_r$ is established, \eqref{eq:sharp} follows by squeezing. In particular the minimum arity required for a density within $\varepsilon$ of the unlimited-arity supremum has leading scale $\rho(1-\rho)/\varepsilon$ as $\varepsilon\downarrow0$, under this optimization over hardware. The strictly positive gap at every fixed arity excludes a bounded exceptional subsequence.
\division{B}{Comparison for diffuse contacts}
\section{What survives a change in geometry}\label{sec:result}

Use $n$ sites and an interval $[0,T]$. On each subset $A$ of size one to $r$ make ordinary contacts according to independent Poisson processes with deterministic rate functions $\lambda_A(t)\ge0$. Assume $r\ge2$ and $\sum_{A\ni i}\lambda_A(t)\le J$ for every site, almost everywhere. Independently break each site's time line at rate $\gamma>0$. Use unit-capacity directed wire segments between successive contacts, with no passage across a break. At a contact any input can reach any output. Denote the maximum integral flow across the interval by $F_G(T)$, where $G$ specifies all ordinary rates. Let
\begin{align}
   \tau&=JT,\qquad
   \eta_{ij}=\int_0^T\sum_{A\supseteq\{i,j\}}\lambda_A(t)\,dt
                  \quad (i\ne j),\nonumber\\
        D_G(T)&=\frac1n\sum_{i<j}\eta_{ij}^2 .                    \label{eq:repeat}
\end{align}
If $L_{ij}$ counts the contacts of $i,j$ together, then
$\EE\binom{L_{ij}}2=\eta_{ij}^2/2$. Thus $D_G(T)$ is the expected number per site of unordered pairs of meetings with the same partner, counting at both ends. A meeting of several sites contributes separately to each constituent pair.

Call a design \emph{full} if almost every contact has size $r$ and the ordinary intensity of each site is $J$ almost everywhere. The uniform design $K_{n,r}$ assigns rate $J/\binom{n-1}{r-1}$ to every $r$-subset. Its expected flow fraction has a limit
\[
                    \UU(T)=\lim_{n\to\infty}
                                  \EE F_{K_{n,r}}(T)/n
\]
at each fixed $T$, as will also follow from the proof here. The parameters $r,J,\gamma$ in $\UU$ are fixed.

\begin{theorem}[Comparison]\label{th:compare}
For each fixed $T>0$,
\[
    \limsup_{n\to\infty}\EE F_G(T)/n\le\UU(T)
                    \qquad\text{if }D_G(T)\to0 .
\]
For full designs the limit is $\UU(T)$. These conclusions allow deterministic changes of the contact rates during the interval, without spatial symmetry or a connectedness assumption.
\end{theorem}

For the longer time statement put
\begin{equation}
  \RR_r=\operatorname{area}\left\{(p,x)\in(0,1)^2:
     \frac1r\EE\min\big(\bn(r,p),\bn(r,x)\big)
                              >(1+\gamma/J)px\right\},          \label{eq:area}
\end{equation}
where the binomials are independent. By \cref{th:uniform}, $\lim_{T\to\infty}\UU(T)=\RR_r$. At $r=2$ and $0<\alpha=\gamma/J<1$ this is $1-\alpha+\alpha\ln\alpha$, and at $\alpha\ge1$ it is zero.

\begin{theorem}[Growing durations]\label{th:growing}
Let $T_n\to\infty$.
\begin{enumerate}
\item If for each fixed $T$ some deterministic subinterval of length $T$ has $D_G(T)\to0$, then $\limsup \EE F_G(T_n)/n\le\RR_r$. Each fixed excess has probability at most $e^{-c n}$ with $c>0$ for all large $n$.
\item For full designs, if the \emph{whole} interval has
\[
                  (1+JT_n)=o\big(\ln(1/D_G(T_n))\big),
\]
with $D_G(T_n)\to0$, then $F_G(T_n)/n\to\RR_r$ in probability and mean.
\end{enumerate}
\end{theorem}

A uniform launch with $M_0$ equiprobable messages in $n$ letters of sizes at most $q$ has density $(\ln M_0)/(n\ln q)$. If an autonomous noisy machine uses the given proposal processes and hidden independent replacements, and one can recover that message from a late state with probability bounded away from zero, the first conclusion bounds its density even if all exogenous proposal and replacement tapes are granted to the reader. Conditional on these tapes, the letters on a minimum wire cut determine the late state. At most $q^{F_G}$ unambiguous messages can therefore be distinguished. Any fully reusable reversible computation with a late exact cut also retains the entire launch message. An intervention carrying a separately chosen bit may be fixed to one branch. Its value cannot supply a second copy of the message.

\begin{corollary}[A constraint on improving the rate]\label{cor:need}
Fix a density excess $\epsilon>0$. For some finite $T_*$ and constants $a,b>0$, every design supporting density at least $\RR_r+\epsilon$ through a growing observation time, with success bounded away from zero, must for all sufficiently large sizes satisfy
\[
     \frac1n\sum_{i<j:\ \eta_{ij}\ge a}\eta_{ij}\ge b
\]
on \emph{every} deterministic subinterval of length $T_*$ inside that time. Constants may depend on $r,J,\gamma,\epsilon$.
\end{corollary}

In particular a putative better design must do more than schedule nonuniform contacts with vanishing repeat probability. This is a necessary condition only. Proposition~\ref{prop:test} gives a search over finite prototypes with a small rate margin. This corollary limits which sequences of prototypes can witness an improvement.

\section{A quantitative local cut algorithm}\label{sec:local}

The qualitative locality of maximum flow on bounded-degree networks is known. In particular Cs\'oka and Pongr\'acz~\cite{local} give local algorithms for both flow and fractional cut. We include a short approximation for the value with a radius bound, to control the growing-time comparison. The iteration is a projected extragradient method for a bilinear saddle problem~\cite{prox}.

\paragraph{The finite network.}
Keep a directed arc from one ordinary contact or the launch end of a site to its next ordinary contact or final end if there was no intervening break. A broken gap contributes no arc. Keep the launch and final ends as separate degree-at-most-one vertices, with fixed labels 1 and 0 respectively. No other cut costs are needed at breaks. Give each contact vertex an unknown label $x_v\in[0,1]$. Write the array of tail minus head values on the retained arcs as $Bx+d$, using the fixed boundary values in $d$. For arc labels $y\in[0,1]^m$, let
\[
             \mathcal L(x,y)=\langle Bx+d,y\rangle,\qquad
             h(x)=\max_y\mathcal L(x,y)=\sum_{a=1}^m\pos{(Bx+d)_a}.
\]
Then $\min_x h(x)=F_G(T)$. Indeed rounding with one common uniform threshold cuts a given arc with probability equal to its positive part, and ordinary integral cuts are also allowed. Here $m$ is the number of retained arcs and $v_0$ the number of ordinary vertices. Each contact has degree at most $2r$, hence $\norm{B}_{2\to2}\le2\sqrt r$ by summing $(z_i-z_j)^2\le2z_i^2+2z_j^2$ with boundary differences set to zero.

\begin{lemma}[Local cost bounds]\label{lem:costlocal}
For each integer $s\ge1$ there are deterministic contact labels $\bar x$ using only graph distance $2s+2$ such that
\begin{equation}
                    0\le h(\bar x)-F_G(T)
                                   \le\sqrt r\,(m+v_0)/s .      \label{eq:localgap}
\end{equation}
The initialization and every step respect all rooted isomorphisms of the directed network with its boundary labels. The same finite local calculation is defined on infinite networks of these degrees.
\end{lemma}

\begin{proof}
Let $z=(x,y)$, $\mathcal A z=(B^{\mathsf T}y,-Bx-d)$, and $\Pi$ be projection on the product of the two boxes. With $z_0=0$ and $\theta=1/(2\sqrt r)$ take
\begin{align*}
             w_i &=\Pi(z_i-\theta\mathcal A z_i),\\
             z_{i+1}&=\Pi(z_i-\theta\mathcal A w_i)
                           \qquad(0\le i<s).
\end{align*}
Each projection clips individual coordinates. Each operator evaluation needs only adjacent vertex and arc variables. Use $\bar z=(\bar x,\bar y)=s^{-1}\sum_i w_i$. This gives the stated locality, even counting one contact step per evaluation.

For a feasible comparison $z$ the defining inequality of the second projection gives
\begin{align*}
 2\theta\langle\mathcal A w_i,z_{i+1}-z\rangle
  &\le\norm{z_i-z}^2-\norm{z_{i+1}-z}^2-\norm{z_i-z_{i+1}}^2.
\end{align*}
The first projection with comparison $z_{i+1}$ gives
\[
  2\theta\langle\mathcal A z_i,w_i-z_{i+1}\rangle
       \le\norm{z_i-z_{i+1}}^2-\norm{z_i-w_i}^2
                                      -\norm{w_i-z_{i+1}}^2 .
\]
Add and use $\theta\norm{\mathcal A w_i-\mathcal A z_i}\le\norm{w_i-z_i}$ and $2ab\le a^2+b^2$ on the missing product. Sum the telescoping bound, divide by $2s\theta$, and use bilinearity with the fixed boundary term to get
\[
        \mathcal L(\bar x,y)-\mathcal L(x,\bar y)
               \le \frac{\norm{z_0-z}^2}{2s\theta}
               \le \frac{\sqrt r\,(m+v_0)}s .
\]
Take $x$ minimizing $h$, $y$ maximizing against $\bar x$. This gives \eqref{eq:localgap}.
\end{proof}

Assign the cost of each gap to its site. The sum of the costs on one site is a local observable of the ordinary vertices of that site and their bounded neighborhoods. It is at most one plus that site's number of contacts. In particular, in the full model its second moment is at most $1+3\tau+\tau^2\le(1+2\tau)^2$. Also $\EE(m+v_0)/n\le1+2\tau$. Thus for the expected cost $C_s$ at a uniformly sampled site we have
\begin{equation}
          C_s-\frac{\sqrt r(1+2\tau)}s\le
                    \EE F_G(T)/n\le C_s.                       \label{eq:per}
\end{equation}
We use both inequalities on the true finite graph, and just the upper one when using labels computed with artificial extra branches.

\section{A tree of site histories}\label{sec:history}

\subsection{The comparison observable}

Make a rooted site with all of its rate-$J$ contacts over the interval and independent rate-$\gamma$ breaks. At each of its contacts attach $r-1$ new sites as participants. Each new site has that parent contact, and separately has its own independent rate-$J$ contact process and rate-$\gamma$ breaks over the whole interval. Each of its fresh contacts receives $r-1$ more new sites, recursively. The parent contact is one common vertex on all its participating sites. Use the same directed arcs as above. This is a tree in the bipartite description connecting site histories to individual contacts. The temporal wire graph includes breaks and the two boundary types. All finite neighborhoods are almost surely finite.

Apply the same $s$ local iterations and take the expected sum of arc costs on the root site. Call the answer $c_s(T)$. This needs only finitely many histories almost surely. In particular we do not optimize over infinite cuts, or count all the sites reached by a long path to estimate their capacity.

On an arbitrary actual graph, first increase each site's total contact rate to $J$ by inserting independent singleton contacts with the required deterministic rates. This does not change flow. For each actual contact of size $l<r$, including any added singletons, attach $r-l$ new artificial site histories according to the parent rule above, each with its own independent descendants. Calculate the labels in this extended graph and count \emph{only} the costs on the $n$ actual sites. Call their expected average $C_s^+$. It is an upper bound on $\EE F_G(T)/n$. Indeed all contact labels on the actual graph give a feasible fractional cut there and the additional terms are simply omitted. For a full design $C_s^+=C_s$. There is no claim that an artificially extended graph could be physically built without paying for the extra sites.

\subsection{The local coupling}

For integers $s,H\ge1$ set
\begin{align}
         B_* &=(H+2)(2r+2)^{2s+6}, \nonumber\\
         P_* &=B_*\,\exp(\tau)\,2^{-H}
                 +\big((2+rH)B_*^2+(r-1)\tau B_*\big)u,\nonumber\\
         E_* &=2(1+2\tau)\sqrt{\min(1,P_*)}.                   \label{eq:localerr}
\end{align}
All three depend on the indicated parameters, and $u>0$ bounds the integrated rate of any one pair.

\begin{lemma}[Repeated encounters]\label{lem:tree}
If all $\eta_{ij}\le u$, then $|C_s^+-c_s(T)|\le E_*$.
\end{lemma}

\begin{proof}
Start from a uniformly chosen actual site and explore the histories needed for the root cost. When a contact on a queried history is visited, record the identities of its partners, distinguishing actual and artificial sites. A site is \emph{named} when it first appears as a partner or is the root. Its history is \emph{exposed} when we reveal its remaining events. At a new event the other actual identities must be new names, distinct from all previously named actual identities. An event already revealed is used as the same contact, including when seen from different participants. A newly exposed nonroot history has one such parent event as long as the coupling is successful. Already exposed histories may be used as often as needed.

Query only histories required for the root arc costs through graph distance $2s+3$ from root contacts, in increasing distance order, with enough information to identify the boundary arcs. Whole histories are revealed on each new line. A site named at a distant event need not itself be exposed unless its history is needed. If the root has at most $H$ contacts, fewer than $B_*$ histories need be exposed. To see this, from at most $H+2$ initial vertices there are at most $2r$ graph neighbors at each step. Even querying all $r$ participants of each encountered vertex to determine its neighbors is covered by the extra powers in $B_*$. Space outside a local iteration's required neighborhood need not be completed. If there are no contacts the one root line suffices. The graph distance for this count ignores edge directions but respects breaks.

For the ideal comparison tree, the number of fresh contacts at any new exposure is Poisson with mean $\tau$. The chance some exposed history has more than $H$ fresh contacts, before the first $B_*$ exposures or termination, is at most $B_*e^\tau 2^{-H}$ by the generating function at two. On the intended successful construction there are at most $1+(r-1)HB_*$ names in total.

We give the rest of the coupling explicitly for the actual histories. Use the padded singleton intensities when exposing an actual site $i$. The still unexamined contact processes on supports avoiding all already exposed actual sites are independent with their original intensities. Indeed revealing a whole history reveals all the processes on supports containing that site, and the next site to examine is chosen from what is already known. The other processes remain independent, by induction on the number of exposures. In particular, even if a site was named at a previous event, the remaining processes just described retain their unconditioned distributions. The association of a contact with a prescribed parent causes no further query of the already revealed support.

For the new site $i$, supplement those remaining processes containing $i$ by independent fresh proposals on the supports involving a previously exposed site. This gives a rate-$J$ Poisson process of fresh events with the deterministic type probabilities at the event times. Disagreement due to one of the supplements costs at most $B_* u$ in probability at this exposure. A fresh proposal choosing any already named partner costs at most $(1+(r-1)HB_*)u$ by integration over all times. This includes the names of the other participants in the parent contact. These bounds are used before conditioning on success of the current exposure.

A final failure at this exposure is naming the same new actual partner in two different fresh contacts. Its probability is at most
\[
                  \frac12\sum_{j\ne i}\eta_{ij}^2
                          \le (r-1)\tau u/2,
\]
by counting pairs of events, since $\sum_{j\ne i}\eta_{ij}\le(r-1)\tau$. This argument does not assume that partner probabilities at an individual time are small. At each event all partners are distinct by definition. Break processes on fresh sites are independent. Artificial sites cause no collisions and their new proposals already have the ideal law.

Forget the identities, and assign the new branches to the $r-1$ child positions in any consistent order. The supplemented fresh times, with break histories and additional independent artificial descendants, furnish the independent tree exposures. This statement concerns the coupling before its failure test. There is no claim of exact Poisson laws conditional on a successful exploration. On success the actual extended neighborhood and ideal one agree, so the local costs agree. The sum of the above failure estimates is at most $P_*$. Each cost has second moment bounded by $(1+2\tau)^2$. Cauchy--Schwarz on the event of disagreement gives \eqref{eq:localerr}.
\end{proof}

For the uniform design all $\eta_{ij}=\tau(r-1)/(n-1)$. At fixed $s,T,H$ take $n$ to infinity in the lemma, then take $H$ to infinity. We obtain $C_s\to c_s(T)$. By \eqref{eq:per} every subsequential limit of the expected uniform flow fraction lies in
\[
    \left[c_s(T)-\frac{\sqrt r(1+2\tau)}s,\ c_s(T)\right].
\]
Taking $s$ arbitrarily large proves existence of $\UU(T)$ and the same enclosure of it for every $s$. This proof of existence uses no limit formula from \cref{th:uniform}.

\section{Controlling exceptional pairs}\label{sec:heavy}

For a few sites there may be a particular partner encountered many times. We first make the comparison using a modification of the rate graph. The modification need only be made on a larger finite experiment.

\begin{proposition}[A finite inequality]\label{prop:error}
With the notation in \eqref{eq:localerr}, every design satisfies
\begin{equation}
   \EE F_G(T)/n\ \le\ \UU(T)
      +\frac{\sqrt r(1+2\tau)}s+E_*+\frac{rD_G(T)}u .            \label{eq:main}
\end{equation}
For a full design the same error bounds the absolute difference. If every $\eta_{ij}\le u$ the last error term may be omitted.
\end{proposition}

\begin{proof}
When all pairs obey the bound, use the preceding coupling and the lower endpoint of the enclosure of $\UU(T)$ for the upper estimate. For a full design use \eqref{eq:per} and the upper endpoint for the other direction.

In the general case mark all supports containing a pair with $\eta_{ij}>u$. Their total integrated intensity is at most
\[
               \sum_{i<j:\ \eta_{ij}>u}\eta_{ij}
                                    \le nD_G(T)/u.
\]
Take $m_0$ independent disjoint copies of the design, with $m_0\ge\tau/u$. Keep unmarked processes. Replace each marked support of size $l$ across these copies by the $m_0^l$ choices of one copy index per participating original site. Give each such support intensity $\lambda_A(t)/m_0^{l-1}$ on an independent tape. The total incidence at each site and the support sizes are preserved. A heavy pair now has integrated intensity at most $\tau/m_0$ on any particular pair of copies. For any other pair the integrated intensity on any one copy pair is at most its original value, since the retained part is on the same copies only and the redistributed part is divided by $m_0$. Two copies of one original site never meet.

The graphs before and after redistribution share a common graph with all marked processes removed. Adding a contact cannot reduce flow since existing paths can pass straight through. One contact increases flow by at most $r$, by deleting the paths using it. Each experiment therefore has mean flow fraction within the same one-sided interval of length $rD_G(T)/u$ above the common mean. The original copies have the desired expected flow fraction. Apply the first case to the redistributed graph. This proves \eqref{eq:main}.
\end{proof}

In \cref{th:compare} take $s$ large, then $H$ large, then $u$ small, at fixed $\tau$. The term $rD_G(T)/u$ tends to zero. This proves that theorem.

\paragraph{Examples at full activity.}
At $r=2$, a regular degree-$d$ graph with each edge assigned rate $J/d$ has $D_G(T)=\tau^2/(2d)$. This includes bipartite graphs with no intra-part contacts, long cyclic arrays of overlapping neighborhoods, and disjoint cliques of order $d+1$. For full $r$-site meetings, suppose each site has exactly $d$ possible partners with equal aggregate incidence. Then $D_G(T)=\tau^2(r-1)^2/(2d)$. Both formulas use the integrated intensities and allow time variation preserving those averages and the pointwise budget. A time-dependent perfect matching used in $d$ equal-duration portions with no repeated edge also gives the first formula. These are still Poisson proposals during each portion. A deterministic guarantee that one operation takes place at a particular instant would be a different model.

\section{Duration, fluctuations and application to hardware}\label{sec:dur}

For an interval of duration $T$ the variance of $F_G(T)$ is $O_r(n(J+\gamma)T)$. Indeed condition on the Poisson count of all events with mean $\Lambda\le n(J+\gamma)T$. They are then independent marked points to be sorted by time, even at time-varying rates. Inserting or deleting one changes flow by at most $r$, so resampling a point costs at most $2r$. The conditional variance is bounded by $2r^2$ times the count by the independent resampling inequality. The conditional mean is $r$-Lipschitz in the count by adding points, so contributes at most $r^2\Lambda$ to variance. For fixed $T$ a deviation exceeding $\epsilon n$ has probability $e^{-\Omega_\epsilon(n)}$. Use the Poisson count tail at a small fixed multiple of $n$ above and below its mean, then bounded differences conditional on the count. The conditional mean differs from the overall mean by at most $r(|l-\Lambda|+\sqrt\Lambda)$ at count $l$. All constants are uniform in the network.

For the first part of \cref{th:growing} take a fixed $T$ with $\UU(T)$ as close as required to its limit from \cref{th:uniform}. Any full path uses a path through the chosen subinterval, so the overall flow is at most the subinterval flow. Apply \cref{th:compare} and the fixed duration deviation bound. This also establishes the indicated strong converse for messages by integrating the conditional cut argument over the event of the bound.

For the second part fix $\epsilon>0$ and take
\[
        s=\left\lceil\sqrt r(1+2\tau)/\epsilon\right\rceil,\qquad
        H=\lceil C(1+\tau)\rceil,\qquad u=\sqrt{D_G(T)}.
\]
The coefficient $C$ is fixed sufficiently large in terms of $r,\epsilon$. Then $B_*=\exp(O_{r,\epsilon,C}(1+\tau))$. In the exponent of $B_*$ the term depending on $H$ is only $\ln(H+2)$, so $C$ can make $B_*e^\tau2^{-H}$ exponentially small in $\tau$. All the terms in $P_*$ containing $u$ go to zero faster than any inverse power of $\tau$ by the hypothesis. Thus $E_*=o(1)$ and $rD_G(T)/u=o(1)$. Use the two-sided comparison, then let $\epsilon$ decrease to zero. Also
\[
            D_G(T)\ge\frac{\tau^2(r-1)^2}{2(n-1)}
\]
by the sum of the integrated full incidences and Cauchy--Schwarz. In particular $T=o(n)$ here. The variance bound proves convergence in probability.

For \cref{cor:need} take $T_*$ with $\UU(T_*)<\RR_r+\epsilon/4$. Fix $s,H,u$ giving an additional error less than $\epsilon/4$ in \eqref{eq:main} before the term $rD_G(T_*)/u$. Consequently for some $d>0$ every design with $D_G(T_*)<d$ on even one such interval has exponentially small probability of supporting the stated message rate, by the same cut and deviation bounds. For the rest, writing $\tau=JT_*$,
\[
      d\le D_G(T_*)\le a(r-1)\tau/2+
                  \frac{\tau}{n}\sum_{i<j:\ \eta_{ij}\ge a}\eta_{ij}.
\]
Take $a$ small enough that the first term is at most $d/2$, giving $b=d/(2\tau)$. The argument applies if a violating deterministic subinterval is selected separately for each design and size. No union bound over times is required.

\subsection{Using a large, fixed prototype}

Suppose for every large finite $n$ we have a full, time-independent design with $D_G(1)\to0$. Its components may be small compared to $n$. For any $R<\RR_r$ with $R>0$, choose a small fixed activity margin $\sigma>0$ so the area at $J-\sigma$ still exceeds $R$. Scale down the ordinary rates by $(J-\sigma)/J$. Use a fixed $e$ small enough for the strict finite certificate in \cref{prop:test}, then choose $2L$ satisfying the required margin-duration inequality. The limiting uniform mean at $2L$ is at least the area at that reduced rate by monotonicity. The full comparison at that \emph{fixed} interval therefore supplies a sufficiently large finite prototype meeting both strict rate tests. The construction of \cref{sec:hardware} adds its independent pair operations and builds fixed hardware using that one prototype.

In particular, it installs communication beyond the original prototype. Its geometry can have a very large fixed range. Neither disconnected pieces by themselves nor the auxiliary real-valued cut algorithm constitute reliable hardware. A fixed bounded interaction degree at every size generally gives nonvanishing $D_G(1)$. The operational use of the diffuse limit here takes place in choosing the hardware constants, before the computation size tends to infinity.
\division{C}{A processor with noisy control}
\section{Storage and access within a cluster}\label{sec:start}

Fix the witness of \cref{prop:test} for the rest of the construction. We reserve two intermediate rates $R_1=R+e$, $R_2=R+2e$ and a transfer margin $R_3=R+4e$. Fix the field from \cref{lem:transfer}, increasing it if needed. A cluster will store a coded file. Each step must be computed by the cluster, including decisions about which part of the file to read.

\subsection{The required interface}

A bottom processor has $2^M$ addressed data bits, a polynomial in $M$ additional mutable bits, including work and a bounded number of outgoing ports, and fixed wiring independent of data. The integer $M$ will be chosen sufficiently large after fixing the exponents. The elementary step has the form
\begin{enumerate}
 \item use work and incoming words to select one old data bit and one fixed wiring bit,
 \item use the replies and these same short fields to replace work, including the outgoing words, and optionally write one addressed data bit.
\end{enumerate}
The write address may differ from the read address. This step can be computed by a fixed finite table, even if evaluated serially in stages. The input extension will add rail samples and optional force commands. All the fields outside the $2^M$ data bits in this interface have size $\operatorname{poly}(M)$. The fixed exponents can be enormous.

We need the following realization. Time is divided \emph{in the proof} into slots of a fixed physical length $u$. Tests on the local tapes mark a slot bad with probability at most $e^{-M^6}$. During a maximal run of good slots there must be a consistent history of ordinary processor steps with gaps in $[u/100,u]$, including no unserviced interval longer than $u$ at the ends. It starts at launch as prescribed or after an interruption in an arbitrary state. An incoming bit at a step is guaranteed correct if the sending processor is good and holds that outgoing bit constant throughout the preceding $10u$, with the full lookback available. At any instant the data bits stable for $10u$ on both sides in the good interval, truncated at launch, must be recoverable by a fixed snapshot rule. No full-file service, timing flag, step marker, simultaneous reading by other processors or external knowledge of bad events is available to the apparatus.

\subsection{The physical cluster and its bit count}

Take
\[
          B=M^{10},\quad a=\lfloor R_2 B\rfloor,\quad Z=B^2,\quad
          Q=2^\nu\ge2r,\qquad
          p_0=\left\lceil\frac{2^M}{Z a\nu}\right\rceil ,
\]
with $Q$ fixed. One processor is a cluster of $B$ sites. Split the data bits into $Z$ stripes with fixed padding, each an $a$-by-$p_0$ matrix $X$ over $\FF_Q$. In each site, each stripe has a coefficient row $d\in\FF_Q^a$ and $p_0$ data symbols, normally $dX$. The important space decision is to let a single site \emph{also} work with one or a constant number of entire decoded stripes. In addition to the row storage each site has
\begin{itemize}
\item a validity field of $M^9$ bits, an active flag and a startup counter,
\item a copy of the processor's small controller fields, incoming buffers, a public version of its outgoing words and phase information,
\item working space for tentative fields, a bounded number of decoded stripes and a basis of up to $a$ independent coefficient rows with their corresponding payloads.
\end{itemize}
Everything is inside the same letter. We use a power-of-two alphabet with arbitrary bit strings and total defaults. Its size can be chosen to satisfy
\begin{align}
     \log_2 q&= Z(a+p_0)\nu+
                     O\big(a(a+p_0)\nu+\operatorname{poly}(M)\big),\nonumber\\
             \frac{B\log_2 q}{2^M}&=\frac{1+o_M(1)}{R_2}.        \label{eq:space}
\end{align}
Indeed the extra payload fraction is of order $a/Z$ and every fixed polynomial cost divided by $2^M$ vanishes. The controller is replicated at active sites, but it holds only a small fraction of the processor data. All fields can be reset together.

\subsection{Interpreting invalid letters}

In a valid letter a field of $M^9$ bits is all zero. An invalid letter is interpreted as an inactive site with zero rows and zero startup counter. A data contact writes valid outputs. A read, vote or attempt cannot turn an invalid site into a valid active one. A reset forging validity is a failure of the local test, even if its contents happen to be benign. This convention uses only the letters.

\section{From transfer to an autonomous machine}\label{sec:hardware}

The cluster size in \cref{lem:transfer} tends to infinity for the estimate. We choose a single sufficiently large size before building the machine.

\subsection{Three separate pair contact families}

Use the prototype copies and three independent uniform pair families, each of incidence $\beta=\sigma/4$. The first and second pair families, as well as prototype contacts, are called data contacts. Define the reference product $A(s,t)$ using the random linear matrices from \cref{lem:transfer} for the ordinary data row operations. The third family copies controls only, as specified below. The ordinary incidence so far is at most $J-\sigma/4$. Use the remaining margin for the directed reads, the paired input read when present and the one-site attempts. Choose $\delta>0$ with
\[
             (2d_0+1)\delta<\sigma/4,
              \qquad \mu=\exp(-M^7)
\]
and $M$ sufficiently large, where $d_0$ bounds the number of processor neighbors. Take $\mu$ smaller than the positive slack in this inequality. Each direction of reading costs $\delta$ at both endpoints, and a site has at most $d_0$ neighbors, giving $2d_0\delta$ before the optional input read. Its paired site pays only $\delta$. All contacts have size at most $r$, including the two-site pairs. Take $B=M^{10}$. The cluster is a finite block and all its supports have bounded diameter independent of the size of the computation.

Within a testing strip of length at most $20u$ in the processor protocol, take
\[
 \begin{gathered}
   w=B^3,\quad H=B^4,\quad b_0=B^6,\quad Z=B^2,\qquad
   L=3Z+4,\quad u=4L/\mu,\\
   R_2=R+2e,\qquad R_3=R+4e .
 \end{gathered}
\]
Here $L$ is the length of a control cycle, local to the processor proof. From here on $L$ no longer denotes the half-duration of the prototype. The strip has length $\exp(o(B))$. All asymptotic estimates in this section take $M$ large after the finite witness and field have been fixed.

\begin{lemma}[The graph used by the processor]\label{lem:rect}
Except with probability $e^{-\Omega(B)}$ on a strip, the following tests hold.
\begin{enumerate}
\item The data reference product, using all data contacts and zeroing breaks, has rank at least $R_3 B$ on every subinterval.
\item The data reachability relation on any subinterval of length at least $2w$ is a nonempty rectangle. Every starting site with any descendant can reach every ending site with any ancestor.
\item Each path in a time span of at most $5w$ has fewer than $H$ data contacts. Each path across at least $b_0$ has more than $H$. Every site has a data contact or a break in every duration $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use \cref{lem:transfer} both with and without the second pair family. Use the first conclusion with both. On each complete grid block of length $w$ select at least $R_3B$ disjoint paths through the whole block from the graph \emph{without} the second pair family. This selection uses only that first graph and is possible except with the stated probability. Treat the paths as going straight through contacts of the second family. Condition on the first graph. Leave all contacts of the second family unconditioned in the next three estimates.

From a given possible starting site grow the forward reached set in the actual data graph for the first third of the block. Until the set dies or hits a path, if the set is nonempty and disjoint, the conditional instantaneous rate of a second-family contact between a reached site and a site on a path is at least $\beta R_3$. Indeed one reached site already gives this rate. Both the reached set just before an event and a choice of such a site are determined by the conditioned graph and past second-family contacts. The chance of surviving the first third without ever hitting a path is at most $\exp(-\beta R_3 w/3)$. One can integrate the hazard between successive fixed first-graph events. Those events can terminate this avoidance test but cannot reenter it. A hit means the path can be followed to the end. The same estimate backwards in the last third holds for a terminal site with any ancestor.

In the middle third require each distinct pair of selected paths to receive a contact between their occupied sites in the second family. The two sites are distinct at each ordinary time. The probability of a miss for a given pair is $\exp[-\beta w/(3(B-1))]$. After a union bound over paths and endpoints the estimates show that a surviving origin can reach any surviving terminal. One can enter the first path, switch in the middle to the terminal's path if necessary, and follow it until the exit. Take the union over at most $\exp(o(B))$ blocks. Any duration $2w$ contains a whole block. Composing a rectangle with arbitrary relations on both sides gives a rectangle or the empty relation. Rank excludes the latter.

For short intervals count possible ordered sequences of $H$ contacts in grid covers of length $7w$. From each site the total intensity of one next step, counting output choices and ignoring skipped events, is at most $Jr$. Thus the expected count is bounded by $B(7wJr)^H/H!$ per cover. For the other direction any duration $b_0$ contains a grid interval of length $b_0/3$. Across one such interval a candidate path must also avoid breaks, giving an upper bound on the mean number with at most $H$ contacts of
\[
         B e^{-\gamma b_0/3}
                         \sum_{j=0}^H (b_0 Jr/3)^j/j!.
\]
The break probability along any contact-defined path comes from its one occupied site at each time. These estimates survive all the grid unions. Finally missed touches in a grid interval of size $w/3$ cost at most $e^{-\gamma w/3}$ per site, using breaks alone.
\end{proof}

\subsection{A genealogy for nonuniform contact networks}

The baseline population consists of all sites reachable via data contacts and surviving wires from any strip-start site. This set and its evolution depend only on the data graph. Only data contacts implement startup. With an active input all participants become active. With none, propagate one plus the maximum startup counter until $H$, when they all start active in a default state. An invalid replacement means cleared inactive state. A forged valid mark has probability at most $2^{-M^9}$ per replacement with the validity field and is charged separately. Single-site supports can follow these very same rules.

By \cref{lem:rect} the actual population equals the baseline after $b_0$ from arbitrary state, and from time zero on initialized launch. Indeed every long path acquires activity from an active input or counter growth. An active site without even an ancestor $2w$ earlier would have had to start up with $H$ touches since a recent clearing, violating the short-path bound. The rectangular relation and a crossing path then give a baseline ancestor from the start of the strip. The same facts exclude new startups after burn-in. For example the predecessor chain of a new startup must extend at least $2w$ backward, and a site on that chain at the startup inputs is reachable from the left end by the rectangle, so is already active. More precisely, for a proposed startup in the established interior, some input has a chain through the preceding $2w$ or would have counted $H$ contacts in at most $2w$. Apply the rectangle up to that input and the long-path rule from strip start. At equality of a burn-in boundary use the one-sided convention or allow an additional $2w$ of margin. With all sites active at launch the initial segment needs only the short-path exclusion.

At a data contact with active inputs choose a uniform active parent using independent marks. Copy the parent's small inherited control fields to the outputs. Add the following rule at a contact of the third family. If both sites are active, copy the corresponding fields of a uniformly chosen one to both. This includes captured control words, public state, phase, held matrices and inbox. It never changes a data row, a validity status, a startup counter or the active set. When switching into a different acquisition phase or target, clear the receiving acquisition buffer. Otherwise keep the recipient's acquisition buffer. The input trail is local and unchanged at these extra contacts. The new persistent input bit is the inherited bit, set also if the recipient's trail is positive. If either site is inactive, do nothing at this contact.

\begin{lemma}[Parent coalescence]\label{lem:coal}
Outside an event of probability $e^{-\Omega(B)}$, at the end of each complete grid block of length $w$ the baseline active population has a single common parent at its beginning.
\end{lemma}

\begin{proof}
Condition on the entire data graph and data parent marks. Use the baseline genealogy, ignoring attempts, so all active sites have active ancestors and there are no artificial startups. For any two baseline active endpoints trace their lines backwards through the data and third-family events. While distinct their current active sites meet by the third family at rate $\beta/(B-1)$ in reversed time, because its Poisson tape is independent of the data graph. On meeting they coalesce. Other events can move or coalesce the lines, and can never split a coalesced pair. At fixed data events both parent maps are prescribed. The probability the two lines remain distinct is bounded by $\exp(-\beta w/(B-1))$. Sum over $B^2$ pairs and grid blocks. Nonemptiness holds on the rank test.
\end{proof}

\section{Progress without a reliable clock site}\label{sec:clock}
Each site attempts a phase change at rate $\mu$. An attempt on an inactive site has no effect. An active proposer changes only its own control and auxiliary fields according to \cref{sec:program}, without changing a stripe row. Its candidate survives if its lineage takes over. Any $2w$ interval in the interior contains a complete grid block. Thus \cref{lem:coal} implies resolution within $2w$, provided no other attempt intervenes. The winning site at the time of an attempt is determined by the baseline graph and parent marks, irrespective of whether the two candidate values coincide. Throughout, a data contact acting on data means a data contact. The extra votes participate in the parent maps but never mix or generate rows.

For each directed edge between neighboring clusters every receiver site reads a uniform site of the sender at rate $\delta$. Equivalently each ordered pair has rate $\delta/B$, charging each endpoint. Independently use a rate-$\delta$ read per matched pair on the optional input line. Put clusters along a vertical column in segments of $B$ lattice sites. Neighboring columns are aligned. Both these proposals and all within-cluster proposals have bounded range.
\subsection{Attempt times and gaps}

On the strip assign to each attempt the index of the common ancestor from time $2w$ later under the baseline genealogy, choosing some fixed index if this test is undefined, nonunique or too close to an endpoint. This choice is independent of all attempt \emph{site} labels conditional on their times and the data contact, parent and reset tapes. Declare a win for matching that index. Thus, even before imposing the other good tests, wins form a Poisson process of rate $\mu$. Indeed conditional thinning of rate $B\mu$ has independent retention probability $1/B$ for each attempt. This construction avoids conditioning a Poisson estimate on successful settlement or on a later data-dependent calculation.

Impose the following additional tests on complete slots and their bins inside the strip.
\begin{enumerate}
\item No two attempts in the same cluster are within $100b_0$ of one another, and no attempt is within $100b_0$ of a deterministic slot boundary.
\item Each hundredth of a slot has between $L/50$ and $L/10$ wins.
\end{enumerate}
The first failure probability is bounded by $O(B^2\mu^2 u b_0+B\mu b_0)$ for a bounded number of slots, by counting ordered pairs and boundary hits. For the second, the mean is $L/25$ and the failure probability per bin is at most $2e^{-L/600}$. The artificially assigned indices at the edge can be used in these tests. In the actual interior all attempts have time to resolve. One may take strips with endpoints on slot boundaries throughout.

At launch the controller is common over the active set. After arbitrary damage, once the baseline is reached, $2w$ of copying without attempts restores a common controller from some previously active site. The boundary gap of $100b_0$ supplies this time before the first interior attempt. Metadata are normalized as specified in \cref{sec:program}. Between separated attempts the only surviving changes to the control state are the wins. In particular each win advances a phase by exactly one, independent of data. A complete cycle of $L$ phases is one virtual step. An interval of length $u/100$ meets at most three bins, so cannot contain two markers separated by $L$ wins. An interval of length $u$ contains at least 99 bins and hence more than $L$ wins. Thus gaps obey the bottom timing contract from any initial phase. The proof's use of future lineage to label a successful mutation does not give the machine a look at that lineage.

\subsection{Incoming words}

At a directed two-site read, if sender and recipient are active the recipient copies the current public word of the sender into the corresponding incoming register. Ignore the read otherwise. Copy these registers along the same parent lineage at data contacts and successful two-active-site votes. Attempts may capture a value for computation but do not clear or change the incoming registers. They are distinct from any held copy used in a controller calculation.

Here is a local test for delivery. For each integer time in the interior and each active site of a receiver, trace that site's single parent path for the preceding $w$ of physical time. If the baseline sending population was at least $R_3B$ throughout that window, require some directed read on this path from a baseline active sender during the window. Use the baseline processes determined on the strip by the two clusters' internal tapes. Conditional on those tapes, each specified failure has probability at most $e^{-\delta R_3 w}$ because the path at any instant reads from a uniform sender site at rate $\delta$. Take a union bound over endpoints, directions and integers. At an arbitrary later instant up to the next integer, all active lineages pass through the preceding integer in the established portion. Hence for a stable public word there is no undelivered bit past a lookback of $w+1$, provided the two actual baseline identifications hold there. Later reads from active sites with the same value do no harm. For the contract we use this test only well inside stretches of simultaneous goodness. A neighbor's failure does not affect the receiver's ability to make progress.

The winning mutation and genealogy arguments concern only inheritance of the controller and any captured values. The extra votes matter here only through the parent map. Conditional on the data and voter tapes and their parent choices, a traced line still has incoming attempts from a given direction at rate $\delta$, independently marked by uniform sender indices. The incoming registers need never be equal at different sites for a vote to resolve. Likewise the decoding buffers below can vary from one site to another until a particular proposal freezes its own result.

\section{Reading and regenerating a stripe using only small contacts}\label{sec:stripe}

The most important distinction is between copying a small controller to other sites and maintaining a coded file of much larger total size. The controller never contains the whole file. It reads or regenerates one stripe at a time while all other stripes continue to be mixed.

\subsection{Row operations}

At each data contact use all incoming coefficient and data rows, with inactive rows interpreted as zero. Usually apply the marked matrix of the reference product $A$ to each stripe, on precisely the participants of this contact. There is one exception. When the elected controller parent is in a generation phase for stripe $g$, holding the full matrix $X$ to write there, replace all participating output rows of that stripe by
\[
                               (d,dX)
\]
with independent fresh uniform coefficient vectors $d\in\FF_Q^a$. These are fresh marks of the local rule. All other stripes use ordinary mixing. If no input is active use zero rows for all stripes, consistent with their zero inputs. The activation rule and genealogy are independent of these coefficient choices. A one-site attempt does not itself change a single stored row.

During a long period of unanimous generation of the same stripe with the same $X$, every active site has been written as above after $w$ time, by the touch estimate of \cref{lem:rect}. A site reset after its last touch is inactive. Extra votes copy no rows. Thus at the end of such a period all active rows describe the same file, with independent uniform coefficients conditional on the contact, reset and parent tapes and a specified schedule of generation. The generation procedure is also able to restore a stripe whose old contents were completely inconsistent.

\begin{lemma}[Coefficient rank between visits]\label{lem:persist}
Use a strip and one of the phase schedules tested in \cref{sec:joint}. Fix a winning entry to Generate or Publish for a stripe and its tested anchor $s$ at $4w$ after that entry. At $s$ the most recent row operation at every active site on this stripe is fresh generation for the same held matrix. Include all remaining generations of this visit, even during failed attempts to leave it. Stop just before the first attempted entrance to a subsequent generating visit for this stripe, or at the end of the tested interval, whichever comes first.

On the good test the coefficient matrix has rank $a$ at every $t$ from the anchor through this range. It still has rank $a$ on the active sites at $t$ with a descendant at any specified later instant $t'$ of the strip, and hence on every superset. At launch the analogous claim holds for a fixed suitable initial matrix up to the first such attempted entrance within the launch test. No claim is made for arbitrary adaptive masks.
\end{lemma}

\begin{proof}
First prescribe the cluster tapes excluding the new coefficient rows, and a fixed mask saying which row operations will be generations. Treat the independent fresh rows at the active sites at $s$, and every fresh row produced later through $t$, as separate source rows of a matrix $D_*$ of width $a$. The coefficients at time $t$ are a linear image $A_* D_*$. Write $t_-$ and $t_+$ for the ends of the testing strip. We claim
\[
             \rk (A_*)_{S,:}\ \ge\ \rk A(t_-,t_+)\ \ge R_3 B ,       \tag{*}
\]
where $S$ is the set of active sites at $t$ with a descendant at $t'$, or all active sites at $t$. Indeed the reference trajectory from $t_-$ is zero at inactive sites at $s$ by the definition of baseline activity. Assign the initial formal sources there to be its actual active values. At every later generation assign the new formal source values to be the ordinary reference outputs that would be produced there. Each assignment is linear in the strip-start input. Thus the reference trajectory through $t$ can be reproduced exactly. At $t$ inactive rows again carry zero in the reference trajectory and rows with no descendant at $t'$ have zero transfer to $t_+$. The full reference transfer therefore factors through the indicated rows of $A_*$. This proves (*), including when generation of a new row replaces a useful old row.

For that mask and those times, each nonzero vector of length $a$ multiplied by $D_*$ gives a uniform vector of independent field elements. By (*) the probability of any rank failure is at most $Q^{a-R_3B}$. This comparison uses the entire transfer, without demanding that each individual row be innovative. Once the designated minimal set $S$ has rank $a$, every superset has it.

\paragraph{Which masks must be tested.}
It would be incorrect to condition on an arbitrary adaptively chosen sequence of writes and then treat its coefficients as independent. The following preassigned family suffices. Between successful proposals all surviving controllers have the same phase. During resolution of an isolated attempt the labels on active sites are just that phase and its successor, determined by the single-parent ancestry of the proposing site. Starting from any common phase at a slot boundary, the entire phase schedule on the part being tested is thus determined by the attempt labels, times, genealogy and that phase. There are $L$ possibilities at each such boundary. This does not fix any data, stripe values or query replies. The program in \cref{sec:program} has a prescribed sequence of phase \emph{types}. In each particular visit to a generation phase the addressed stripe is fixed for the life of that visit, including all failed attempts to leave it. A separate acquisition phase precedes entrance to that generation.

For each possible schedule, each visit, and each of the $Z$ stripe indices, test that visit as if it generated that stripe, including its transient elected parents while leaving the phase. Use the anchor $s$ at $4w$ after winning entry. Agreement takes at most $2w$ and each active site at $s$ has had a generating data contact since agreement, by \cref{lem:rect} and the absence of new startups in the established population. The attempt separation precludes an exit before $s$. After the visit, suppress all further generations of that same stripe in the hypothetical product. Test all terminal times up to the strip end. For the real stripe this product is correct until its next generation can begin. Such a next generation, including its uncertain entrance, will be covered by an explicit held value, and produces a new anchor before any possible need of its new rows. There is no enumeration over subsets of later visits. In particular the hypothetical product without later writes is tested also in the case that the decision to make such a write later depends on the file.

For a quantitative union bound, count only strips with at most $\exp(3M^7)$ events among the local internal tapes, attempts and directed reads involved. The excluded count has a smaller probability than $e^{-B}$ by the Poisson tail, since $u=4L e^{M^7}$. Endpoints $s,t,t'$ need only the intervals of constancy of the event graph, masks and rows, including the indicated one-sided limits. There are polynomially many choices in this event count, $B,Z,L$ and the fixed strip length in slots. The mask for each test is specified without consulting any coefficient vector. Every formal source in it uses a distinct fresh mark, including distinct output indices of a single contact. The resulting union of failure probabilities is $e^{-\Omega(B)}$, since $M^7=o(B)$ and $a\le R_2 B<R_3B$. Tests can be restricted to well-separated attempts, a valid baseline and the prescribed reachability conclusions, all independent of these marks. This proves the rank assertion for every actual choice from the tested family.

\paragraph{The initial record.}
At launch make every stripe use the same fixed $B$-by-$a$ full column rank matrix $D$ and the appropriate $DX$. A uniform random $D$ gives rank $a$ after the reference product to time $20u$ except with probability $e^{-\Omega(B)}$, by the rank result and the same union over nonzero vectors. Fix $D$ by averaging. A single test through this time suffices for all earlier readings, since the product factors through every required descendant set at intermediate times. Include this test only in the initial strip or slots needing the launch state. Its short extension is accounted for in \cref{sec:joint}. Subsequent masked products from a fresh anchor need no assumption on $D$.
\end{proof}

\subsection{Acquisition by a single proposer}

Each control phase of read type specifies one stripe. In a read phase each active site carries a basis of coefficient rows and their payloads for this stripe. On entering such a phase by a one-site attempt start with a cleared basis. At a data contact whose elected controller has this read phase, merge the offered bases from all active participants of the same phase and target, adding the actual incoming rows for the stripe and the corresponding new local row. Give each output a retained basis. Use deterministic elimination and fixed defaults for inconsistent data, keeping at most $a$ coefficient-independent rows with their payloads. This operation may discard a contradictory relation on an already damaged file. Only correctness for a coherent file will be required before the next complete sweep. At a reset or when leaving the read phase discard the local read buffer. It is separate from all frozen control fields.

Consider an attempt leaving a read phase at time $t$ after an uninterrupted unanimous period of at least $10w$. Take $s=t-3w$. By \cref{lem:rect}, every active site at $s$ having any descendant at $t$ has a path to every active recipient at $t$. All paths from those sites stay active. By \cref{lem:persist} the corresponding rows have rank $a$ when the stripe is in its protected interval. Along those paths the contact rule passes the span of the offered equations, so by $t$ every active proposer has enough independent equations to reconstruct $X$. For a path with no intermediate contact, the site's own row can be included at the attempt. Read buffers for a coherent acquisition contain only equations of the same $X$. No rows generated for a different value appear within this phase. Buffers created on a failed attempt to enter a read phase disappear with that attempt. A failed attempt to leave can cost some collected rows, but the next attempt has a new uninterrupted acquisition interval. This is why we use the complete ancestor set at one instant rather than counting scattered samples.

\section{In-place updates and their publication}\label{sec:program}

Here is the actual phase program. It is cyclic and never branches in its length, even on malformed data. Normalize fields to their ranges with deterministic defaults at use. In particular a malformed phase is an in-range phase under this interpretation. The held controller of an active participant includes a separate copy of the publicly exposed port bits, unaffected by the contents of the acquisition buffer. Only the specified publication changes these public bits. A proposal updates its own controller and the associated captures. A data contact copies the elected controller. Consequently during resolution the inherited small state at any active site is either the prior one or the particular proposer's candidate, except for explicitly changing buffers such as the inbox. All frozen arguments and results are part of the inherited state. No computation assumes all candidate values from different proposals agree.

\subsection{The phase cycle}

A row in the table is a control phase entered by one attempt. The named effect is made at that attempt only on the proposing site. A win is needed to establish it throughout the cluster. All data generation happens separately on ordinary data contacts, according to the \emph{current elected phase}. No later attempt is allowed by the proof event until long after the current one has resolved.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.22\linewidth}X@{}}
\toprule
Phase & Entry action and held fields\\
\midrule
Read $g$ & Clear the read buffer and acquire stripe $g$.\\
Hold $g$ & Freeze the solved matrix $X$, with a fixed default on failure.\\
Generate $g$ & Retain that $X$ for fresh generation on contacts. Keep the work and public words unchanged.\\
\midrule
Query & Capture the incoming registers, old work and any rail samples, select the data and wiring addresses and start a new acquisition of the queried stripe.\\
Target & Use the query solution and wiring bit to compute next work and the write descriptor. Freeze these as candidate results, keeping the old public output. Start a new acquisition for the target stripe. Use a fixed target and no changes for a null write.\\
Arm & Solve for the old target matrix $X$. Hold both $X$ and the new $X'$ obtained by the indicated one-bit substitution, if any. Keep the old public output. Carry out any requested side-rail force on this proposing site.\\
Publish & Carry the new work and new public words and retain $X'$ for fresh generation of the target stripe on contacts.\\
\bottomrule
\end{tabularx}
\end{center}
The first three phases occur once each for $g=1,\ldots,Z$ in that order, followed by the last four once. Thus $L=3Z+4$. The initial phase is Read 1, with the specified launch data and work. Every new acquisition starts with its own empty buffer, even if it has the same address as the preceding one. The generating phases are Generate $g$ and Publish. The public words remain fixed across all ordinary refreshes, through Query, Target and Arm. The actual stored values of the immutable short wiring and type used for this finite operation are fixed by the processor geometry. Pending work and its eventual public version are both charged.

\paragraph{Why a failed attempt cannot corrupt an old operand.}
While entering Hold or Arm the candidate may die. Neither phase writes raw data or changes public port bits. On a coherent record the frozen old matrix is the actual one by the acquisition result. If this attempt wins, all active controllers have that result before any attempt at generation. When entering Generate, even a failed attempt may cause some new rows, but it writes equations for exactly the same $X$ already held by every active site. When entering Publish, even a failed attempt may write equations for $X'$. At this point the corresponding Arm has \emph{already won}. It will never be reversed on the good interval. All attempts at Publish from this Arm use the same $X'$ and the same work. There is no concurrent acquisition of this stripe for another calculation.

The extra control votes of \cref{sec:hardware} preserve local read buffers in a unanimous acquisition. If a vote changes the acquisition, the discarded buffer cannot contaminate the new one. Voter contacts never interrupt data paths. To see the exact interval of protection, during entrance to either generating phase every active controller is one of the two adjacent states with the same target address. Both states hold a complete permissible value. The same property holds through any failed entrances and returns. Once generation wins, by $3w$ after that attempt all active rows are fresh for the held value, since agreement takes at most $2w$. Allow $4w$ for an anchor. This is much earlier than the first possible attempt to leave. From then until the next entrance to generation for this same stripe, \cref{lem:persist} applies, including while the current phase is being left. During that exit some sites can still be writing fresh rows, all for the protected value. If the first exit attempt fails, further exits have the same property. Between visits to that stripe all its ordinary contacts continue mixing. More precisely the preceding rank interval ends at the first attempt to enter generation, even if it loses. From that attempt until the new anchor, the predecessor Hold or Arm has already won. Every active site carries the held operand or its specified successor, and no read of the unprotected equations is scheduled. When the next acquisition can begin the new anchor is already in force. This covers every stage of a change even when generation writes a new value over rows not yet consistent with it.

\subsection{Virtual history and readout}

Mark the time of each \emph{winning} entry to Arm as the step of the represented bottom processor. This is a witness in the proof. The controller never reads a win flag. A failed Arm cannot alter the representation used by the next operation. On a win the query and target were obtained from the previously protected record, the complete new value and work have been computed, and no other step uses old data after this point. All subsequent attempts to publish use this result. In particular the step can be placed there even though the actual public ports still carry their old words for a short time.

The query capture precedes the marker by at most $u$ and the winning entry to Publish follows it by at most $u$, by the phase count. No tentative new port is ever exposed before the associated marker. All active sites expose the new word by $u+2w$ after that marker, unless another such marker has intervened. Failed entries to Publish can expose either valid version in the meantime. If a virtual bit remains constant through $10u$ before a receiving step on a good sender, then all active copies give that bit throughout the last $3u$ before that step. Indeed every publication of a differing earlier bit has completed, and intervening steps have the same bit at both endpoints. Applying the inbox bound in \cref{sec:clock} and the capture bound proves the full incoming-bit contract.

The fixed snapshot reader ignores inactive sites. When an active Hold, Generate, Arm or Publish is present, take the corresponding complete matrix from such a site as an override for that one stripe. Use $X$ in Hold, Generate and Arm, $X'$ in Publish, with a fixed tie order. There cannot be two different override addresses. The only two adjacent override pairs are Hold and Generate for the same $g$, and Arm and Publish for the same target. If two are present their possible differences are confined to the one committed write. In particular a failed entry into Arm supplies only the correct \emph{old} value. An Arm remaining during a failed entry to Publish can still expose that old value, within $u+2w$ after the step that actually changed it. At every interval of possibly inconsistent raw rows for an updated stripe, at least one such override is present until the rows are protected again. For every other stripe, solve from the actual rows by elimination. Return deterministic defaults off these conditions.

It follows that each data bit constant through the required $\pm10u$ window is returned correctly, simultaneously for any selection. Any transient difference corresponds to a real step in that window. The virtual controller need only exist as a consistent trajectory. External snapshots never consult a completed-step count or a decoded pilot state to decide whether a rare local attempt won.

\subsection{Return after damage}

At the start of a new interior following arbitrary damage, first use the population and common-parent estimates. Normalize any arbitrary inherited phase and metadata. Follow the ordered successes until a full traversal of Read 1 through Generate $Z$ has completed with anchors. No data stripe in this sweep is required to start correct. In each case one winning Hold determines its full $X$ regardless of earlier contradictory inputs. Its generation and anchor restore a legitimate code for that $X$. Initialization of the new read buffer on entering each read phase removes any previous equations. Once the whole sweep has run, all stripes are protected. The next Query, Target and Arm define a legitimate trajectory, possibly starting from arbitrary data and work. Publication restores the matching public words. Each subsequent full cycle maintains the invariant.

At most a constant number of slots of clean interior are needed for this return. More explicitly after the leading quiet gap at a slot boundary, one slot has at least $2L$ winning attempts. Two full slots suffice to pass the first encountered Read 1, finish a complete sweep and publish the next update. Allow four slots before using the trajectory at a recovered start. The same complete-sweep bound continually supplies recent anchors, including through long pauses of the simulated computation. Every stripe has an ordinary anchor within the preceding two slots once regular operation has begun. Any optional target writes have intervening anchors or an explicit override. This gives the short lookback needed to combine tests on overlapping strips.

\section{A late input through two-site contacts}\label{sec:receive}

For the continuation test only, equip each processor site in a designated input stack with one additional neighboring input site, present from launch and subject to the same full-symbol replacement rate. Initially these sites are blank. Each processor site reads its own input site at rate $\delta$, the last channel in \cref{sec:start}. A distinguished letter for one of the choices can set the corresponding rail on an active receiving site. No control program or data word on that site is otherwise changed by the read. Use distinct letters for zero, one and blank. Charge any replacement at an input site writing one of the two distinguished letters, whether used or not.

At a deterministic slot boundary $\tau$ after the established midpoint pause, the only intervention is placing the new encoded bit, by repetition, on these input sites once. No ordinary site is overwritten by the intervention. After that there is no further supply. The number of extra noisy sites and placements is $B V_S$ for a stack of $V_S$ bottom clusters. For one source stack at the ring height this is $\operatorname{polylog} k$, hence negligible in density but explicitly charged. A placement here supplies an encoded choice, with the same preparation for both alternatives up to this act. No claim of reliable amplification from a single transient, noisy bit is needed.

\subsection{A bounded trail followed by an inherited bit}

For each of the two alternatives keep a persistent bit and an integer in $[0,H]$ at each active site. A valid chosen read sets that bit to one and the integer to $H$. At a data contact propagate the maximum of the participating active integers, minus one with lower cutoff zero, to each new active output. Set the persistent bit to one when the resulting integer is positive. Otherwise inherit that bit from the chosen parent. At an inactive startup both fields are zero. Neither device alters the genealogy or phases. A replacement invalidates both as usual.

The persistent bit is sampled at Query together with the ordinary captures. A step can direct its rail to be forced to zero or one, or issue no force. Apply the explicit command on the proposing site at entry to Arm, retaining the \emph{current} value for no force. Other transitions never restore that bit from an old snapshot of work. With no live trail and no fresh input, the ordinary parent rule means that only a winning such mutation can change the common bit. Query for the next step is later than its resolution. Thus, in an uninterrupted good run, from initialized zero the samples stay zero in the absence of a pulse or a force to one. After recovery the inherited starting bits may be arbitrary, and any stale trail with no fresh input dies within $b_0$ by \cref{lem:rect}.

\subsection{Reception of a real pulse}

The already paid boundary gap excludes attempts within $100b_0$ of $\tau$. Take a small fixed physical duration $D>0$ with $D<w$. For a cluster in a good strip around $\tau$, conditional on its interior contact and reset graph, at least $R_3B$ sites at $\tau$ lie on paths across the whole strip by rank. They are active at $\tau$ and have descendants much later. With failure probability $e^{-\Omega(B)}$ at most $R_3B/2$ distinct sites have a data contact or reset during $[\tau,\tau+D]$. This follows by taking $D$ sufficiently small for a Poisson count bound, allowing $r$ touched sites per event. For the remaining candidates require that at least one sees no input-site reset in that short interval and a paired read therein. The conditional chance per candidate is at least
\[
                            e^{-\gamma D}(1-e^{-\delta D})>0
\]
independently across them. Failure is again exponentially small in $B$. These calculations can be used unconditionally by intersecting the good events, without conditioning paired reads on a future successful computation.

From such a receipt the reached site has a path to every active site at $\tau+3w$, by the rectangle property and the absence of an intervening touch to that candidate during the short interval. No such path can yet use $H$ contacts. Hence every active site has a positive integer on the correct rail and the correct persistent bit by then. Require also that every input site has reset by $\tau+w$, with failure at most $B e^{-\gamma w}$. Thereafter no further valid reading can occur in the absence of a charged spurious mark. All trails have disappeared by $\tau+2b_0$ by the long-path count. The inherited correct bit persists. The opposite rail stays zero on initialized uninterrupted operation.

For the tests at a slot, check the input-site replacements in its strip, the touch and delivery conditions around $\tau$ whenever the pulse is in a needed interior, and clearance of input sites. To cover arbitrary prior damage require also a reset at each input site in each complete grid interval of length $w$ in the strip. The extra failure probability is at most
\[
   24u\gamma B/q + e^{-\Omega(B)}+\exp(o(B)) B e^{-\gamma w}
                      <\tfrac12 e^{-M^6}
\]
for large $M$. This test ensures no stale distinguished letter from outside a strip can persist through burn-in. It permits the single declared placement. Use a common envelope for both choices.

The capture precedes the step by at most $u$. A successful explicit force without a pulse in the previous $4u$ therefore fixes subsequent samples until a conflicting command or pulse, including the pre-force sample at the conflicting step. On an interval good from $\tau-4u$ through $\tau+4u$ with no opposing force, samples at and after $\tau+4u$ are one on the supplied rail until opposed. A pulse between a Query and its Arm can leave that step's sample old, which is permitted. It cannot be undone by a stale captured value on a no-force step. The grouped renewal in \cref{sec:late} uses this precise promise. Make three pairs of rails with separate force bits, all set together for the designated choice by the same receipt. Extra votes preserve a live local trail and set its bit. Once they expire, all trails stay absent until another input or damage.

\section{Local tests and their consistency}\label{sec:joint}

Here are details of how the estimates give one contract for maximal good intervals. They also specify exactly what probability has to be paid for a return from damage. Number bottom slots from zero and truncate all negative times at launch. For slot $j$ use a testing strip from slot $j-8$ through the end of slot $j+3$. In particular its length is at most $12u$. Use grids starting at its left end for the reachability and genealogy estimates. For a source cluster impose the background tests of \cref{sec:receive} on \emph{every} strip, including the distinguished-letter exclusion and the reset in each complete $w$-grid interval at each paired site. Add the delivery and clearance tests wherever the pulse lies in a needed interior. The following are the tests.
\begin{enumerate}
\item Require no forged mark in the cluster and the stated count bound on local events. Require \cref{lem:rect} on the strip. Starting all sites active in the reference graph at the strip start, require the common parent test of \cref{lem:coal} on all complete grid blocks. Test the attempt gaps and the number of wins using its site labels as in \cref{sec:clock}.
\item For each common starting phase on a complete slot boundary after the burn-in, test the masks of \cref{lem:persist}. Use an anchor at $4w$ after each winning entry into a generating phase whose full uniform interval occurs inside the strip. Test also from launch with the initialized phase when the strip begins at zero. In those strips include the launch matrix test through $20u$. This event is a test on actual random tapes, with the deterministic $D$ fixed once for the design.
\item For incoming readings use the conditional path test of \cref{sec:clock} with the neighboring baseline computed on the same strip, only at the indicated integer times with full internal history. It uses no neighboring program, proposal outcomes depending on data, or remote inputs.
\end{enumerate}
One may omit tests in the last part of the strip for which the requested resolution margin is unavailable. The required parts for the central slot are well inside those limits.

The graphs and voter tests each fail with probability at most $e^{-\Omega(B)}$. The same bound holds for the union of coefficient tests. A forged reset in a strip has probability at most $12u\gamma B\,2^{-M^9}$. Attempt exclusions and win counts cost at most
\[
                 O(B^2\mu^2 u b_0+B\mu b_0+e^{-L/600}),
\]
with fixed factors for the bins. The incoming tests cost $\exp(o(B))e^{-\delta R_3 w}$. These terms together are at most $\tfrac12 e^{-M^6}$ for large $M$. The special input will use part of the remaining slack.

\paragraph{Why adjacent strips agree.}
The actual active set in a central slot equals the baseline of each good strip containing it with enough prior margin. This follows from the population proof using the \emph{actual} entering state, regardless of how that state was produced. Two baselines on such an overlap are equal also directly, since both have a surviving path across a common rectangular interval. Parent choices on that population are the same marked choices. The successful index of an attempt is the actual common ancestor from $2w$ later, independent of a strip's grid placement. Thus once in the interior, phase resolution, timing and ordinary steps have one interpretation through adjacent good slots. Older uncontrolled states need not be fitted twice.

If the first strip of a maximal good run starts strictly after launch, it has more than four full slots after burn-in before the central slot in which to restore the controller and data. If the strip reaches launch, use its tested initialized history with prescribed rows and work, even if an earlier slot was marked by a different test. Thereafter every acquisition and snapshot can use an anchor in the same strip, by the regular refresh bound of \cref{sec:program}, or the prescribed initial matrix. On a later strip one need not start the computation anew. Its estimates hold for the entering phase and for the recent anchors on the existing trajectory. A full input lookback at a receiving marker does not require storing the past $10u$ in one strip. Only the last $3u$ of public stability and the immediately preceding inbox test are used. At a marker in slot $j$ the full sender promise includes that slot up to the marker and the previous slots. The two tests for slot $j$ use identical strip boundaries, so the receiver tests the very baseline with which the sender agrees during the required interior. The sender's earlier good slots supply its public history. At a slot boundary use the slot just ended for a pre-step read. For a stable-bit snapshot the future margin is likewise a promise on the virtual trajectory, with the actual decoding using only the current word.

\paragraph{Causality.}
The observed physical evolution is a collection of time-independent local rules on finite alphabets. Only the proof classifies a candidate by its descendants. No physical action is predicated on that classification. At the final ring level, the adapted record is the running maximum of actual decoded prefixes in \cref{sec:ring}. The intermediate step markers are used for the deterministic correctness implications, without requiring the observer to know a future winning event.
\division{D}{Recursive simulation and memory}
\section{Building longer lived processors}\label{sec:tower}

The following construction takes unreliable low-level processors in place of physical sites. We give its details so the assumptions used in attaining the density are explicit. Time is now measured in units of $u$. Expand each vertex into a vertical row. The first child takes the four lateral connections and one vertical connection, the last child the remaining vertical connection. Thus degrees stay at most six and every edge projects to one vertex or one edge. Only communication edges matter for dependence.

\subsection{What one level offers}

Choose a large fixed integer $A$ by the circuit bound in \cref{sec:comp} and choose $0<\lambda\le 1/(10A)$. A large fixed integer $J_0$ is chosen after $A,\lambda$, and $M$ is chosen last. For $s\ge M$ put
\[
 m_M=12\lceil\log_2 M\rceil,\quad m_{s+1}=\lceil(1+\lambda)m_s\rceil,
 \quad z_s=s+m_s,\quad v_s=2^{m_s},\quad n_s=v_s-1,\quad f_s=\lfloor v_s/s^6\rfloor .
\]
For large $M$, $v_s\ge s^{12}$, $n_s\ge z_s^{10}$, and $n_{s+1}=O(n_s^{1+\lambda})$. Indeed $m_s$ grows at least geometrically, initially from $12\lceil\log_2 M\rceil$. Each level $s+1$ processor consists of $v_s$ consecutive level $s$ processors, a pilot and $n_s$ workers. Use a line with consistent orientations and fixed blank endpoints or a cycle, aligned rows at each level. A stack is one level-$S$ processor. Set
\[
                    V_i=\prod_{s=M}^{i-1}v_s,\qquad
                    F_i=\prod_{s=M}^{i-1}(\lfloor f_s/50\rfloor+1).
\]
There are $V_i$ bottom clusters in a level-$i$ processor. Each level-$s$ processor has
\begin{itemize}
\item $B_s$ addressed data bits, specified below, starting with $B_M=2^M$,
\item $w_s=n_s^{400}$ working bits including $r_s=n_s^{40}$ outgoing bits per direction,
\item an immutable wiring string of $c_s=n_s^A$ bits and a short type specifying the root flag, row position and one encoded bit of the parent type.
\end{itemize}
Its step uses two circuits. The first takes the work, incoming words and type and requests one old-data bit and one wiring bit. The second, with these replies as well, may replace the work and write one addressed data bit. The late input adds a constant number of short fields. All operations are total including on malformed states. At the bottom all mutable fields, use $L=2^M+\operatorname{poly}(M)$ bits as required.

\begin{lemma}[Recursive processor]\label{lem:recursive}
There are slots of length $T_s$ at each processor with tests using descendant tapes and their immediate neighbors. A slot is bad with probability at most $\exp(-M^6F_s/2)$. Tests at graph distance greater than two or more than 500 slots apart use disjoint randomness. The following contract holds.
\begin{enumerate}
\item On any maximal interval of good slots there is a consistent sequence of steps with gaps between $a_s$ and $T_s$, and no empty interval, including at either end, of length greater than $T_s$. Ordinary data and work are constant between steps. At launch the initial state is specified. On reentry it is arbitrary.
\item An incoming bit at a step at time $t$ is correct if the sender is good and holds that bit constant on $[t-10T_s,t)$ with a full lookback. Other inputs may be arbitrary, including different bits of one word. Use pre-step readings and post-step values. 
\item For a snapshot, select any set of data bits stable throughout $[t-10T_s,t+10T_s]$ inside a good stretch, truncated at launch. Read their fixed systematic descendants at time $t$, finally using only the individual cluster read rules. The number of errors on the entire selection is at most $\eta_M B_s$, where $\eta_M=O(M^{-5})$ uniformly in the level.
\end{enumerate}
Uniformly in $S$,
\[
       B_S\ge (1-o_M(1))V_S 2^M.
\]
At fixed hardware and as $S\to\infty$,
\begin{equation}
       F_S=V_S^{1-o(1)},\qquad
       T_S=V_S^{J_0+1000+o(1)},\qquad
       T_S/a_S=V_S^{o(1)} .                                  \label{eq:rates}
\end{equation}
The allowed circuits and their physical compilation are given in \cref{sec:comp}. Slots, omissions and step markers are proof variables only.
\end{lemma}

We prove the lemma by induction. The bottom case is \cref{sec:joint}, with the individual cluster decoder and $a_M=1/100$, $T_M=1$. We use the following fixed time margins. At a lift from $s$ let $a_*=a_s$, $T=T_s$, $U=T_{s+1}$ and put
\begin{equation}
\begin{gathered}
 D_0=2^{100z_s},\qquad \ell=C_0=2^{200z_s},\quad H=\ell^4,\quad P=2^{J_0z_s},\\
 G=2^{40s},\quad K_0=n_s^5,\quad R_0=1001 f_s,\qquad
 a_{s+1}=P C_0 H a_*/4,\qquad U=10^4 P C_0 H T,\\
 d=10^4 n_s^2 K_0 G T,\qquad d_*=d+10D_0 T .
\end{gathered}                                                   \label{eq:delays}
\end{equation}
Then $T_s/a_s=100(4\cdot10^4)^{s-M}\le2^{20s}$, $Ga_*>100T$ and
\begin{equation}
 10^8 R_0\max\big\{(d+2T)/(D_0a_*),\ d_*/(\ell a_*),\
       (\ell+1)T/(Ha_*),\ T/(C_0a_*)\big\}<1 .                    \label{eq:slack}
\end{equation}
For example $d/a_*\le10^4 2^{67z_s}$, $R_0\le1001\cdot2^{z_s}$.

\subsection{Paying for faults in a whole row}\label{sec:bad}

A bottom test now uses its own internal tapes, the internal tapes of its immediately adjoining clusters, the directed incoming-read processes and its private input sites if present. The neighbor's internal test uses no further neighbors to determine its baseline or its parent genealogy. Accordingly any higher test depends spatially on its descendants plus a layer of at most one neighboring bottom cluster. Two level-$s$ processors at graph distance greater than two in the logical processor grid have disjoint such tape sets. Here distance is measured on the communication graph, irrespective of geometrical near encounters in the folded layout. A bottom edge projects either to an edge or to one vertex on every coarser grid by the static port routing. Temporal padding of the bottom test is at most $30$ internal units on each side, allowing even the initial matrix test. At higher levels padding by $102T_s$ per side in common units is enough as before, since $100T_{s+1}+103T_s\le102T_{s+1}$. The directed reads with exogenous uniform site labels can be kept on the receiving tape.

Fix $c_0=50$. A radius-two ball has size at most $1+6+6\cdot5\le c_0$. Declare two child slots separated if their processors are more than two edges apart or their time indices differ by more than 500. Pairwise separated tests have disjoint tapes and hence are jointly independent. In the row test enlarged by $100T_{s+1}$ on either side require fewer than
\[
                            l_s=\lfloor f_s/c_0\rfloor+1
\]
pairwise separated bad child slots. A maximal separated collection then covers all marked slots by its neighborhoods, each spanning at most $c_0$ processors and $1001$ time indices. Hence there are at most $f_s$ affected processors in the row and at most $1001 f_s$ affected slots. The enlarged test contains at most $v_s(201T_{s+1}/T_s+2)$ candidate child slots. Counting ordered choices of the separated witnesses before exposing the tapes gives the recursion below. These are exactly the two deterministic bounds used for the pilot, transfer, agreement, coding and stable-copy arguments. No other part of the deterministic hierarchy relies on independence. In particular a processor must keep taking steps even if its incoming messages are arbitrary, which is why the clock test was independent of the contents of incoming reads.

With $T_M=1$ in units of $u$, the bad test probabilities now obey
\[
 p_M\le e^{-M^6},\qquad
 p_{s+1}\le(205v_s T_{s+1}p_s/T_s)^{l_s},\qquad
 p_S\le e^{-M^6 F_S/2},\qquad F_S=\prod_{s=M}^{S-1}l_s .
\]
The last estimate follows by the logarithmic loss estimate below, since $l_s\ge2$ and $\log(T_{s+1}/T_s)=O(s+m_s)$. More explicitly the loss after division by $F_S$ is bounded by $\sum_{s\ge M}O(s+m_s)/2^{s-M}=O(M)$. Since $l_s\ge v_s/(c_0 s^6)$ up to harmless integer factors,
\[
                  F_S\ge V_S\exp\!\left(-6\sum_{s=M}^{S-1}\ln s
                                                   -O(S-M)\right).
\]
This remains $V_S^{1-o(1)}$ with $S=O(\ln\ln V_S)$ and fixed hardware. All bottom constants, including physical time conversion by $u$, are fixed as the machine grows.

Enlarge a maximal good parent interval by $20U$ on either side, truncated at launch. Every subinterval of this enlargement of length at most $30U$ fits in one good test's extended portion. For example project its midpoint into the original good interval and take a containing or incident slot there. All comparisons below involving nearby periods, returns from damage and stable bits use this \emph{common} budget. We leave margins inside the enlargement for settling. This permits a trajectory through any length of uninterrupted good operation without accumulating errors from its distant past.

\section{Communication on the row}\label{sec:row}

At each step every nonroot processor, including a pilot, runs the following relays whether or not a data program is running. Reserve separate wires for every source, destination, direction and bit. A wire is a named sequence of registers on the unique specified path along a row, possibly crossing to the adjoining row and continuing inside it. Its next register never depends on its contents.

Each source in a row sends a public $O(z_s^5)$-bit word to every worker on that row. It carries the pilot sign, phase latches and serialized reports. In addition each worker holds copies of the at most six outgoing words of its parent. It sends the corresponding copy to all workers of the row on the indicated side. The pilot implements the lateral and first longitudinal crossings. The last worker implements the other longitudinal crossing. Paths use fewer than $3n_s$ hops. A directed edge carries wires within its own row and between at most a constant number of adjacent rows. Their count is
\[
                  O(n_s^2(z_s^5+r_{s+1}))=O(n_s^{43}).
\]
A processor uses its own static row position to determine this wiring. The same layout is used at every scale. An absent exterior input may be ignored. The count is a storage and serialization charge at this level, without introducing an extra physical edge.

\paragraph{Serialization.}
Divide each directed edge's wires into $K_0$ packets of at most $\lfloor r_s/2\rfloor$ bits each, using also $K_0$ distinct flag bits on the same port. There is room for these by the displayed count and $K_0=n_s^5$. A sender cycles packets. At the beginning of each packet it loads the indicated wires from their current sources or held relay registers, freezes the payload for $3G$ steps, and raises just that flag during the middle $G$ steps. Normalize an invalid timer by an in-range default on every step. A receiving processor copies the observed payload to that packet's held registers only on reading a unique high flag. It uses no purported addresses from the payload.

For a full normal packet the middle flag is seen high by the receiver on some step, since $Ga_*>100T$. If it can be read high at all after a full stable lookback is available on the link, some part of the preceding $10T$ touches its high interval. Adjacent flag intervals are separated by at least $2Ga_*$, and the whole $10T$ relevant to the data is inside the frozen payload window. Thus every accepted copy under those conditions is of the correct packet. The two sides need no relative phase. After arbitrary damage two full repetitions suffice to flush any partial starting packet and missing receipt. In particular any one bit stable on the sending end for $20K_0GT$ is held correctly at the end if both endpoints are good there. The first starting fragment and a one-step processing delay fit in the slack. Iterating over the paths gives correct raw delivery after $d$ of clean history, for each stable bit. No further guarantee is needed about what the receiver does during such a flush.

\paragraph{Filtering.}
Each destination updates a separate score per wire at each step, adding one for a raw one, subtracting one for a raw zero and clipping at $\pm D_0$. Read one for positive score only. Use the local value directly for a processor's own report. Suppose the source holds a bit stable and the destination is good for the interval of length $d_*$ preceding a read, in portions with the common budgets of \cref{sec:bad} for the involved rows. In the final $10D_0T$ any incorrect raw reading requires a marked child slot in its preceding $d$ along its path. At most $2R_0$ such slots occur across the two rows. They can affect at most
\[
                         2R_0(d+2T)/a_*<D_0/4
\]
samples, by \eqref{eq:slack}, out of at least $10D_0-1$. The correct extreme is reached even from the wrong extreme, and the total remaining opposition cannot reverse the sign. This proves delivery of stable reports. It allows \emph{all} paths to have used the same intermittently faulty relay. For an external word each recipient uses a bitwise majority over individually filtered copies from the sending workers. The hypothesis needed will be at least $n_s-f_s$ stable sender copies. It is the parent commit protocol that establishes that hypothesis.

\section{A schedule built from a fallible pilot}\label{sec:phase}

This part must ensure that the same ordered instructions occur for all the workers retained in a proof interval, even if the pilot is among the omissions. No pilot value by itself authorizes a computation.

\subsection{Rules and clean behavior}

The pilot alternates a bit every $H$ of its own steps. It normalizes malformed state at the first step after damage. Each worker counts consecutive samples of the same filtered sign, saturating at $\ell$, restarting at one on a change. It holds two latches $X,Y$ modulo $C_0P$. On \emph{every} sample with a full count it makes just the following assignment, using the other latch's vector of reports from \cref{sec:row}.
\[
             \text{low}\quad X\gets b(Y),\qquad
             \text{high}\quad Y\gets 1+b(X).
\]
Here $b$ chooses a shortest clockwise arc containing at least $n_s-f_s$ of the reported entries, using fixed ties. Unwrap the reported values in the half-open circumference centered at the start of the arc and take the median, reduced again modulo $C_0P$. If at least $n_s-f_s$ truthful reports fit one lifted interval of length $r'<C_0P/8$, the answer is in that interval. Indeed the chosen arc has length at most $r'$ and shares a truthful point, so every truthful point unwraps consistently and these values form a strict majority. If all recipients see the same arbitrary vector they get the same answer. Start with zero latches, empty counts and the pilot beginning low.

Call a half-pulse clean if all processors of the row are good there. In a full clean half-pulse all samples of the sign are correct after $d_*$ with slack for one step, so old-sign assignments stop. After a further $d_*$ and a step, the now frozen opposite latch vector is delivered identically. By $4\ell T$ all workers have made the prescribed assignment with that vector. The first clean half-pulse after damage can have premature writes from stale counts. Three additional full half-pulses suffice to restore a common pair, with $X=Y$ in low cores and $Y=X+1$ in high cores. This uses only that $(\ell-1)a_*>2d_*+4T$ and $Ha_*>8\ell T$. A full clean half-pulse in settled operation has a simultaneous core of length at least $Ha_*-4\ell T>Ha_*/2$ in its final portion, and each full period increments $X$ once. At a clean edge all workers have the same latches inherited from the preceding core. The initialized first low half-pulse has the needed entrance state.

\subsection{How much a disruption can change the count}

Consider the union of bad child slots. Count simultaneous slots on different children separately. Combine successive marks with separating gaps at most $40HT$ into a cluster. Extend each cluster to true pilot edges at least $5HT$ before its first and after its last mark, truncating at initialized launch. The clean stretches give such edges within another $2HT$ on either side, including at most $2T$ for normalization. The resulting brackets are disjoint. A bracket of $j$ marks has length at most $60jHT$. Brackets meeting an interval of length $10U$ in the needed interior fit in one extra $U$ on either side. A chain reaching farther would already require more than $R_0$ marks inside one tested portion. For a recovered interval start using the preceding $20U$ of padding. If this padding reaches launch, use initialization. Otherwise there is a clean stretch of length $100HT$ in the first $U/100$ of padding, by the mark bound and \eqref{eq:delays}. Start the argument at a settled edge there with $45HT$ clear on both sides. These choices avoid any assumption about the clocks at reentry. Use the last padding similarly for estimates on brackets meeting the end of a good interval.

Within a bracket call a worker honest if it has no bad slot there. This leaves at least $n_s-f_s$ workers. At the entrance all these workers have clean prehistory or actual initialization. Two opposite qualifying writes by honest workers cannot occur within $\ell a_*/4$. The intervals of their last $\ell$ matching samples have a common portion of length at least $\ell a_*/2$, since each spans at least $(\ell-1)a_*$. In that portion delete marked pilot slots with the following $2T$ and strips of length $d_*$ following these interruptions and ordinary sign edges. Include strips arriving from before that portion. One can take a subinterval of the stated length ending at the earlier write. In such a short interval there are at most $10(R_0+1)$ forbidden pieces of length at most $3T+d_*$ each. A clean pilot piece has at most one ordinary edge there because $Ha_*\gg\ell a_*+d_*$. By \eqref{eq:slack} there is a surviving interval longer than $T$. The pilot has one true value there, delivered correctly to both workers, and each must sample, a contradiction. At launch actual samples are required. If a portion crosses the clean entrance, its incoming histories have the same guarantee.

Group the honest qualifying writes in time into consecutive runs of one sign. Before the first write of each run the opposite honest latch vector has been frozen for at least $d_*$, by the separation just proved. At a clean entrance use the preceding core, and at launch use the first $\ell$ actual samples. The vector stays frozen throughout the run. Reporting the \emph{whole} opposite latch is therefore legitimate. The circular median stays inside the truthful range. A low run cannot increase the joint maximum of the two latches over honest workers, a high run can increase it by at most one, and neither can decrease the joint minimum.

Each run has a true sign witness in the last $\ell a_*/8$ before its first write, by the same deletion argument with the shorter interval. Opposite witnesses are ordered. In $60jHT$ there are fewer than $1000jT/a_*$ ordinary constant-sign segments, including the entrance fragments, interruptions and normalizations. Between interruptions the separation between true edges is at least $Ha_*$. Consequently if at entrance $X=g$ and $Y=g$ or $g+1$, all honest latches stay in one lift
\begin{equation}
                     [g,g+1+1000jT/a_*].                      \label{eq:bracket}
\end{equation}
The argument is inductive since this range is always below the unwrapping limit. Clean exit pulses restore all workers to common latches including those previously damaged. In particular their synchronized exit $X$ is at least the entrance $X$ in this lift. The sum of the widths in \eqref{eq:bracket} for the brackets under consideration is less than $C_0/100$ by \eqref{eq:slack}. This conclusion needs no bound on votes or latches of the omitted workers themselves.

\subsection{Turning local counts into ordered instructions}

Use $\lfloor X/C_0\rfloor$ before a worker step as a coarse label modulo $P$. After settling, every interval of length $U/20$ contains more than $100 PC_0$ ordinary advances. To see this, remove at most $60R_0HT$ bracket time and $O(R_0+1)$ endpoint half-pulses, then divide by the upper period duration $2HT$. The bracket estimate permits local recrossing of one coarse boundary. It prevents a crossing back over a whole intervening label. More explicitly the synchronized count is nondecreasing from core to core outside brackets and from bracket entrance to exit. In the lift of any complete label traversal, discard all fine values covered by bracket ranges and four additional neighboring values per bracket. Every other interior fine value crossed requires an ordinary simultaneous core, leaving at least $C_0/2$ such cores. This applies also across the wrap by using an unwrapped count locally. There are fewer than $R_0+1$ brackets on the needed local time span.

Separate distinct active instruction labels by at least four blank labels, including through wrap, and leave the first 100 blank. Take traversal boundaries in ordinary cores of blank label 20, starting with a launch prelude or discarding a recovered partial traversal. Exclude from the analysis of each traversal the workers with any bad slot within it or within $U$ on either side. This covers the entire bracket of any mark that could affect its phase analysis. The workers retained encounter all distinct instructions in order. Successive distinct instructions are separated by more than $d_*$ of common holding time. An instruction can repeat. Use separate argument and destination fields, including a separate temporary for copy-back or increment. Keep arguments and addresses fixed during repeated writes. For an incoming capture keep its last sample. Initialize every scratch value before use. Thus repetitions amount to one instruction, even when a threshold is recrossed. The omissions on any three consecutive traversals have union of size at most $f_s$ by \cref{sec:bad}.

Leave a blank band between all commits and publication with two labels $j_0-6,j_0$, each four or more labels away from any active one, with $j_0>P/2$. Choose it with the assembly of \cref{sec:comp}. In the proof arm at the first strict worker majority at the first label, then mark a parent step on the first subsequent strict majority at the second and disarm. A worker in a bad slot abstains, with the whole denominator fixed. Use only complete traversals after recovery. Each such majority has a witness retained for the entire traversal, and ordinary simultaneous cores ensure both majorities. A recrossing cannot rearm six labels away. Thus exactly one marker occurs in order after all retained commits and before any retained publication. It does not matter which workers constituted a majority. Gaps are less than $U/10$, including the launch delay, by the ordinary advance bound. Between successive markers there are at least $PC_0-4C_0$ intervening ordinary cores by removing the two endpoint labels, the exceptional widths and edge fragments. Their lengths give gap at least $PC_0Ha_*/4=a_{s+1}$. These markers witness consistency only. In \cref{sec:ring} we obtain an adapted causal count of actual ring progress directly from snapshots.

\section{Recovering state and compiling the processor}\label{sec:comp}

\subsection{Agreement and coding across workers}

A sender with a bad slot may offer different bits to different workers. Independently decoding those offers from an arbitrary initial state could leave the recipients with different words. First enforce agreement regardless of the old record. In the present section honest means retained for the entire traversal by the enlarged omission rule of \cref{sec:phase}.

For each offered bit use a phase-king agreement following Berman, Garay and Perry~\cite{phaseking}. Honest workers start with their received value from the source (the source uses its own). For external bits start with each worker's own capture. In each of $f_s+1$ rounds with distinct leaders, broadcast preferences, freeze the received vector, compute majority and count, and broadcast the leader's resulting majority. Adopt the leader's report except when the local majority count is strictly above $n_s/2+f_s$, in which case keep it. Fix all ties. Repeated writes use a separate temporary. Honest reports are delivered exactly by guarded broadcasting. If any honest worker retains a strong majority, more than $n_s/2$ honest votes favored it and any honest leader agrees. An honest-leader round therefore gives unanimity, preserved since $n_s>4f_s$. This accepts uniformly supplied honest values but still produces one common bit in response to an equivocating source. The operation is polynomial in $n_s$ guarded instructions per agreed bit.

Use the following systematic stripe code. Put
\[
 b=m_s+\lceil m_s/s^2\rceil,\quad d_{\rm in}=\lceil b/s^3\rceil,\quad
 p=\lfloor n_s/b\rfloor,\quad e=\lceil p/s^2\rceil .
\]
A binary inner code of length $b$ and dimension $m_s$ has distance at least $d_{\rm in}$ by greedy choice of parity-check columns. Exclude sums of at most $d_{\rm in}-2$ preceding columns. Their number is at most $2^{b H_2(1/s^3)}<2^{b-m_s}$ for all large $s$. Extend the row space to the required check rank by adding independent constraints if necessary and choose systematic coordinates by elimination. For distance one append zeros. Construction and nearest decoding by enumeration of $2^b$ strings cost polynomial work in $n_s$. Use $p$ groups for a systematic polynomial evaluation code of dimension $p-2e$ over $\mathbb F_{2^{m_s}}$, with remaining positions fixed fillers. It has symbol distance $2e+1$. An incorrect inner symbol costs at least $d_{\rm in}/2$ bit errors and $2f_s/d_{\rm in}\le e$, so any $f_s$ worker errors are corrected. For received symbols $y_i$ solve
$Q(x_i)=E(x_i)y_i$ with $E$ monic of degree $e$ and $\deg Q<p-e$. A solution exists by placing the incorrect points among the roots of $E$. Every solution has $Q=E p_0$ by the root bound at the correct points for the sent polynomial $p_0$. Divide and check, with a fixed default on failure. Field tables, linear elimination and all interpolation operations have fixed polynomial size in $n_s$. Message dimension
\[
 k_s=m_s(p-2e),\qquad k_s/n_s=1-O(s^{-2}+m_s^{-1}).
\]
One bit at the same address in each worker forms a stripe. Let
\[
 B_M=2^M,\qquad h_s=\lceil w_{s+1}/k_s\rceil,\qquad
 B_{s+1}=k_s(B_s-h_s-c_s).
\]
Use $h_s$ stripes for parent work, zero padding as needed. Reserve $c_s$ addresses per worker for private scratch without row coding. Remaining stripes encode parent data.

\subsection{One traversal}

All loops below have predetermined lengths. A broadcast uses a held copy, including when a worker will later change the original. Guarded subphases implement successive captures and assignments. Each traversal does the following.

\begin{enumerate}
\item Before using old columns, sweep \emph{all coded stripes}. On each stripe agree on each offered coordinate as above. Decode the resulting common vector and re-encode, with each worker writing its own bit. Use ordinary work for this step without prior scratch. This enforces one coherent word even after arbitrary damage. An already coherent state is unchanged since current and preceding omissions together have size at most $f_s$.
\item Each worker captures each incoming bit by majority over individually filtered reports from the adjacent row's workers. Agree from those local preferences. Decode the short parent type from a fixed stripe of static shares in ordinary broadcasts. For the optional late input include the special read defined in \cref{sec:late}. The preliminary sweep, capture order and agreement schedule are independent of the old state.
\item Copy the common work, type and inputs into each honest worker's own scratch by stripe decoding. Evaluate the two circuit lists for the parent step serially. They query one parent data bit and one parent wiring bit, each supplied by ordinary broadcast and decoding of its designated stripe. No further agreement is needed since restored stripes can now be wrong on at most the current omissions. All honest workers request identical addresses by induction over the common calculation, independently of their worker-specific write buffers. Buffer a single data-write descriptor, this worker's re-encoded parent work bits and the new outgoing cache. The additional force procedure of \cref{sec:late}, when present, precedes the marker.
\item Decode each data stripe before rewriting it with the optional single addressed change. Then commit the buffered parent work. Publish the new caches only after the marker band, maintaining the old ones until publication.
\end{enumerate}

At launch the columns and caches are initialized. On an arbitrary later good interval use the preceding $20U$ padding, either back to launch or for settling and a full fresh traversal with sweep. It yields one legitimate state from which the whole good trajectory follows. The padding is used only to establish the coherent entrance state. The previous-current omission union ensures induction through every rejoining worker. In this argument external inputs can first be arbitrary. Now if an adjacent parent is good with a virtual bit constant throughout $[u-10U,u)$ at a receiving marker, all but $f_s$ of the sending caches held that bit for $[u-U/2,u)$. A single tested enlargement covers all these publications and their omission padding. Many publications have completed and a future change cannot publish before its own marker. Each receiving capture is within $U/10$ before the marker and $U/10+d_*<U/2$. Thus the filtered receiving majorities are correct, and agreement preserves them. This proves the external-bit contract without imposing a relative clock phase.

For any selection of parent data bits stable on $[t-10U,t+10U]$ in a good interval (truncated at launch), the preceding completed refresh and all current sweeps write these same systematic values through $[t-10T,t+10T]$ in the children, apart from at most $f_s$ workers common to the entire selection. The nearby markers all refer to the same stable values. The simultaneous exclusion uses one tested extension for the preceding completed refresh, all nearby traversals and their omission padding. The other workers are good through the smaller interval. This is the copy property used for snapshots.

\subsection{Fitting all static descriptions}\label{sec:compile}

At each level use two lists of NAND instructions for a single step, the second list receiving the two reply wires. For a nonroot the step is one guarded subphase of its parent simulation together with all always-active communication and timing actions. It computes both query addresses, never looking up the long strings inside its own circuit. Parent circuits are evaluated by the workers with one fixed-wiring bit per loading subphase, separate scratch reads for each operand, and one fresh scratch write per result. Buffers are loaded one address at a time using ordinary work to transfer data. Held query results go to scratch for the second list. Accumulate required encoded work parity bits by the binary generator matrix with fresh temporaries. The step lists for a given row are identical across workers, with the parent type an input. Wiring shares do vary.

The size of these single-step circuits is bounded by $O(n_s^{d_1})$ for some \emph{absolute} $d_1$, independent of the subsequent choices of $A,J_0$. Here is the order of these bounds.

\begin{itemize}
\item $\log_2 B_s\le M+\sum_{i=M}^{s-1}m_i\le M+m_s/\lambda$. Together with $\log_2 c_s\le A m_s$ and $\log_2 P=J_0z_s$, every address, loop counter or phase number fits $O(z_s^2)$ bits once $M$ exceeds $A,J_0,1/\lambda$. Only these lengths enter a single step. Use rectangular loops with phase number determining the instruction, loop and subphase by quotients and remainders by fixed binary lengths. No multiplexer over $B_s$ or $c_s$ is needed.
\item Packet/path tables, receipt registers, filter states, caches, leader scans, field tables, parity matrices and elimination circuits on $O(n_s)$ symbols all have constant polynomial size. There are $O(n_s^{43})$ logical wires, up to $O(z_s^2)$ state per filter, and $O(n_s^{399+400\lambda})$ encoded parent work bits per worker. All such work buffers fit $w_s$, as $400\lambda<1$. The larger private scratch is charged against data. A fixed multiplexer over the $n_s$ worker positions suffices. Use only $\lambda\le1/1000$ in bounding all degrees. For instance stripe vectors, field tables, intermediate elimination arrays and temporary word-address registers can each use well below $n_s^{10}$ bits with one stripe processed at a time. At a root used for computation the required local circuits have size polynomial in the logarithm of the module count per block, as detailed in \cref{sec:contract}. Choose the height so that this polynomial fits the same degree bound in $n_S$. In particular the layer count is distributed. For storage the root step is the identity.
\item Choose $A>410$ exceeding the required degree by at least five. Pad each list to $n_s^{A-2}$ instructions with designated output wires and $O(A\log n_s)$ bits per instruction. Both next-level lists fit within $c_s/2$ by $(1+\lambda)(A-2)<A-1$. The secondary wire, type, operand and temporary storage fits the $c_s$ private scratch. Place a systematic coded share of the parent wiring in the other half of the worker wiring. It needs $\lceil c_{s+1}/k_s\rceil=O_A(n_s^{(1+\lambda)A-1})+1<c_s/2$ bits, with one separate short-type share. Fix these static data recursively from the root down. They depend only on geometry and circuit sizes, never on the instance. At the bottom a selector over all finite data and wiring addresses may be expanded into the fixed site rule.
\item The number of coarse labels on a traversal is bounded by $(B_s+1)n_s^{d'}$ for some fixed $d'$ depending on $A$ and \emph{independent} of $J_0$. Indeed the logic uses a fixed number of sweeps over the $B_s$ addresses with polynomially many subphases per stripe, and padded circuit evaluation, outgoing capture and buffers of polynomial total length in $n_s$. No step traverses the padded timing interval, it only reads its phase number. Consequently the logarithm of the label count is at most $M+m_s/\lambda+d'm_s+O(1)$. Choose $J_0$ sufficiently large to give all programs room in $2^{J_0 z_s}$ with the leading and trailing blanks, all commits before a marker band near $3P/4$ and publication well after it. Then increase $M$ to cover all previous size margins. No circular self-description is required.
\end{itemize}

In particular a worker holds one coded bit of the parent's type, which has $m_{s+1}+2$ bits and fits in one stripe. The pilot need not hold a share. This type itself includes one bit of the type one level up. Each worker holds both next-level circuit lists in full, independently of its private encoded share of the next-level wiring string. Neither the vote relays nor the timing rules rely on reconstructing an ancestor's index first.

The bottom has a fixed finite alphabet and finitely many fixed spatial types and transition tables. No higher-level record is a physical black box. A one-step circuit evaluating a higher step never reads its own data by an uncharged large fan-in gate at that higher level.

\subsection{Finishing the bounds}\label{sec:finish}

For sufficiently large $M$, $B_s\ge n_s^{A+2}$ inductively. It holds at the bottom and $B_{s+1}\ge n_s B_s/2$ propagates it since $(1+\lambda)(A+2)<A+3$. Thus
\[
 \frac{B_{s+1}}{v_s B_s}
 =\frac{k_s}{v_s}\left(1-\frac{h_s+c_s}{B_s}\right)
 =1-O(s^{-2}+m_s^{-1}+n_s^{-2}).
\]
The product is bounded away from zero, and can be made close to one as $M$ increases since $\sum_s1/m_s=O_\lambda(1/\log M)$. In particular $B_S=\Theta(V_S)$ with constants including $2^M$. To bound literal errors on stable data bits, at descent to level $s$ discard every descendant of each of at most $f_s$ omitted workers in each visited parent. There are at most $V_S/V_{s+1}$ such parents and each worker costs at most $B_s$ bits. The fraction lost is bounded by
\[
 \sum_{s=M}^{S-1}\frac{V_S f_s B_s}{V_{s+1} B_S}
 \le 2\sum_{s=M}^{\infty} f_s/v_s=O(M^{-5}).
\]
This proves the claimed $\eta_M$ for any simultaneous selection. The terminal read uses a single local cluster decoder per bottom file. No fault locations are supplied to the reader.

Finally $\log_2 V_S=\sum_{s=M}^{S-1}m_s=\Theta_\lambda(m_{S-1})$, $S=O_\lambda(\log\log V_S)$ for fixed hardware and large $S$, and $\log F_S\ge\log V_S-6\sum_{s=M}^{S-1}\log s-O(S-M)$. The sums of $z_s$ and $m_s$ differ by $O(S^2)$. Use \eqref{eq:delays} to obtain \eqref{eq:rates}. This completes the induction and the proof of \cref{lem:recursive}.
\section{A static store at every large size}\label{sec:pack}

\subsection{A high-rate code for a snapshot}\label{sec:outer}

Fix a small rational $\varepsilon>0$. For all large bit lengths $L'$ there is a systematic binary linear code of length at most $L'$, dimension at least $(1-5\varepsilon)L'$ and minimum distance at least $\Delta L'$ for a constant $\Delta>0$ depending only on $\varepsilon$. It can encode in polynomial time in $L'$ and working space polynomial in $\log L'$ when allowed repeated reads of a message and a write-only output. We will use the space bound on the ring.

Here are details. Put $v=\lceil\log_2(L'+1)\rceil$, $b=v+\lceil\varepsilon v\rceil$, $p=\lfloor L'/b\rfloor$ and $e=\lceil \varepsilon p\rceil$. Use the systematic polynomial code on $p$ points with $p-2e$ message symbols over $\FF_{2^v}$. Encode each symbol by a binary systematic linear code of length $b$, dimension $v$ and distance at least $\lceil\beta b\rceil$, taking $\beta>0$ small with $H_2(\beta)<\varepsilon/(1+\varepsilon)$. The greedy parity-check argument of \cref{sec:comp} applies. The dimension is $(p-2e)v$ and distance at least $(2e+1)\lceil\beta b\rceil$. One can use $\Delta=\varepsilon\beta$. Move the systematic coordinates to the front in a fixed order. Shorten the message by zero padding if desired. We use only a fraction of the product distance for decoding.

For the bounds here use fewer than $\Delta L'/4$ binary errors. They give at most $2(\Delta L'/4)/(\beta b)\le e$ symbol errors for large $L'$, within the polynomial decoder. To encode in small working space, find a degree-$v$ irreducible binary polynomial by enumerating candidates and testing lower degree divisors. Generate the small inner check matrix by the greedy rule. All these enumerations have polynomial time in $L'$ and use counters and arrays polynomial in $v$. A field symbol at any desired point can be computed by the interpolation sum from the systematic symbols, generating each product one factor at a time. No full evaluation table is needed. Thus one can also produce the nonsystematic positions alone, by ordered writes with repeated message scans. The time bounds may be large powers but are fixed.

\subsection{Selecting a height without a divisibility assumption}

For static memory we use a small flexibility in the choices of $m_s$. Every preceding bound continues to hold for
\[
       (1+\lambda/2)m_s\le m_{s+1}\le (1+\lambda)m_s+1
\]
with integer $m_s$. For the circuit address and period estimates take $2m_s/\lambda$ in place of $m_s/\lambda$, and choose $J_0,M$ accordingly. The lower growth bound still gives the convergent loss sum. At the bottom the fixed upper limit on $m_{M+1}$ and the finite sizes of bottom wiring and types allow a finite set of physical rules for all these choices. Upper-level parameters that vary are carried by recursively compiled static descriptions.

For target site count $N$, let $y=\log_2(N/B)-2\log_2\ln N$. For large $N$ choose an integer $h$ and $\alpha\in[0.6\lambda,0.9\lambda]$ such that
\[
                m_M\sum_{j=0}^{h-1}(1+\alpha)^j=y .
\]
Indeed the image intervals for successive $h$ eventually overlap, since the larger base raised to $h$ eventually dominates the smaller raised to $h+1$. We have $h=O_\lambda(\ln\ln N)$. Use $S=M+h$ and $m_{M+j}=\lfloor m_M(1+\alpha)^j\rfloor$. The permitted ratio bounds hold when $M$ is large since $\lambda m_M$ can be taken larger than 100. Thus
\[
        2^{y-h}\le V_S\le 2^y,\qquad
        F_S\ge V_S \exp\!\left(-6\sum_{s=M}^{S-1}\ln s-O(S-M)\right)
            \ge N\exp(-C_1\ln\ln N\cdot\ln\ln\ln N).
\]
Only the resulting integer widths are needed. The same choice can be found by a finite search over widths. There is no real number supplied to a processor.

\begin{proof}[Storage conclusion of \cref{prop:test}]
Fill a line with $\lfloor N/(B V_S)\rfloor$ full stacks, leaving fewer than $B V_S\le N/(\ln N)^2$ unused noisy sites. Have each root hold its full data unchanged and continue all lower-level activity. In its $B_S$ data bits place the code of \cref{sec:outer}, with $L'=B_S$. Fix $\varepsilon$ sufficiently small and then $M$ sufficiently large so that $\eta_M<\Delta/8$ and the density after the outer code exceeds $R_1$. This is possible since the total density before that code tends to $R_2$ uniformly in $S$ by \eqref{eq:space} and \cref{lem:recursive}. With the unused sites charged the density still exceeds $R$ for large $N$. Bits may be left unused or fixed in any message convention requiring fewer.

Take $C>C_1$ in \eqref{eq:duration}. Test all root slots through the chosen horizon and an additional $12T_S$ in internal time. Physical time is converted by the constant $u$. The number of tests is at most $N$ times a fixed multiple of one plus the horizon. By the bound on $F_S$, its logarithm is $o(F_S)$. The union of bad root slots has probability $o(1)$. On the complementary event, at every time the same snapshot decoder takes the systematic descendants and applies the outer correction. Even all errors on the selected positions together fit the budget. Static data are stable on every required interval, with the launch convention for early reads. This proves the claimed simultaneous and uniform guarantee.
\end{proof}
\division{E}{Computation in three dimensions}
\section{From stacks to three-dimensional blocks}\label{sec:contract}

We now work at the scale of a block. Put $a_0=a_S$, $T_0=T_S$, $w=B_S$ and $V=V_S$. In this and subsequent appendices $\ell$ denotes a code length, $A$ a new exponent for the number of faults, and $P$ the number of stacks per block. These are independent of the like-named timing and circuit parameters within the recursion. Set
\[
\begin{gathered}
 x=\lceil\log_2(k+1)\rceil,\quad y=\lceil\log_2(x+1)\rceil,\quad
 P=\ell^d,\qquad b=\ell^{d/3},\\
 p=\log_2 P,\qquad F=\lfloor P/p^A\rfloor,\qquad
 \ell=\text{least power of two with }\ell^d\ge x y^{A+1}.
\end{gathered}
\]
For the square use $n$ for $k$. Fix $d$ a sufficiently large multiple of three for the serial calculations. Fix $A$ last, a sufficiently large integer for the mark budgets. Thus $P=\Theta(xy^{A+1})$, $p\sim y$, $F\ge x$ for sufficiently large sizes. All exponents in $p^{O(1)}$ in the schedules can be fixed independently of $A$. A block is a $b$-by-$b$-by-$b$ array of processor stacks. Each stack is called a module.

\subsection{A high-capacity module}
Use \cref{lem:recursive} with the processor of \cref{sec:start} and let $R_0=R_1$. All six directions, the input channel and the steps for rail sampling and forcing are included. Here are the consequences for the choice of height.
 
For level $s$ the row length is $v_s=2^{m_s}$ with one pilot and $n_s=v_s-1$ workers, $m_M=12\lceil\log_2 M\rceil$, $m_{s+1}=\lceil(1+\lambda)m_s\rceil$ for a sufficiently small constant $\lambda$. A good parent window tolerates $f_s=\lfloor v_s/s^6\rfloor$ omitted processors and $1001 f_s$ bad child slots within the padded test. Choose a fixed $c=50$ bounding a radius-two neighborhood on the processor graph. A violation requires at least $\lfloor f_s/c\rfloor+1$ bad slots with pairwise disjoint tests, separated spatially by more than two edges or temporally by more than 500 slots. The separation argument in \cref{sec:bad} gives
\[
 \Pr(\text{marked root slot})\le
    \exp\left[-\tfrac12 M^6\prod_{s=M}^{S-1}
                            (\lfloor f_s/c\rfloor+1)\right],
 \qquad
 \prod_{s=M}^{S-1}(\lfloor f_s/c\rfloor+1)=V^{1-o(1)}
\]
for $V=\prod_{s=M}^{S-1}v_s$ with fixed hardware. Take $S$ with $m_{S-1}$ first reaching $C_0\log_2 p$. A sufficiently large constant $C_0$ gives $V=p^{O(1)}$ and failure at most $\exp(-p^5)$. The circuit and packet margins in \cref{sec:compile} then allow every required fixed polynomial in $p$ in work and ports, by taking $C_0$ sufficiently large. More precisely the required bit lengths are fixed powers of $p+\log V$, since the calculations on large banks use serial access. For fixed $C_0$ and sufficiently large sizes this is at most a fixed power of $p$ chosen before $C_0$.

The resulting module has the following properties. Time is in the fixed internal units of the bottom processor.
\begin{itemize}
\item There are $w\ge p^{100}$ addressed bits, $w=p^{O(1)}$, with
\[
                 w/(BV\log_2 q)>R_0.
\]
Indeed $w\ge(1-o_M(1))2^M V$ uniformly in level, by the row code rate product in \cref{sec:finish}, and $2^M/(B\log_2 q)=R_2+o_M(1)$.
\item Slots have length $T_0=p^{O(1)}$. On consecutive good slots the represented steps have gaps in $[a_0,T_0]$ with $1/a_0$ bounded and $T_0/a_0=p^{O(1)}$. An incoming bit stable on a good sender over the preceding $10T_0$ is received correctly. The initial state is prescribed and reentry after marks can be arbitrary. One step updates short work and ports, reads one addressed data bit and one fixed wiring bit, and may write one addressed data bit.
\item A simultaneous read of any selection of data bits stable for $10T_0$ on either side, truncated at launch, has at most $\eta w$ errors on a good module. This follows by discarding omitted workers on descent to the bottom and using its stable-bit snapshot there. Here $\eta=O(M^{-5})$ can be made as small as required \emph{after} selecting the two outer code rates. The ordinary processing never needs this external read.
\end{itemize}
For any fixed sufficiently large $H$, every block has at most $F$ marked slots on every interval of duration $P^H$ through time $k^3$, with probability $1-o(1)$. A violation in an overlapping padded cover implies at least $F/(1001c)$ disjoint bad tests. Since there are $P^{O(H+1)}$ candidates per window, a union bound costs $\exp[O_H(Fp)-\Omega(Fp^5)]$ per test, enough for the polynomially many blocks and intervals. Include the separate input array and the corresponding square horizon. No independence from the chosen computation times is needed. The entire construction operates on this common event.

\subsection{The two kinds of calculation}

We use the transport, pulse and short processor lemmas of \cref{lem:bus,lem:pulse,lem:local}. Their needed guarantees are as follows.
\begin{enumerate}
\item A fixed permutation on an axis of length $b$ or between neighboring blocks on a line of length $2b$ continuously transports held short records. After $W=bp^{O(1)}$ stable time, the receiving mailboxes are correct except at $Fp^{O(1)}$ destinations on a tested calculation interval. A bounded composition has the same order of lag and exceptions. Packets, addresses and marked reentries are included.
\item The pulse controllers execute $p^{O(1)}$ ordered slow instructions in $bp^{O(1)}$ time when enabled. Each action outside $Fp^{O(1)}$ exceptional modules takes place once in a prescribed time band. The successive bands can be separated by arbitrarily specified $bp^{O(1)}$ guards. Commands are short replicated words. They persist even through an unbounded wait by the sliding-window renewal in \cref{sec:pulse}. A common decision uses the filtered value of a bit held with a small fraction of bad copies throughout the network lookback. No comparison of raw timing counters is used as a decision on the data. The controller can park awaiting a readiness signal with one transition of bounded uncertainty. Separate background and foreground controllers share the addressed bit port by alternating service, taking a response at a later instruction.
\item On $\ell$ contiguous modules a repeated short calculation runs independently of the slow control. A line algorithm running in serial time $\ell^{C_1}p^{O(1)}$ with space $\ell p^{O(1)}$ is executed often enough for individual scores on its outputs to stabilize. Here $C_1$ is an absolute bound fixed before $d$. The proof in \cref{sec:service} takes $d/3$ larger than the fixed power needed for the serial simulator and voter. It charges an entire line with more than $\ell$ interruptions to its marked slots. Otherwise each unmarked voter produces the intended result when it is constant for all permitted captures. Interrupted voters are charged individually. The inputs and parameters at exceptional positions may keep changing.
\end{enumerate}
These guarantees use no independence within the faulty set. At every lift and during local calculation, control operations on one stream cannot change the loops or addresses on another, except through its specified filtered inputs or a charged module failure. All word-dependent algorithms use bounded schedules with explicit defaults. 
The slot test takes the whole temporal and spatial support of each descendant test. Root slots separated by more than two edges or more than 500 slot indices are independent. The sliding bound can be obtained by covering time by intervals of twice the required length on a grid of that length. Take $H$ after the schedules below, enlarging the tested interval for the input path. Polynomial factors in $p$ are absorbed by a fixed additional power of $P$. Physical and internal times differ by the fixed factor $u$.
\section{Moving protected symbols on long lines}\label{sec:bus}

We prove the communication interface used by the array and its clocks. Use $a=a_0$, $T=T_0$, $\rho_{\rm step}=T/a$, and a line of $l$ modules. It will have $l=b$ or $2b$ except for a one-time input. Communication, including relaying and counter normalization, runs at every module step even if computation is waiting or damaged. It uses work fields only. Compare the alternating-bit and stabilization setting of \cite{datalink}.

\begin{lemma}[Line permutation]\label{lem:bus}
A prescribed permutation of a line can send a stream of records, with one sample-and-hold mailbox per destination. There is a lag $W_l=l\,O((1+\rho_{\rm step})^2 T)$ such that if a source bit has been constant over the preceding $W_l$, the bit in the mailbox is correct. In any test interval there are at most $O((1+\rho_{\rm step}^2)B)$ exceptional destinations for this entire assertion, simultaneously in time and bit position. Here $B$ counts marked module slots in that interval extended backwards by $3W_l$ and padded by $W_l$ at the end. At initialized launch, one can count the initial bit as constant in the negative-time prehistory. Alternatively, one may wait for a full lag.
\end{lemma}

\begin{proof}
Use separate leftward and rightward lanes. A self-address can be read locally. Every packet has a destination index and travels all the way to the end of its lane. At each reception it is copied into a mailbox only if addressed to that position. Malformed indices can address at most one position. The last station drains without waiting on anything else. No phase or payload controls the route.

Take
\[
 G=\lceil40T/a\rceil+5,\quad H_c=100(G+1)T,\quad
 I=\lceil1000lH_c/a\rceil+2,\quad W_l=IT+220lH_c.
\]
The source samples its own record every $I$ local steps, replacing its single pending local packet if necessary. Each station also has one incoming buffer and one offer slot. A sender exposes data lines and a request bit $e$. The next station exposes an acknowledgment bit $z$.

\begin{itemize}
 \item An idle sender observing $e=z$ starts preparing an offer whenever a packet is available. Move a pending packet first, otherwise the incoming packet if any. Keep its data in place for $G$ steps, then toggle $e$. Hold both request and data for at least $G$ further steps and until observing $z=e$. Return to idle, retaining the bits until reused. Idle with $e\ne z$ simply waits.
 \item A receiver with room and no lock, observing $e\ne z$, accepts the packet, copies $e$ to $z$ and locks out reception for $G$ steps. The sink can discard on reception. At a step, move any old offer and buffer contents in accordance with the rules before accepting or injecting a fresh packet. Pre-step readings are used throughout.
 \item Normalize all malformed modes and counters to the stated ranges. During a boot countdown of $\lceil11T/a\rceil+2$ steps ignore link inputs and keep empty matching link states. The countdown decreases at every step and stays at zero. Initialize it full, with empty queues, matching bits and mailboxes equal to the launch values. A sender that leaves boot before its partner may have to wait for acceptance. Activation of boot by a fault is charged like other damage. Initialize the first periodic injection after these boot steps.
\end{itemize}

To check a transfer, note that a request constant for more than $20T$ cannot cause an acknowledgment away from it in the last $10T$. An observed match at this time is a real match, since a binary value observed when unstable still occurred in the lookback, or is the current bit. Once preparation begins with this condition, no acceptance can occur until the toggle. At a toggle the acknowledgment is the old request, and the new data have been stable longer than $10T$. Acceptance copies the right packet. The receiver lock rules out duplicate acceptance before the next toggle, and the sender hold rules out confirmation on the previous acknowledgment. This proof permits arbitrary inconsistent reads of different bits during a change.

After damage charge a normalization interval of $12(G+1)T$ on all incident links. Any stale preparation then ended long ago. A later preparation has the required stable preceding request, since normal toggles are separated by a hold and a preparation. An idle mismatch remaining after normalization is one outstanding offer, with data held until acceptance. A matching held copy after acceptance is no longer a packet in the queue. These conventions assign each packet to precisely one position while the protocol is normal. It belongs to the sender until actual acceptance, then to the receiver. There are at most three per position. In front-to-back order they are the unaccepted or preparing offer, the pending injection, and the incoming packet. Only a new local injection can pass an old incoming packet at that position.

For precision, put $L=10T$ and let $\tau$ be the end of both endpoints'
post-interruption boot countdowns, including the first good step if needed.
Consider the first instant after $\tau+4L$ when $e$ has been stable for
$5L/2$ and the sender is not preparing. This takes at most another
$(G+2)T+3L$. A current preparation finishes and its toggle begins a full
hold, and a recent toggle already has such a hold. If interrupted we
charge the new damage as well. At this instant the data of a mismatch
are stable, since a preparation ends by toggling. Interpret the mismatch
as a single outstanding packet and a match as no outstanding packet.
The ordinary transfer proof applies from here, within the stated
normalization charge.

\paragraph{Interruption cost.}
Divide time for the proof into bins of length $H_c$. Mark a cut between stations dirty in bins meeting endpoint damage or normalization, padding by a bin on each side and including adjacent cuts if their buffers are reinterpreted. The bound on normalization gives $O(B)$ dirty cut-bin pairs. At such a cut disregard the resident packets on entry and treat those on exit as arbitrary new packets. Also charge each transfer or observation at an honest boundary of the dirty region, and any capture or loss involving a packet that visited that region. To make the counting precise, enclose each damaged station and its incident offers and buffers for the entire marked bin, merging overlapping enclosures. A boundary station outside an enclosure is healthy throughout the bin, and makes at most $1+H_c/a=O(1+\rho_{\rm step}^2)$ steps. Every fresh packet crossing out, or old packet entering, needs such a step or one of the bounded initial and final buffers. At a boundary where a damaged receiver can read freely, a healthy sender can expose only one initial packet plus at most one per step. Charge all destinations inside the enclosures themselves. Thus outgoing ghosts, lost packets and corrupted destination records cost $O((1+\rho_{\rm step}^2)B)$ in total. No bound on internal activity during a bad slot is needed. After an exit, a forged packet can cite only one destination before it drains or suffers another charged incident.

\paragraph{Service and drain.}
In a clean bin, if a position is occupied and the next position empty at its start, there is at least one transfer across that cut, or a replacement by local injection. The receiving incoming buffer remains free until a transfer. Releasing a residual acknowledged hold, preparation, cooldown and stable lookbacks take less than $8(G+2)T+40T<H_c$. The same bound applies to a standing mismatch and to the sink. Boot can be allowed one extra initial bin.

Color all resident packets at some bin boundary red and all new packets blue. Destroy the color red on any local reinterpretation or corruption in a dirty region. Until no red remains, track the last red in queue order and everything ahead of it. A previously untracked packet cannot get ahead by normal forwarding. If a red is removed, the trailing red only moves forward. Let $P_i$ count tracked packets at positions $1$ through $i$, ordered in the direction of travel, $P_0=0$. In a clean bin with $\nu$ injections anywhere, the next counts satisfy
\[
             P_i'\le\max(P_i-1,P_{i-1},P_{i+1}-1)+\nu ,
\]
with the third term omitted at the sink. If position $i$ is empty of tracked packets, use the second term. If $i+1$ has one, use the third. Otherwise a tracked packet is at $i$ and position $i+1$ is empty, since an untracked packet cannot be ahead of the last red. Service gives the first term. If a newly injected packet takes that service, charge its injection and its departure. Loss of tracked status only reduces prefixes. Empty tracked prefixes remain empty.

While red remains, use the height
\[
            -l/2\le\Phi=\max_{P_i>0}(P_i-i/2)\le 3l.
\]
The recurrence gives $\Phi'\le\Phi-1/2+\nu$, using $P_{i-1}\le P_i-1$ if $P_{i-1}=0<P_i$. In a dirty bin one can omit the service gain and add the charged effects, since surviving red never moves backwards and every newly created or reordered packet at a dirty boundary is charged. Thus in $100l$ bins the descent pays for all the initial height and at most $l$ ordinary injections, unless $O((1+\rho_{\rm step}^2)B)$ exceeds a fixed small multiple of $l$. The injection count follows from $Ia>1000lH_c$, charging one additional burst per interrupted counter. When the exceptional cost reaches that multiple of $l$, discard the whole line, still within the claimed bound. Otherwise every packet resident at a bin boundary is gone or charged within $100l$ bins. This proves a $102lH_c$ residence bound, including rounding. A genuine local packet on a retained line cannot be overwritten by its own next ordinary injection in this time. An intervening counter interruption is already charged.

\paragraph{A stable sample.}
Within a full lag, stale packets have drained or been charged, a new injection has occurred within $IT$ thereafter, and it has been delivered or charged. Every later uncharged packet has the stable bit. Charge the intended destination of each lost or corrupted genuine packet, the possible target of each ghost, and all directly damaged sources and destinations. The initialized mailboxes give the same property on a shorter lookback through launch. This argument works at every time in the interval with the same exceptions. The extra padding in the lemma includes the preceding bin and any normalizations needed to interpret starting queues. Earlier unverified resident packets can be treated as arbitrary red contents at the start of a flushing interval.
\end{proof}

For a composition of a bounded number of permutations, use separate relays, with one mailbox sampled as the source of the next stage. Add the lags. Earlier exceptional destinations have just one image each under the next permutation. We use the permutations bringing a digit to the units place and back, exchange of corresponding positions between two adjacent blocks on length-$2b$ lines, and the following family for voting. All of them, with separate copies for their uses or appropriately sized packet payloads, need only $\operatorname{polylog}P$ work and port bits per module. The fixed table of local source destinations depends on the layout alone.

Let $p=\log_2 P$ and choose a binary field $K'$ of size between $256p$ and $512p$. On the $p$ index bits use every XOR shift by
\[
           (y\cdot x^j)_{0\le j<p},\quad x,y\in K',
\]
where the dot is the binary scalar product in a field basis and $x^0=1$. These are three successive axis permutations. This is the finite-field small-bias construction of \cite{aghp}. Write $p_v(S)$ for the fraction of incoming edges at $v$ coming from $S$, with multiplicity. Then
\begin{equation}
 \sum_v(p_v(S)-|S|/P)^2\le 2^{-16}|S|.                       \label{eq:mix}
\end{equation}
Indeed the eigenvalue at a nonconstant binary character with coefficients $c_j$ is the fraction of $x$ with $\sum_j c_j x^j=0$, by orthogonality in $y$. This is below $1/256$ by the root bound. Apply Parseval to the indicator.

On any of the ordinary bounded windows of the construction, take $W$ to cover all these lags and at least $T$. Then $W=b p^{O(1)}$. By \cref{lem:bus} and the slot count there is a fixed set of $f\le F p^{O(1)}$ exceptional modules for that window, including all damaged modules and all exceptional destinations of all ordinary buses. Outside it, each held bit of each incoming edge obeys its stable lookback. We use a positive integer upper bound $f$ independent of the particular window. There is a new exceptional set on the next window. For a comparison involving a fixed number of adjacent blocks or consecutive windows take the union, enlarging the bound by that fixed factor.

\section{Keeping time and retaining commands under moving damage}\label{sec:pulse}

The module history supplies only a range of step speeds. We need ordered instructions when an entire module, including all its counters and acknowledgments, may return with arbitrary contents. Almost-everywhere agreement, Byzantine pulse synchronization and local synchronization after damage have substantial antecedents \cite{dppu,daliot,lenzen,3dasync}. We assume an aligned launch, a sliding bound on marked slots and explicitly counted exceptions at every instruction.

Write $a=a_0$ and $T=T_0$. We use four cyclic labels, with one action per cycle. Label zero can stall indefinitely. Label one executes one instruction and prepares the next command in separate local scratch, label two publishes that command, and label three is a guard. Neither progress nor control is stored solely in a transient pulse. An instruction may update a local data position or working field. For a transfer, first send a held value and sample it in a later instruction. Do not overwrite the held value until a separate subsequent instruction. Both relaying and control repair continue at every step. Commands are replicated modest-length words, for instance an instruction pointer, a slot number and readiness flags. Distinct data shares are never voted as if they were a command.

Take $W\ge 4T$ to dominate the lag of all continuously used permutations, including their compositions and an extra two steps, and let $f\le P/10^5$. On each of the sliding intervals specified below, padded by the required lookbacks, suppose all but $f$ vertices have healthy steps and the stable-bit link contract throughout. It suffices if at each step of such a vertex a further $1/64$ of its incoming graph edges can be wrong on a given bit, even with a different set at each step and bit. In the application put all faulty link destinations in the $f$ exceptions using \cref{lem:bus}. The required $f$ is at most $Fp^{O(1)}$ for a polylogarithmic number of permutations. The indicated times apply in each block separately. All intervals are proof devices.

\paragraph{Exceptional sets.}
We use \eqref{eq:mix} from \cref{sec:bus}. For $|S|\le P/4$ the set $J(S)=\{v:p_v(S)>9/32\}$ has size at most $|S|/64$ by the squared bound. For $|S|\le P/128$ there are at most $|S|/4$ vertices with $p_v(S)>1/64$. Close a set $B$ of size at most $P/256$ by repeatedly adjoining any such vertex relative to the growing set. The closure has size at most $2|B|$. Indeed at the first doubling all additions would have more than $1/64$ from this final set, which is impossible.

\paragraph{Removing excess errors.}
Let $B$ be the primitive exceptions in the interval considered and $Y$ their closure. Set $l=\lceil\log_{16} P\rceil+1$. Run a ladder for any desired raw bit. Level zero sends the raw value. At every local step, simultaneously update levels $i+1$ from received level-$i$ votes for $0\le i<l$, setting a bit to one at fraction at least $2/3$, zero otherwise. Transmit all these bits continuously. If throughout an interval the raw bit is correct and constant outside a fixed $S$ of size at most $P/4$, after $2lW$ the final bit is correct at \emph{every} vertex outside $Y$. To prove this start with $S_0=S\setminus Y$ and use $S_{i+1}=J(S_i)\setminus Y$. Beyond $2iW$, level $i$ is correct outside $S_i\cup Y$. At the next level the wrong fraction is at most $9/32+1/64+1/64<1/3$ after allowing one full lookback and one step. Now $|S_l|\le P/64^l<1$. The conclusion also applies to an authority bit computed at the current step, with a pre-step history ending at that step. Either bit value may be filtered separately. All filters can use the same $Y$ regardless of their original error sets. For a continuously iterated majority on a word, starting with a full lookback correct outside a small closed set containing $Y$, and with no new writes, the identical contraction applies to the set of bad \emph{words}, needing no union over their bits.

This strengthening separates errors in a replicated input from errors of the timing logic. For example, for a remote flag use fixed one-to-one transport into the block, followed by a local ladder, with total stable lag at most
\[
                         L_0=(2l+4)W .
\]
A common input stable except at $P/8$ sources throughout that lookback is correct outside $Y$ at the decision, even if the exceptional sources change between lookbacks. A local flag can also be filtered. Apply this to all readiness tests. Initialize mailboxes and filters consistently with the prepared prehistory.

\paragraph{Clock rule.}
Transmit the four one-hot bits of the label $j$ and a ladder for each. Write $A_h$ for the freshly computed final bit of label $h$, and $v_h$ for its raw incoming fraction. Let $R$ be the filtered readiness predicate, true for an unconditional cycle. A timer $u$ ranges from $0$ to $D-1$. The readiness predicate uses filtered copies of \emph{all} its input bits, including the local command fields. It must be absent until a transition interval of length at most $\Delta$, and present afterwards through entry to label one. It can also stay absent forever, or already be present on entry. Other labels only need this promise when leaving zero. At each step normalize all registers and apply the first applicable clause, breaking ties by index. Arithmetic on labels is modulo four.
\begin{enumerate}
\item If some $A_h=1$ with $j\notin\{h,h+1\}$, set $j=h$ and clear $u$.
\item If $R=0$ and either $j=0$ or $(j=1,\ A_0=1)$, set $j=0$ and clear $u$.
\item If $A_{j-1}=1$, hold $j$ and clear $u$.
\item If $v_{j+1}\ge 1/8$, advance to $j+1$ and clear $u$.
\item If $A_j=1$, increment $u$. On reaching $D$ advance to $j+1$ and clear $u$.
\item Otherwise hold $j$ and clear $u$.
\end{enumerate}
In an enabled passage readiness for leaving zero is held through the next anchor. A work action occurs only upon increment to $U+1$ at labels one and two. At all steps refresh the command by bitwise incoming majority, except at a commanded publication and during its next $G$ steps, when the newly written word is held. Normalize and decrement this override even after arbitrary reentry. Publication always uses the prepared scratch, never a concurrent reading of a changing command.

For a bound $\Delta$ on the duration of a readiness transition, take
\[
\begin{aligned}
 U&=\lceil(4l+8)W/a\rceil+3, & Z&=(U+3)T,\\
 G&=\lceil(Z+3W)/a\rceil+5, & Q&=(8l+30)W+(G+U+20)T,\\
 U_*&=U+\lceil(Q+\Delta)/a\rceil+4, &
 D&\ge\lceil100(T/a)(U_*+G+U+20)\rceil.
\end{aligned}
\]
Here $Z$ bounds the spread of a publication. For ordinary handshakes one can use $\Delta=Z+L_0$, independent of $D$. Set
\[
 H_*=(D-U_*-2)a,\qquad L_*=(D+1)T+(8l+20)W .
\]
In particular $H_*> 10(Q+Z+L_0)$. The interval needed for one local proof is at most $2L_*+Q+\Delta+4L_0$, with bus padding. Enlarge $D$ further if the outer program requires more wall time. Only the bit lengths of these times enter the work storage bound.

\begin{lemma}[Pulse, command and wait]\label{lem:pulse}
Except at up to $8f$ workers per segment specified below, each enabled cycle executes its instruction once and in order, with all executions in a window of width $Z$ and the command publication in a later window of width $Z$. Each ordinary label passage takes between $H_*$ and $L_*$. Waiting at label zero may last indefinitely. If readiness is absent and then becomes present with uncertainty at most $\Delta$ through entry to label one, the clock begins its enabled passage by the end of that uncertainty or its entry into zero, whichever is later. During absence only the exceptional vertices can act. Commands are continuously correct off their publication windows, and each unchanged bit remains correct through those windows. These claims allow an arbitrary new exceptional set in each tested interval.
\end{lemma}

\begin{proof}
An anchor $C$ at label $j$ has the label and all its levels exactly $j$ for the preceding $W$, with timer at most $U$ except as stated for activation. At a segment entrance also require the correct command for that lookback and zero override. Up to $2f$ vertices $E$ may fail the entrance conditions. Initially all are correct, with zero timers. A segment is a complete waiting piece of length $Q$, the final partial wait and activation through entry to one, labels one and two together, or label three alone. For each segment take $B$ for the whole segment with padding, $Y=\operatorname{cl}(B)$ and $X=\operatorname{cl}(E\cup B)$. Thus $Y\subseteq X$, $|X|\le8f$, $|Y|\le2f$. The same proof on an unfinished segment controls its prefix.

\paragraph{An enabled passage.}
Suppose the anchor holds outside $X$, allowing $U_*$ instead of $U$ at activation. Through $C+H_*$ every worker outside $X$ stays at $j$ with exact levels and increments its timer. Indeed while this holds each wrong incoming fraction is at most $2/64$ and the timer cannot expire. At $j=0$ readiness must be present. At $j=1$ the preceding authority is absent. By induction over transitions all normal work is done by $C+Z$ when work is due. It remains to exclude duplicate work and to restore the next anchor outside the smaller $Y$.

Set $t_0=C+(2l+2)W$, $m=C+(4l+4)W$. After $2lW$ of stability the final authorities are exactly $j$ outside $Y$, so by $t_0$ all there are in $\{j,j+1\}$ with zero timer when at $j+1$. Let $\sigma$ be the first time when at least $P/4$ vertices have been away from $j$ at some time since $m$, counting each at most once. This definition does not use $X$ or $Y$. It gives $\sigma\ge C+H_*$. While the count is smaller, apply the ladder argument from $m$ with that cumulative set, using initial stability until $m+2lW$. At all vertices outside $Y$, authorities stay exactly $j$ from $t_0$ through the decisions at $\sigma$, using strict past histories there. These vertices can only stay at $j$ incrementing their timers, advance once, or stay at $j+1$ with zero timer. Thus $\sigma$ exists by $m+(D+1)T$. This also handles simultaneous decisions.

Through $\sigma+(4l+6)W$ all outside $Y$ stay in those two labels and none leaves $j+1$. Indeed the other labels have been absent outside $Y$ since $t_0$, so their raw votes are below $1/8$ and their final bits are absent from $m$ on. After $\sigma$ there is insufficient time to reach $D$ from zero. A premature $j+1$ authority at $j$ only advances it. The park rule can hold the successor at zero if $j=3$, but cannot retract an enabled departure from zero. These facts maintain the claimed absence by induction.

At $\sigma$ the set $S$ of successors outside $Y$ has size at least $P/4-2f>0.24P$. Except for $P/64$ vertices, $p_v(S)\ge5/32$ by the squared bound. By $\sigma+2W$ all such vertices outside $Y$ have advanced, since $5/32-1/64>1/8$. The sets $S_i$ still at $j$ outside $Y$ at $\sigma+2iW$ satisfy $S_{i+1}\subseteq J(S_i)$ by the raw threshold. Hence $S_l$ is empty. The ladders settle at $j+1$ by $\sigma+4lW$. Set the next anchor to $\sigma+(4l+5)W$. It has the required lookback, timer at most $U$, and spacing at most $L_*$. No repeat work outside $X$ was possible before $\sigma$. Even outside $Y$, every possible increment to $U+1$ in the present label occurs by $t_0+Z$ or earlier. If the timer is cleared after $\sigma$, there is insufficient time to reach that crossing before the next anchor. Neither can the successor do its work before that anchor.

\paragraph{Retention and renewal.}\label{sec:commands}
Outside $X$ the old command is held up to a scheduled change by the same closure argument. During label one sample it and execute the instruction, preparing the successor in separate scratch. Outside $X$ the scratch remains correct into label two since both use the same exceptions. There every such worker publishes the new command by $C+Z$, where $C$ is the label-two anchor. Overrides last beyond $C+Z+2W$, so thereafter a full lookback is correct outside $X$ and ordinary majority maintains it. Bits common to the two commands never change there. No publication occurs at other labels.

Any unintended override outside $Y$ has last possible start by $t_0+Z$, by the crossing bound, even for a worker with an arbitrary command. By $t_0+Z+(G+2)T$ all such overrides have expired. The majority contraction then gives the intended command on all of $Y^c$ after another $2lW$. This allows the required $W$ of correct history before the next anchor. No command error set accumulates across segments.

\paragraph{Waiting.}
At entry to zero split the period of definitely absent readiness into full pieces of length $Q$ and a possible shorter remainder. During a full piece, outside $X$ labels and levels stay zero and timers clear at the first step. Outside $Y$ final authorities become exactly zero by $2lW$. Within another $2W$ all there have label zero and timer zero, because the rule retracts stray label one. The ladders settle in another $2lW$. No more unintended overrides outside $Y$ can start after retraction. Their expiration and command contraction fit before the end of $Q$, with a full lookback. This gives another anchor with exceptions only in $Y$, independently of the number of preceding pieces.

The last remainder and uncertain period have combined length at most $Q+\Delta$. Outside $X$ labels cannot leave zero by raw votes, and even an always-enabled timer could reach only $U_*<D$. Commands therefore stay fixed there. At the later of entry and the end of uncertainty we have an anchor with timer allowance $U_*$ outside $X$. Use the enabled proof from there, obtaining a new ordinary anchor outside $Y$. With no enabling signal, only full waiting pieces and a possible terminal prefix occur.

\paragraph{Closing the feedback loop.}
Readiness may depend on the very commands maintained by this protocol. At a step needing its truth, the preceding $L_0$ meets at most two segments of each ordinary clock since all complete segments have length at least $Q$. Outside at most $16f$ source positions its stable predicate bits have the intended history, allowing each bit's own publication interval. Thus the ladder result gives each needed stable input exactly outside the present $Y$. This argument uses \emph{only prior} command histories. Formally, induct over the finite ordered events on a bounded trajectory, including simultaneous steps as one event. At a first violation of the conclusions outside the designated exceptions, each required filtered bit has the asserted pre-step contract. The segment proof up to this event gives the conclusion also at the event. Segment bounds may be applied with padding up to the maximum duration, even when a segment ends earlier. A last partial waiting piece uses its start anchor whether or not activation ever follows. The anchors and departure thresholds are defined from the trajectory independently of the choice of primitive exceptional sets. One can extend marked intervals by arbitrary fixed states with finitely many jumps. No anchor is read by a device.

For a decision computed in the data array, first form a repeated result correct at all but $P/8$ positions. Keep it as ladder input for a full $L_0$ before sampling in label one, including any faults during the hold in that source allowance. This yields a common command outside $Y$ even if the data computation had many more than $f$ bad positions. In particular the error count of a repeated tensor result need not be included in the clock's own $f$. A full instruction gap suffices. This applies to a tested equality or a halt bit, and conveys no general agreement guarantee for an arbitrary near tie.
\end{proof}

\paragraph{Local instructions.}
When two instruction streams share a module, reserve alternating local steps for their data actions, with a toggled bit and a pending request field for each. Issue at most one such action per stream in an instruction, servicing a request within two healthy steps. A data action specifies a read or a write, not a second loan of the entire memory. Clear the pending bit on service even for a malformed request. Charge a stale request after reentry for these extra steps. Use a result in a later instruction. Command updates can be prepared without the current reply, since all data-dependent common fields use previously held and filtered results. The progress logic, transport and voting all use work fields and run at each step. Execute the instruction stream in parallel with the independent relays, short processors and output filters of \cref{sec:service}. A normal step exposes the pre-step values of these work fields. Apply each field update only to its designated field.
\section{Working on a fraction of a coded lane}\label{sec:line}

\subsection{Store at high rate and switch a box at a time}

Fix a small $\varepsilon>0$. We can make the rate loss on a $d$-axis memory less than $\varepsilon$ at fixed $d$, while still using the same absolute bound on the powers of $\ell$ in the line algorithms. Here are the details of that order of choices.

Use a binary systematic linear code $D$ of length $\ell$ and dimension $m$ with $(m/\ell)^d\ge 1-\varepsilon$. For $v=\log_2 \ell$, choose a small fixed rational $\xi>0$ and $l=v+\lceil\xi v\rceil$. Group the line into $n'=\lfloor \ell/l\rfloor$ inner blocks and fixed padding. An outer Reed--Solomon code of length $n'$, dimension $n'-2e$ with $e=\lceil\xi n'\rceil$ works over $K=\FF_{2^v}$. Use the evaluation at the first $n'-2e$ points as the information symbols. In each block a systematic binary linear inner code of length $l$ and dimension $v$ can have distance $\lceil\beta l\rceil$ with $\beta>0$ fixed small enough that $H_2(\beta)<\xi/(1+\xi)$ and $\beta<1/2$. Here $H_2$ is binary entropy. Greedily choose a parity check column outside the sums of at most $\lceil\beta l\rceil-2$ earlier columns, and complete the row rank by adding checks if necessary. The forbidden count is below $2^{l-v}$ by the entropy bound. Put the systematic positions first by fixed permutation. Then $m=(n'-2e)v$ and $\xi$ can be made small enough for the rate claim. With at most $t=c_1 \ell$ errors, rounded down for fixed $c_1>0$ sufficiently small, nearest inner decoding loses at most $2t/(\beta l)\le e$ symbols, corrected by the outer code.

Use short algorithms for field generation, serial interpolation, and polynomial Euclidean decoding with a final check. The inner code search enumerates at most $2^{O(v)}$ candidates or subsets for each column since $l\le2v$. They require $\ell p^{O(1)}$ bits and $\ell^{C_1}p^{O(1)}$ steps with absolute $C_1$ independent of $\xi,\beta,d$. A short table used by the line is computed in the serial program or supplied by the geometry, never taken from an unprotected external store. The same calculation over $K$ instead of a binary message uses $D$ on each basis bit.

\paragraph{Short algorithms.}
The evaluation decoder on $s$ points of dimension $l$ can interpolate the received vector as $Y$ and form the point polynomial $M$. Run Euclidean division from $M,Y$ until the first remainder $a'$ of degree below $(s+l)/2$, including zero. The multiplier $b'$ of $Y$ in this remainder has degree at most $(s-l)/2$. Indeed the multiplier degrees from $Y$ on are $s$ minus the degree of the preceding remainder by the degree drops of the quotients. The multiplier is nonzero, with the first pair $Y,1$ also covering $Y=0$. With sent polynomial $f$ and locator $E$ of at most $\lfloor(s-l)/2\rfloor$ errors, $E(a'-b'f)$ vanishes at every point and has degree below $s$. Thus $a'=b'f$. Divide and verify, defaulting on any failure.

These calculations, including finding inner and field data, are serial algorithms with at most $\ell p^{O(1)}$ bits of space and $\ell^{C_0}p^{O(1)}$ time for an absolute $C_0$. There are only constantly many length-$\ell$ coefficient, message and remainder arrays per lane in this accounting. One may loop over bit planes and interpolate by naive products and additions. Addresses and scalar registers use $p^{O(1)}$ bits. Exhaustive trials above need only counters and small matrices. All loops can be capped, all extra output bits set to zero, with a padded end time independent of input. A finite branch can select a legal next address on every step, with a fixed default. Only the cap, not a data-dependent stopping time, controls the next run.

A \emph{lane} has $m^d$ logical entries. It is stored on $P$ modules by $D^{\otimes d}$, one position per module. During a pass bring the varying digit of one axis to the units place of its physical coordinate by the fixed permutation described in \cref{sec:service}. The short calculations need only that contiguous group. Return by the inverse permutation. Decode the line, act on the logical digit by a specified linear map, and encode in the new one-dimensional code. A correct array on the other axes remains correct by linearity. Line maps include identity, shifts, selecting a subinterval and inserting with zeros. In particular one can project or insert one endpoint, or exchange a repeated scalar with a specified slot by a pass on every axis. In the repeated direction the code is repetition. Use majority before operating on a repeated line.

Multiplication can temporarily require a lower rate than storage. Subdivide each digit interval into at most a fixed number of pieces of length at most $\ell/4$. Their Cartesian products form a bounded number of boxes. For a box do the following in order.
\begin{enumerate}
\item On each axis in succession select the corresponding piece and change code to polynomial evaluation on all $\ell$ points of $K$, with degree below the length $h$ of that piece. Use its first $h$ evaluations for the data.
\item Multiply two such encoded arrays coordinate by coordinate. The result is the evaluation of a polynomial of separate degree less than $2h$ on an axis with piece length $h$. On the designated grid it agrees with the desired products.
\item Decode the higher-degree code on each axis in turn and retain its first $h$ logical values. Insert into the appropriate original interval with zeros elsewhere and re-encode with $D$ over $K$. Project to the basis bit taking one to one. For binary input the result is the required binary product on this box, encoded and zero-extended.
\end{enumerate}
Add the results over the boxes. This works even when each digit dimension is close to the full length. Only one box and an accumulator need be processed at once. The arithmetic is the code switching of coded computation~\cite{rsavage,abgnv}, applied to smaller messages. There is no multiplication claim for the full high-rate code. The new code in every line has a positive correcting fraction, including the degree-below-$2h$ evaluation code. Take $c_1$ common to all of them.

The remaining operations are XOR, constant insertion, masks for initial segments and shifts. For a logical shift use the constant number of possible carry strings on $d$ base-$m$ digits. Each specifies the tensor product of a partial shift on each digit, including the test of overflow. Add the disjoint results. A prefix mask is a union of at most $d+1$ boxes. All bounds with constants depending on $d$ are taken at fixed $d$. Comparisons of counts and their increment use doubling of logical shifts and segmented Boolean prefix operations, in $O(\log P)$ rounds. No arithmetic circuit has growing unprotected fan-in at a physical site.

\subsection{Disagreements are counted by positions}

In an interval of length $bp^{O(1)}$ let $E_*=Fp^{C_2}$ cover the exceptional positions from slow actions, communication, marked voters and local storage over the relevant windows, increasing the fixed exponent as needed for polynomially many instructions. Unconditional schedules, including faulty behavior on invalid addresses at a charged module, are included. The short computation lemma is used with the fixed promised input positions of each pass. A line whose input differs on at most $t$ positions has the \emph{same} intended decoded result even if every such position changes between individual reads.

For clarity, on pass $j$ use $I_j$ for additional input defects including parameters and $O_j$ for output defects including the return. Let $M_j$ count marked slots on the processors. The count of errors after the pass is bounded by
\[
                 \frac \ell{t+1}(E+I_j)+O_j+2M_j ,
\]
where $E$ counts old errors. A line with more than $t$ bad input positions costs $\ell$ and otherwise the score lemma applies. In an identity sweep over all axes distinguish old and fresh errors. Cover the whole line by old errors only if more than $t_0=\lfloor t/2\rfloor$ old positions are present, and by fresh ones when more than $t-t_0$ fresh positions are present. Add the fresh route and voter errors. If initially $E<(t_0+1)^d$, no old position can survive the full sweep. Indeed tracing such a survivor backwards gives $t_0+1$ distinct choices for each successive digit while preserving the later choices. With $K_1=\ell/(t-t_0+1)$ the fresh errors number at most
\[
                     \sum_{j=1}^d K_1^{d-j}(K_1 I_j+O_j+2M_j).
\]
This is the two-color proof for a full sweep. Both $K_1$ and $d$ are bounded independently of $k$. Choose $A$ so all the indicated $Fp^{O(1)}$ bounds are $o(P)$, hence below the fixed positive fraction $(t_0+1)^d/P$ of the lane.

Each constant-size operation on a bounded number of lanes thus leaves $Fp^{O(1)}$ errors on each result, by the first bound. Apply identity sweeps between bounded pieces, including within prefix operations, to avoid any product of growth factors over many instructions. Pointwise accumulation adds errors by union and a read-only lane adds at most the defects during storage. A whole bounded calculation may use $p^{O(1)}$ such operations. Take their union when necessary. During long waits we will return to the second bound on each maintenance cycle. No exponent in the polynomial factors in this argument is chosen using $A$.
\paragraph{An example of the prefix operations.}
For a little-endian counter, form the conjunction of the previous $2^j$ bits by doubling from the preceding round, using translated copies and filling missing factors by ones. After $\lceil\log_2(m^d)\rceil$ rounds the resulting carries XOR into the original bits. For equality use products of coordinate equalities and extract the last prefix. The constant $k$ and the pause count can be supplied as encoded constant lanes at launch and renewed like data. All digit indices and powers of two used as shifts fit in $O(p)$ bits. No root stores the entire count in its work registers.

\section{A repeated local calculation}\label{sec:service}

First work deterministically on a contiguous line of $\ell$ modules under the gap and link contract of \cref{sec:contract}. There is an input field at every module, a short string. Think of the intended array as $z$, including all local parameters for this line. During a specified interval $I$ suppose that, except at a fixed set $D$ of positions, the fields held for the calculation have their prescribed values whenever the modules are healthy. Fields on $D$ can change arbitrarily, even on every step. We require the following stability of the \emph{answer} of a serial algorithm $g$:
\begin{equation}
   g(z')=u\qquad
   \text{for all $z'$ agreeing with $z$ off $D$.}              \label{eq:fiber}
\end{equation}
The output $u$ consists of one short string per module. This condition can hold even for a nonlinear operation. In particular it holds for the line decoders and maps above when $|D|\le t$, with bitwise majority for common parameters. A different parameter at each line is allowed as long as the copies within the line meet the condition. Position indices and line endpoints belong to the fixed geometry.

\begin{lemma}[Repeated local calculation]\label{lem:local}
Suppose the serial algorithm has the uniform bounds of \cref{sec:line} on an array of $\ell$ cells of $p^{O(1)}$ bits, with $p^{O(1)}$-bit registers and elementary step circuits. There is an absolute $C_1$, depending on the polynomial time exponent of the algorithm, with the following implementation. If $d/3>C_1+4$, the output fields from time $\inf I+b$ through the end of $I$ have their correct values $u_i$ at every module $i$ having no marked slot meeting $I$, provided \eqref{eq:fiber} holds and at most $\ell$ module slots meeting $I$ are marked on the line.
The implementation works continuously, with arbitrary initial work contents and no start, synchronization or fault signal. It uses $p^{O(1)}$ dedicated work and port bits and polynomial-in-$p$ step circuits at each module.
\end{lemma}

\begin{proof}
\textbf{Physical access.}
Use immutable orientation and index data, part of the step circuits for this layout. The left endpoint runs a serial algorithm. At all other positions use the same work and register bounds. These roles and all the following actions are independent of the slower command labels. A calculation can read only its input buffer and private scratch. It cannot address the outer data bank, alter the inputs, write any slow command, or halt the continuously running relays or filters. A damaged module can corrupt its own fields. A malformed instruction at a healthy module remains confined to the designated scratch by circuit construction.

Relay a header to the right by copying the preceding work field at every step. A separate single bit is the write enable. The header can give an address, mode and complete short payload. Relay a reply to the left. At each step a site addressed in the current header puts the requested local word on the return line, and others just relay from the right with a blank at the far end. Use the same local rule for the endpoint's own address. A nonchanging bit propagates over one healthy edge within $12T$ by the link and gap guarantees. Put $D_0=100(\ell+1)T$. On a clean line any held header is present throughout after $D_0$, and a reply for a stable read target is correct after $2D_0$ including the return. These are bounds on real time during the proof.

Use fixed subintervals of $\lceil 10D_0/a\rceil+5$ \emph{leader steps}. They last between $10D_0$ and $O((1+\rho_{\rm step})D_0)$ on a clean line. First keep the enable low, change the header while it is low and settle the header. For a read, wait through a further subinterval before latching the reply. For a write, assert the enable for one subinterval then drop it for a full further subinterval with the same header. Healthy modules overwrite the addressed location with the same assignment on each enabled step. Since the enable is one bit, any ambiguity in an edge strip is either a write of the held assignment or no write. No enabled step can combine parts of two headers. There are enforced writes in the stable middle. Include a low interval before changing the header even when the preceding action was a read. Pad to one fixed number of subintervals per elementary instruction. This implements a register machine with distributed scratch. An instruction with several accesses can use a bounded number of these stages or be split into them.

\textbf{Fresh capture and recovery of the program.}
Make the leader cycle counter advance modulo a fixed padded length, unconditionally at each step. Reduce arbitrary counters into range. The finite control can have soft state for branches, but the cycle counter and forced initialization schedule drive all returns. No request for a reply extends its deadline. All data, default and halt branches pad to the same end. First force the enable low for two subintervals and reset the algorithm registers, then overwrite all working cells required by the algorithm before first use. Leave a separate candidate field at each position untouched. Capture each input cell into scratch by one scheduled read and assignment. A read from a changing exceptional position need not be coherent. It still gives one word. Never refer to that input again during this run. Even a torn read gives a single $z'$ as in \eqref{eq:fiber} after capture. Decode all mutable parameters from this array. The algorithm then works on the captured scratch and finally publishes the complete outputs to the separate candidate fields by addressed writes. No other clean action changes a candidate.

The fixed first leader phase is independent of the state of the tape, reply relays and any other controller. One complete aligned cycle in a clean portion of $I$ thus gives correct candidates everywhere, and later clean cycles retain their values, including during publication. The arbitrary partial cycle first encountered on recovery is immaterial. There is a length
\[
               H_1=\ell^{C_1} p^{O(1)}
\]
covering the initial partial cycle, a complete cycle and all link lookbacks. This follows by multiplying the number of serial instructions (including initialization and publication) by the subinterval bound. Increasing the absolute exponent $C_1$ once suffices. It is independent of $d$ and $A$ since the degree in $\ell$ of the algorithm on one line is independent of the number of other axes. The algorithm may use their indices as short parameters. All loop counters, including the real-time upper bounds expressed as preset step counts, use $O(\log P+\log w)$ bits up to fixed factors. Only the leader's own steps are counted.

\textbf{Output filters.}
At every step of a module, for each of its candidate bits, add $+1$ for a one or $-1$ for a zero to a separate local score, saturating at $\pm R$, where $R=\ell^{C_1+2}$ after rounding $C_1$ up to an integer. Normalize arbitrary old scores to this range. Report its sign, resolving zero by a fixed rule. This takes only $O(\log P)$ bits per score. Treat the first $H_1$ of $I$ and each marked slot with the following $H_1$ as contaminated for \emph{all} candidates, increasing $H_1$ by a fixed factor for pre-step readings. Outside this union every candidate read is correct by the clean-interval statement. At any unmarked voter the number of wrong samples on $I$ is at most
\[
       (\ell+1)\bigl(3+(H_1+T)/a\bigr)
            \le \ell^{C_1+1}p^{O(1)}=o(R).
\]
This uses $T\ge 1$ in the internal units, or just a polynomial bound on $1/a$. By time $\inf I+b$ that voter has taken at least $b/T-2\gg R$ samples. Measure the score with the correct sign positive. Until first hitting $+R$ it has increased by at least the number of steps minus twice the number of wrong samples. Thus it has hit $+R$ before that time. Its subsequent deficit can never exceed the total number of wrong samples. The score is positive throughout the claimed suffix. This is simultaneous in voters and bits. No independence of errors in a run or among runs was used.
\end{proof}

\paragraph{Why temporal errors matter.}
If a line receives an unstable, incorrect busy flag, waiting for permission from that flag can destroy every vote even with no new mark. Hence the unconditional schedule. If even one changing input is queried repeatedly, the resulting computation may correspond to no word within the correction radius. Hence the single capture. If the vote is accumulated at the leader, one final reset of the leader can change every output. Hence distributed scores. If just a single arbitrary fault can spoil one entire line, the factor $\ell$ returns. These distinctions are needed even when $\ell$ grows as a very small power of the physical diameter.

\subsection{Paying for placement and the return}

Write the module's three grid coordinates as groups of $d/3$ radix-$\ell$ digits. For a line pass along a specified digit, swap that digit with the units digit in its group. This is one permutation of each physical row along the corresponding axis. All members of a line now occupy consecutive positions in one of the disjoint segments of length $\ell$. Undo the permutation for the result. Use a dedicated channel and short processor for each of the fixed set of orientations and digit choices that may be active. Distinct foreground and maintenance uses have disjoint work and transport fields at a module. They share every underlying fault.

In the slow program, prepare the held source fields, with the selected data symbol and a copy of all line parameters. Take the fields at the destinations of the inward permutation as the continuously sensed input buffers. By \cref{lem:bus} they are stable and correct outside a set of positions after the inward lag, provided the corresponding source was held correctly. After a further $b$ use the returned \emph{filtered} outputs as the sources of the inverse permutation. These buses can run continuously. Sample their destination mailboxes only after the inverse lag. Keep inputs held through the latest sample and a full further guard before replacement. A constant number of slow cycles, with minima longer than the lags and $b$ and all publication widths, suffice. There is no simultaneous capture assumption.

Only slow instructions access the addressed data bank. Fast circuits use a bounded number of $K$-valued buffers and keep running on unmarked stretches even if the slow controller changes an input or ignores an output.
\division{F}{Readout and programmed dynamics}
\section{Physical arrangement and storage budget}\label{sec:layout}

Use the library of \cref{cor:library}, including the case of all permutations. Here $g$ is a fixed positive group size. Write
\[
 \kappa=b_{\rm reg}+\log_2 L,\qquad
 c_g=g b_{\rm reg}+\lceil g\log_2 L\rceil .
\]
The second field is the binary index of a length-$g$ base-$L$ word. It is absent when $L=1$. With $L=(2^{15})!$ this recovers the original ring cost. Use $g$ register tuples in the first field, storing outputs before motion. A partial group has fixed dummy entries and a fixed mask of real cells. No padding information earns credit.

A \emph{row} consists of $W=g m^d$ logical cells. Its $m^d$ groups are the logical positions of $c_g$ binary lanes. The last row can be partially used. Form
\[
                 H_0=\left\lfloor\frac{(1-10\varepsilon)w}{c_g}\right\rfloor
\]
rows per block, with $0<\varepsilon<1/100$ fixed sufficiently small and $w$ as in \cref{sec:contract}. Put $G$ equal to the least even integer at least $k/(W H_0)$. Split the ring into $G$ consecutive segments differing in length by at most one. Use a full block per segment, in row order, with fixed padding. Each gets $(1-o(1))WH_0$ actual cells since $WH_0$ is polynomial in $\log k$. In this discussion a row is logical. It can run through many distinct physical coordinate lines of the module array.

\paragraph{The expense of a readable snapshot.}
Include in the record $c_g H_0$ raw lanes and a fixed number of additional lanes for counts, bounds, branch state, edge and carry data. The count $0,\ldots,k$ fits in one logical lane since $m^d/\log k\to\infty$. A short control index fits there as well. Fixed geometry bounds for addressing a lane need only $O(p+\log w)$ bits. Let $K_0$ denote the number of these record lanes, rounded up with fixed zeros if desired, with
\[
                 K_0\le (1-9\varepsilon)w
\]
for large sizes. Reading the literal bits would give a small error fraction within a module, which could nonetheless destroy a complete lane. Instead encode across these $K_0$ bits \emph{within each module} by a systematic binary linear code $I$ with at most $\varepsilon w$ check bits and a correcting radius $\delta_1 w$ for fixed $\delta_1>0$. Use the same construction as $D$ with sufficiently small $\xi$, taking total length $K_0+\lfloor\varepsilon w\rfloor$ and shortening the dimension by fixed zeros. Here $v$ is the ceiling log of the length plus one, with the same field and distance argument. A generator bit can be produced in polynomial time in $w$ and space polynomial in $\log w$ using the column construction and interpolation by products. Require $\eta<\min(\delta_1,\varepsilon)/10$.

Keep one raw record, two sets of these check bits, and $\lceil\varepsilon w\rceil$ extra bits for a repeated selector. A fixed number of additional binary lanes outside the record and $p^{O(1)}$ short work and port bits suffice. The short work and ports of \cref{sec:contract} are already charged there. Any constant number of $K$-valued temporary lanes uses $O(p)$ extra bits per module. A polynomial-in-$\log w$ index workspace also fits. Thus fewer than $w$ addressed bits are used for large sizes. The $c_g$ and any scratch constants here are fixed irrespective of their practical magnitude. In particular there is no scratch row for each stored row.

\paragraph{A useful identity.}
The check bits at a given address in all $P$ modules form another correctly encoded lane. Indeed in a valid record each is the same linear combination of the raw lanes, coordinate by coordinate. This commutation applies to their recovery as well. We can renew a check lane alone and restore its correct value even when the previous literal errors were concentrated on it. The machine never has to take a vote over dissimilar data shares.

\paragraph{Folding and incidence.}
Use the $G$ blocks in a physical slab along the first axis. A line of $Gb$ module positions in cyclic order can be laid out on integer positions $0,\ldots,Gb-1$ by visiting even positions in increasing order followed by odd positions in decreasing order. Every required edge, including the closing edge, has length at most two. Other coordinates are unchanged. Each oriented block line and its join to the next block have the same communication graph as before the fold. In particular the longest inter-block permutation is on a line of $2b$ modules whose individual neighbors have bounded physical separation. For the vertical coordinate substitute a line of $BV$ sites per module with first-child lateral links and terminal vertical connections. There are $GPBV$ sites in this layout and only bounded-range physical proposals, even at the crease and the return. An unbounded aspect ratio is allowed by the physical conditions.

\paragraph{Counting sites and launches.}
Write $G_*=G$ on the ring and $G_*=G_xG_y$ on the square, with side partitions as in \cref{sec:square}. There are $K=k$ or $K=n^2$ real cells. Let $\chi=1$ if the two additional arrays for the choice are installed, and zero otherwise. Each array uses $P$ stacks of $BV$ sites. Thus $N=(G_*+2\chi)PBV$. The launch count is $(2^{b_{\rm reg}}L)^K$ even with the input installed. Since $W=g m^d$ and $P=\ell^d$, multiplying and dividing by the number $G_* W H_0$ of available cell positions gives the identity
\begin{equation}\label{eq:dense}
 \frac{K\kappa}{N\log_2 q}
 =\frac{K}{G_*WH_0}\,
  \frac{G_*}{G_*+2\chi}\,
  \frac{g\kappa}{c_g}\,
  \frac{H_0c_g}{w}\,
  \left(\frac{m}{\ell}\right)^d
  \frac{w}{BV\log_2 q}.
\end{equation}
In particular the ratio of groups to modules is $m^d/P$. Contact size $r$ enters the processor estimate, independently of this code rate.

The first factor is at most one and at least $(1+2WH_0/k)^{-1}$ on the ring. On the square its lower bound is $[(1+2W/n)(1+2H_0/n)]^{-1}$. These are the two even roundings, including unused cells in the last groups. Since $W,H_0$ grow at most polylogarithmically, the first two factors tend to one. The next three are bounded below by
\[
 (1+1/(g\kappa))^{-1},\qquad
 1-10\varepsilon-c_g/w,\qquad 1-\varepsilon,
\]
respectively. For $L=1$ the packing factor $g\kappa/c_g$ equals one exactly. Choose $g$ large and $\varepsilon$ small so the product of the limiting lower bounds times $R+e$ exceeds $R$. Take $d$ before choosing the line code distances as in \cref{sec:line}. The last factor exceeds $R+e$ for sufficiently large hardware as in \cref{sec:contract}, and $w\to\infty$ with size. Thus even the charged design has lower density at least $R$.

\section{Maintenance between full sweeps}\label{sec:renew}

A background controller always runs. The separate foreground controller has one possible waiting place per entire logical layer. When enabled it executes a bounded sweep of all the rows in one block. Foreground and background use the same module as in the final instruction convention of the pulse lemma in \cref{sec:pulse}. Reserve disjoint short fields, controller copies, and buses with short payloads. Every fast line processor keeps running at every healthy step. Use separate copies for concurrent tasks.

\subsection{What the background does}

Maintain a replicated short inhibit bit, a replicated selector value and the readiness fields described below. These commands use the majority and override rules of \cref{lem:pulse}. A background period visits each raw and check lane and each long-lived exterior lane in turn. For a visit it samples permission, copies the one bit per module of the lane into scratch, performs a full identity sweep on the scratch, and writes its own returned position back only when permission was sampled at the beginning and is again present at writeback. Permission means no inhibit. At each visit overwrite the permission latch and capture scratch before use, including the first visit after a change in permission. All workers do the scratch calculation whatever the permission, so a partial permission can change only the final write. Refresh the repeated physical selector from the replicated command in every period, using the same permission rule. Mirror each previously announced exterior lane into its held transmission field with this rule. All long-lived lanes are initialized, including dummy values. We arrange to leave even the unused check bank in a legitimate tensor codeword at the end of a sweep.

One period takes at most $L_b=bp^{O(1)}$ time. To change a record the foreground asserts inhibit, waits longer than two full completed periods after it has settled, and performs the entire row sweep. It also refreshes any exterior transmission fields it changes. It leaves inhibit in effect through a further full guard after every true write has finished, then releases it, waits long enough for at least two full permitted periods, and only then completes its exterior announcement. At the next wait maintenance is enabled. No computation ever stalls in the inhibited portion of a sweep.

Choose the foreground pulse separation longer than $100L_b$ and all necessary routing, publication, lookback and override guards. These timers remain $bp^{O(1)}$ in physical time. As in \cref{sec:pulse}, the within-band command spread and the remote stable-bit lag used in readiness do not grow with this last enlargement of the pulse separation. A sweep including all guards after readiness takes $L_f=bp^{O(1)}$, with $p^{O(1)}$ pulses. A foreground visit to the waiting label that is not the designated wait has readiness identically true. The prescribed loops can use fixed extra empty pulses for alignment.

\subsection{Why a late write cannot accumulate damage}

On a bounded interval with all needed padding there are at most $Fp^{O(1)}$ exceptional modules including route and instruction exceptions. This holds even inside a very long wait by using sliding intervals of length $O(L_f)$ and the parked pieces of the pulse lemma. Each ordinary waiting piece takes at least $b$ time except for the last incomplete one. Include errors anywhere in a module if it can write an arbitrary address. For real arithmetic also include the errors from \cref{sec:line}.

Consider one lane whose correct value is unchanged through a permitted pass. The input has the old residual errors plus fresh ones. Use the full identity sweep bound. The output has only the fresh bound regardless of the entering count below its threshold. At a position outside the union of old, new and currently damaged sets the in-place correction writes exactly the same value. Hence even the transient error union for this visit is small. This argument applies to all lanes, with a polynomial union in $p$, and starts again from a fresh bound after each visit. The controller need never remember the number of past visits.

Any older permitted visit at inhibition is finished before the first foreground data write. A visit started in the stable inhibited period has no permission for any final write except at charged positions. At release, a visit with permission even at part of the ordinary population has its entire relevant capture on the settled new data, by the guard. A partially written correction can retain old correct positions or insert new correct ones. All departures from these are within the union of old, new and active exceptions. Two complete permitted periods restore the fresh bound. The selector and the exterior copies have the analogous property by direct rewriting from a held correct word. In a period meeting the release transition they refer to the same selector and to the same settled exterior values as at the end of the foreground sweep.

Inside a sweep, there are no indefinite waits. The union of storage disturbances, erroneous instructions, interrupted arithmetic and bad transfers over that entire interval costs $Fp^{O(1)}$ positions by the bounded-piece rule, with an identity sweep between pieces and bounded initial residuals. Importantly, an entire pass over all rows will use the previous state's only copy, so the argument must also cover inactive bits during changes. This is done in \cref{sec:write}. Taking the budgets in order, first choose fixed programs and $d$, then the required stack height powers and timers, then $A$ exceeding the powers of $p$ in every position count by ten. A first violation of any of the distance or small-exception conditions is excluded by these same bounds from the prior completed windows and current prefixes. This choice is compatible with the common event of \cref{sec:contract}.

\section{Publication with one raw record}\label{sec:write}

A record transition affects a fixed bounded number $c$ of raw lanes. It can change all $m^d$ logical positions of each of them. Their replacements have already been computed by the protected operations of \cref{sec:line}. Declare one of the two check banks current. Keep a short common selector in the controller, mirrored in the additional repeated data positions. In the proof below a guard always dominates a complete instruction band, any pending data request, and both sides of a literal observation window. Longer guards for controller changes are included.

\begin{enumerate}
\item Hold the raw record and its current bank. Obtain the other bank from the proposed new record, using the replacement lanes on the changed addresses. Compute a check bit by address scans of one module's encoded positions. Use the small generator algorithm of \cref{sec:layout}. Each position is computed at its own module. Write the entire bank with unconditional writes. Do not change the selector.
\item After settling, write just the changed raw lanes in place from their replacement buffers. Guard until all those writes have settled. Both banks are still present. Arbitrary partial or delayed writes within the prescribed operation are harmless for observation.
\item Switch the selector by a protected command and mirror it serially throughout the reserved repeated positions. Leave both banks unchanged through that process and a full guard. Once settled, use the new state as current. The former bank may now be used for the following transition.
\end{enumerate}

The inactive bank at the end is a legitimate code on the old record's check lanes. No equation with the \emph{current} raw record is needed of it at this point. When a dummy operation is needed, use an identity change representing the same logical cut at both selectors.

\begin{lemma}[Two possible decodings]\label{lem:twosides}
The literal reader can use one global majority of the repeated selector bits, followed by the within-module decoder of $I$ and the across-module decoders of the lanes. At every time the result is the old or new record. It cannot select the new one before the computation and its raw write, or select the old one once the guard following the selector switch is over. This conclusion holds uniformly over arbitrary old or new data at the changing addresses, including configurations that equal neither codeword.
\end{lemma}
\begin{proof}
Use the union of the $Fp^{O(1)}=o(P)$ exceptional module positions for the bounded transaction, with both observation margins. This includes the old and new arithmetic output discrepancies in all its lanes. Forming each check bit at its own module adds no new spatial spread, even if one input position participates in every local check. Outside this union each check bank is correct when its observation is permitted. Stable repeated positions have at most $\eta w$ errors per module. Away from a selector switch these cannot overturn the majority since $\eta<\varepsilon/10$. The band of possible fluctuations includes both $10T_0$ margins.

During installation of the inactive bank the old bank and old raw record are stable. During the raw writes the old bank remains correct. In comparing the observed raw positions with the old record, discard \emph{all} $c$ possibly changing addresses. The received word including the old checks then has at most $\eta w+c<\delta_1 w$ errors. During the selector switch either bank may be selected. The raw state differs from either target on at most the same $c$ addresses, before literal errors. The within-module decoder therefore recovers the target of the selected bank, even when the raw record has already moved entirely to the new version. This argument requires both banks to refer to the same unchanged addresses. The ordering of the writes enforces that condition. After the final guard the selector has a stable majority for the new bank. The observation bands for successive changes of this block's selector are disjoint. The majority is taken separately in each block. Neighboring blocks can choose different versions during overlapping writes, which is why \cref{sec:ring} keeps old boundary values.

After this common bank choice only $o(P)$ entire modules can give arbitrary outputs. The identity sweep on each lane with no fresh faults corrects all of them, by \cref{sec:line}. All local ties and off-promise states can use fixed defaults. This gives the stated instantaneous reader. During maintenance the union bound on transient positions from \cref{sec:renew} gives the same result for the unique current record.
\end{proof}

\paragraph{The internal consumer.}
At no point does the apparatus ask for that literal read. It uses the stored raw lanes and working replacements with the physical passes and arithmetic. During setup for a change the old lanes are still intact apart from the small position budget. Subsequent operands from a changed lane are used only after the full guard. The ill-defined interior of the raw write is never a required operand. At the next change, a partial corruption of an earlier operand still counts against the arithmetic bound and is renewed as described above. Thus the publication procedure handles the external read simultaneously with actual internal use.

All scans over $w$ addresses, construction of generator bits and fixed short Boolean programs cost $p^{O(1)}$ slow operations per transition. Bounded-degree arithmetic on module index and loop lengths uses the short work of \cref{sec:contract}. The waits required for a short repeated calculation are already included in its pulse delays. No row-sized raw scratch at a single physical site has been assumed.
\section{A choice made after commitment}\label{sec:late}

We give the input contract, the noisy receiver, and the cost of keeping the receiver from firing on its own. The base autonomous computation does not require any postlaunch input. In this experiment use exactly the same pre-choice program for both continuations. At $h_*=\lfloor k/2\rfloor$ each block finishes its normal validation and announcement and waits for a protected choice, in addition to its ordinary readiness conditions. Take a deterministic interval after the proven upper bound for this pause, with extra guard time. The algorithm has no access to this time. At that point we may inspect the settled midstate on a separate run. In the continuing run the same stored state is consumed by the physical arithmetic. On the first resumed layer use $p_i$ for choice zero and a fixed target Toffoli composed after $p_i$ for choice one. Thereafter use the original instructions and shifted feedback. Keep a branch field with the subsequent states.

Use an exterior column of $P$ source stacks with the paired sites of \cref{sec:receive}. At a deterministic bottom slot boundary $\tau$ after the pause, deposit one copy on each of the $PBV$ paired sites. In the next argument time is in bottom units. The lower bound on the required number of input sites below uses physical time.

\subsection{How a short input survives until it is sampled}

Put three pairs of side latches on each source site, all reset by the same whole-site event. A valid arrival sets all three latches of the chosen rail at that site. The following transducer is included in the module step circuits. It is needed because an unmaintained bottom flag need not survive until an ordinary root query. Treat one rail at a time. A pulse means a placement for that rail only. The other rail sees no pulse, since neither the trail rule nor the force logic transfers a one between the alternatives. No independence among copies or rails is assumed. At level $s$ expose a sample at each ordinary step. The step may request a force to zero or one, or no force. At the bottom the sample is taken at Query and a force acts at Arm, as in \cref{sec:receive}. 
   
Use the following promises on a good stretch.
\begin{enumerate}
 \item From an initialized zero with no pulse and no force to one, samples are zero.
 \item After an explicit force to a bit with no pulse in the preceding $4T_s$, subsequent samples equal that bit until another interfering pulse or conflicting force. The sample on a conflicting force step precedes that force.
 \item For a pulse at $\tau$, assume goodness from $\tau-4T_s$ through $\tau+4T_s$ with no opposing force there. From $\tau+4T_s$ the samples equal one until a conflicting force, including the sample on that step.
\end{enumerate}
The guarantees apply from actual launch or within the indicated good history. A transition sample elsewhere can be arbitrary. It still has to give a common response for the work simulation.

Represent each parent rail on the worker latches of its children, omitting the pilot. After restoration, capture each child's sample in a guarded phase. Use the agreement of \cref{sec:tower} for each offered bit before taking their majority for the ordinary common step sample. Compute and hold the force command for the parent like any other output. Before the marker, use 32 groups of worker indices as equal as possible. For \emph{each} group perform a fresh capture and row broadcast of all child samples. Each worker computes its own majority. Members of the group alone force their own rail on a guarded assignment. They use the parent's held explicit command when present, otherwise the fresh majority. Blank intervals of more than $40T_s$ separate every group's last possible force from the next group's first possible sampling, including across traversals. Use the guard cores already proved. Repeated assignments use the same held bit. In all other labels send no force. The extra sample wires and outputs are a constant addition, with polynomially many guarded instructions. A worker's own issued force as part of the level above and its receipt of a command implemented by its descendants are distinct roles of the same step construction.

To verify the induction let $T'=T_s$, $U'=T_{s+1}$. Use the common omission budget for adjacent traversals. With no pulse, a strict honest majority persists through each group. A full pass explicitly restores all ordinary worker latches, so the argument renews across changes in omissions. An explicit parent force without a pulse for $4U'$ causes all ordinary workers to receive that force with the child lookback, since the procedure is within $U'/10$ of the marker. All subsequent captures precede their own traversal's forces.

In the pulse case at most one group procedure intersects $[\tau-4T',\tau+4T']$, counting its whole span from first ordinary sample through last possible repeated write. Discard that group and the common omissions on the local traversals. Every other unomitted child has a good pulse with no opposing force in the uncertainty interval. Since $\lceil n_s/32\rceil+f_s<n_s/2$, a majority reports one after $\tau+4T'$ until an opposing force. Each later fresh capture must therefore write one unless explicitly instructed otherwise. All relevant markers up to a complete fresh pass are inside the promised parent interval, by the $U'/10$ bound. The full pass restores also the possibly stale group. By $\tau+4U'$ the ordinary samples are correct, and force persistence continues the induction. A single simultaneous refresh from a stale initial capture would fail this proof.

\subsection{Limiting false reports over the whole run}

Use $a,T,\rho_{\rm step}$ for the module parameters of \cref{sec:bus}. At the root of each source stack force one pair of rails to zero every $K_0=\lceil200T/a\rceil+10$ own steps, cycling through the three pairs. This explicit command is available even at the root. Use a continuously advancing normalized counter modulo $3K_0$. Poll all pairs each step. When at least two copies of exactly one rail report one, and no lock is set, issue one packet of that choice bearing this source's fixed address. Lock out further emissions for $8K_0$ steps, with an unconditional decrement and normalization. The lock has no effect on movement of a packet once issued.

After any $(12K_0+10)T$ of healthy running without pulse, all latches have been cleared and no old lock remains. A previously damaged source can cause at most one spurious fresh emission before cleanup, in addition to its bounded stale queue contents. At the actual input, for a source healthy with this padding on both sides, at most one pair receives a force within $4T$ on either side of the pulse. The other two report the chosen bit by $\tau+4T$. The opposite rail remains zero. A genuine emission therefore occurs by $\tau+5T$ unless one has already occurred after onset. All rails clear before the lock expires. This proves both bounded false insertions per disruption and one correct vote per undamaged source. No single stack is presumed to have survived the full wait.

Continue the source line through a fixed Hamiltonian path on the $P$ modules in the corner block. Use one independent directed lane on this path of length $l_c=2P$, with the fixed turns along ordinary mesh edges. Each source addresses its own distinct destination in the block, with one possible vote there. The exposed line meets the corner's free vertical terminal. Along this column place the paired input sites on an adjacent parallel line outside the main slab.

Apply the proof of \cref{lem:bus} with periodic injections replaced by these emissions. Within any $100l_c$ bins there are at most $P$ genuine injections, plus $O((1+\rho_{\rm step}^2)F)$ affected or spurious packets on the entire path with padding for source cleanup. A genuine emission replaced before forwarding requires damage or an extra local emission, also charged. The height proof gives the same $102l_c H_c$ residence bound since $(1+\rho_{\rm step}^2)F=o(P)$. In particular a brief failure at the one shared crossing does not become a trusted broadcast to all destinations. No genuine vote is multiplied by that path.

Each destination stores a vote with a timer $K_c$, normalized and decreased on every step, expiring to absent. Allow an analysis delay
\[
             \Delta_c= 300l_c H_c+(30K_0+40)T+2L_0 .
\]
Here $L_0$ is the voting lag of \cref{sec:pulse}. A nonblank candidate before the pulse must come from an affected destination, a stale timer following damage or a spurious packet in the preceding $K_cT$ with path and cleanup padding. There are $o(P)$ such sources on each needed lookback. After the pulse all but $o(P)$ destinations have the chosen value within the displayed delay, including the voting lag. This is an assertion on bounded sliding windows, not a union of all erroneous destinations from launch.

Use a dedicated pulse controller of \cref{sec:pulse} in the corner block, initialized waiting for the OR of the two separately filtered one-hot vote bits. Until placement both are absent off the clock exceptions. Even if the first nonblank report occurs at onset, an ordinary timer cannot finish label zero within $\Delta_c$, by the choice of $U_*$ and $D$ in \cref{sec:pulse}. Hence the label-one sample is after the full settling interval. For this controller give the readiness test uncertainty $\Delta_c$ and choose its timer and upper passage bound $L_{*,c}$ accordingly. Now take $K_c a>20(\Delta_c+L_{*,c})$. This order is noncircular. All these quantities and the padded observation windows are polynomial in $P$. The candidate is held through the enabled cycle. On label one use the separately filtered chosen rail, and on label two publish a common permanent one-hot choice. Enter a terminal park with continued maintenance. The permanent flag has an ordinary publication width $Z$ independent of the long input delay. This third clock uses work and communications only.

The $W$ used by the ordinary clock covers its own continuous voting lanes. The long one-time path is accounted for in $\Delta_c$ only. Enlarging every computation pulse to the lag of that path would spoil the per-layer time estimate. For any needed indicator lookback start the disruption budget at least a candidate lifetime $K_cT$, a full path drain $102l_c H_c$, a source cleanup $(12K_0+10)T$ and the ladder lookback earlier, adding the link normalization padding. Preexisting arbitrary packets have then drained or incurred a charge, and every wrong unexpired report or missing ordinary vote can be charged to one of the bounded incidents on this expanded window. This gives a common $o(P)$ exceptional set on the required lookback even through an arbitrarily long wait.

At the other blocks use a one-time parked controller receiving the permanent bit and presence from the clockwise predecessor, with $\Delta=Z+L_0$. Publish likewise and hold forever. The main controller requires this block's permanent presence at the designated midpoint wait. Its first post-wait instructions obtain the filtered bit. The bounds on waiting use pre-step histories as before, and no bit is withdrawn on resume. Other neighbors may still be parked, but they continue to hold their generation $h_*$ and its boundary fields. The extra time is at most a polynomial in $P$ for the one-time collection plus $O(G L_f)$ for a single circulation. The bounds are combined with the sweep time in \cref{sec:ring}.

\subsection{Why the input charge cannot be omitted}\label{sec:portlower}

Fix the pre-choice state so that the two alternatives yield different words. This is possible by reversibility and a nontrivial Toffoli. Subsequent common reversible steps preserve the distinction. A fair independent choice must be distinguishable at the final checkpoint. First suppose the only channel to the observed system is through proposals with a common deterministic Poisson envelope of integrated intensity $\Lambda$. In particular the observer in this test has no separate access to the input. With probability $e^{-\Lambda}$ there is no such proposal. Couple the two worlds on this event. An error target $\epsilon$ forces
\[
                        \Lambda\ge\log(1/(2\epsilon)).
\]
Even if a new state can be deposited directly on $m$ sites, suppose the exterior is coupled identically for the two alternatives and there is no further supply. For $u>0$ before a required read force no nonreset incident proposals on those sites and at least one reset on each in the next $u$ time units. Couple all exterior and subsequent randomness. This gives
\[
                        \epsilon\ge\tfrac12\exp[-(Ju-\log(1-e^{-\gamma u}))m].
\]
This permits correlations with the initial state. A bare, vulnerable one-shot sensor cannot suffice with vanishing error. For polynomially small error the lower bound is logarithmic. The construction uses $(\log k)(\log\log k)^{O(1)}$ placements. We do not include manufacturing an encoded packet from a single unprotected, previously forgotten physical bit as an input operation.
\section{The ring, its boundary data and its one later input}\label{sec:ring}

\subsection{Rows and outgoing values}

Write $O_i(h)$ for the three outputs at site $i$ after collision $h$ and before motion. Use the inverse shift on the launch registers to define $O_i(0)$. Then
\[
          O_i(h+1)=p_i\big(O_{i+1,L}(h),O_{i,S}(h),O_{i-1,R}(h)\big).
\]
The inverse shift and motion are fixed wirings. One optional layer applies the extra output permutation specified in \cref{sec:task}.

A block starts a sweep at generation $h$, having obtained generation $h$ from each neighbor, and visits its rows from left to right. It retains each instruction index in the protected record when $L>1$. The raw output at a cell is the one for the number of collisions already committed there. The following additional fields fit a constant number of lanes.
\begin{itemize}
\item Absolute layer count, row prefix, required constants, and bit indicating the selected branch once used.
\item For each exterior direction four slots, indexed modulo four, with the outgoing values at that boundary. In particular the old outward value is still present when its last use can be across the cut.
\item One carry with the old rightward output at the last position of the last completed row of this sweep when a row remains.
\end{itemize}
At the first position of a row the right-moving input from the left comes from the carry, or from the captured neighbor if this is the first row. At the last position the left-moving input from the right is still in the following row, or comes from the other neighbor at the block end. The first row of each sweep bypasses the previous carry, including on resumption after a long wait. Each later row uses a carry freshly installed by its predecessor. The remaining shifts are within the row. Inside a group of $g$ cells use the register positions of that group, and at its edge shift by one group using the base-$m$ digit operations. Apply the fixed lookup on the packed programs by the protected Boolean operations, including all needed masks for padding. No real cell in the last padded row reads fictitious data.

Compute the replacement lanes of the row and the new carry, and install any exterior updates into their next slots. Publish these, the counts and the prefix together as one transition. The old rightward value is saved \emph{before} it can be overwritten. The prefix for the last row wraps to zero with an increment of the layer count. Execute a fixed number of dummy operations if a block needs fewer scheduled rows. The bit cost of a row in one module is at most $c_g$ and that of all other changed lanes is bounded. Hence this is within \cref{lem:twosides}. All counts and comparisons including the final stop and intermediate pause are actually computed in the coded array. Only short replicated decision bits obtained by projection to repetition and filtering are used as commands. The count need not fit any single module's work area.

\paragraph{Compiling a library.}
In detail, use one logical lane per bit of the grouped word, so each group occupies the same logical position on all these lanes. After alignment of the moving registers, the operation at a group is a fixed Boolean circuit. It expands the base-$L$ index, evaluates the $g$ selected permutations on the incoming tuples, and passes the index through unchanged. Assign unused binary indices any fixed interpretation. For $L=1$ delete the instruction lanes, the expansion and the selection. In the resumed layer compose the extra gate on the actual outputs, whether or not the composite belongs to the library. The entire circuit is independent of the size. Apply XOR and the protected multiplication of \cref{sec:line} gate by gate. For an incomplete row the length determines a prefix mask and at most one exceptional group, whose valid positions are selected by within-group masks. Insert the true exterior operand at the last real position before evaluation and reset dummy positions afterwards.

Only a constant number of temporary lanes is needed, with constants allowed to depend on $g$, widths and library. Scratch for a gate is reused across rows. Each data row replaces at most $c_g$ lanes regardless of the number of instructions available. The two check banks, publication selector and maintenance visits of \cref{sec:layout,sec:renew} are sized for the new record. In particular the publication selector is a version bit, distinct from the protected instruction. Padding the circuit to a common schedule leaves all timing and exception estimates uniform over launch indices. Illegal decodings at exceptional positions are charged as arbitrary errors in the same passes. The continuation still uses the independent receiver of \cref{sec:late}. Even with shorter indices the number of rows is at most $w=p^{O(1)}$. Each row takes $p^{O(1)}$ slow instructions, each of duration $bp^{O(1)}$. The number of boundary registers per real cell is unchanged. Thus the constants may depend on the library, but the same order of deadline applies.

\subsection{Neighbor agreement}

Use the wait and announcement procedure of \cref{lem:pulse}. A boundary slot can be kept as a protected lane with the needed value at one logical position. Hold a copy of its \emph{encoded} array in outgoing work refreshed during maintenance. Transfer each module's position by a line permutation on the two incident blocks. Capture a held array and correct it by a full identity sweep before extraction. A stable field may have $Fp^{O(1)}$ sender, transport and capture exceptions over any of the needed lookbacks. The proof of \cref{sec:line} allows this combined set. The slot for $h$ is not overwritten when forming $h+1$. Finish new exterior arrays, guard, and allow full transport lag before the announcement. At launch establish all required fields for $h=0$.

For announced count $c'$ maintain four separate common bits
\[
                 B_j(c')=\mathbf 1\{c'\equiv j\text{ or }j+1\bmod4\}.
\]
They have their own stable transport and filters. Treat the earliest allowed publication of the new bits as the announcement event. The block at $h$ waits for both filtered $B_{h\bmod4}$, and the additional branch condition if needed, before starting a sweep. The unchanged bit at an announcement has no gap. Keep the local residue, pause and stop flags in the replicated command. Initialize them at zero count, advance the residue once per completed sweep and compute pause and stop by equality in the coded lanes. Publish the readiness inputs before entering the wait, with a full filter guard. Keep the predicate enabled through entry to label one, before changing any local test. For all other cycles use unconditional readiness. The wait logic never compares pieces of an asynchronously updated binary integer.

Here is the timing induction. Initially all counts are zero. Immediately after reaching $h$, a neighbor can be at $h-1,h$ or $h+1$ by the induction. It could reach $h$ during our guard. The previously required $h-1$ and the separation between the last announcement, first new test and neighboring announcements exclude any stale true packet from the preceding residue cycle. More explicitly, at $h-1$ the bit required for $h$ was already false at $h-2$, and its previous true value ended at the passage to $h-2$. The guarded intervals and remote filter lag of \cref{lem:pulse} separate these passages, including the first test after a local increment. At the start use the specified initialized history. The bit first becomes available at the neighbor's $h$ event and then stays true through $h+1$. That neighbor cannot reach $h+2$ before our $h+1$ event. Thus the conjunction has exactly the readiness behavior of the pulse lemma, with uncertainty at most one command publication width plus one remote filter lag from the latest enabling event. A simultaneous violation would require an earlier premature enable, since a sweep takes strictly positive time. Adjacent announced counts therefore differ by at most one. The generation-$h$ exterior values are stable throughout the actual needed captures. Work while a neighbor proceeds uses only those protected inputs.

\subsection{The actual cut}

While a block is partway through a sweep $h\to h+1$, every adjacent block has completed at least $h$. A neighbor could already have announced $h+1$, but cannot start $h+2$ before this block has completed $h+1$ and announced. Inside the block each new row uses the still correct layer-$h$ inputs. At every instant the decoder of \cref{lem:twosides} supplies a row prefix and the corresponding outputs. Across an edge joining sites whose counts coincide, their latest available outputs give the two crossing inputs. Across an edge with one endpoint one step ahead, the direction from that endpoint has both its previous and latest values live, and the reverse direction has no unconsumed value. Internally the old output is in the carry, externally in the retained slot. The stationary wire always comes from its own latest output. At the final cut apply the specified fixed shift. Every crossing edge of this acyclic computation is thereby furnished directly.

Let $D_i(t)$ be the decoded count and $C_i(t)=\max_{0\le u\le t}D_i(u)$. This maximum is a path label, adapted to the actual history of physical states. It is never supplied to the decoder. The guards imply $D_i(t)\le C_i(t)\le D_i(t)+1$. Each first crossing occurs after the actual arithmetic and before the next use, with all dependencies present and all earlier rows of the sweep settled. It records exactly one collision per logical count. Settled midpoints and terminal states agree with that record. In particular a successful trajectory has all $k^2$ collisions physically computed and readably connected.

\subsection{Clock time and the optional choice}

If $t_h$ is the latest announcement of generation $h$, all blocks needing it are already enabled or become enabled after the guaranteed lags. Thus $t_{h+1}-t_h\le O(L_f)$ except for the designated pause. This uses a maximum over blocks, not a serial traversal at every generation. A block retains and renews the final state on entry to the final wait.

For the optional continuation use \cref{sec:late}. Write $G$ for the number of blocks as in \cref{sec:layout}. Source and paired sites together cost $2PBV=o(k)$. Before supply the deterministic midpoint bound and a guard fit $O(kL_f)$. After supply allow $P^{O(1)}+O(GL_f)$ for collection and propagation. All these operations run concurrently with waiting maintenance.

The physical deadline is therefore $O(k b p^{O(1)})$ as claimed, including the conversion of the bottom time unit. The extra read margins fit the common event. This and \eqref{eq:dense} prove \cref{prop:test} for the ring.

\section{Four moving directions on a square}\label{sec:square}

Take an $n$-by-$n$ periodic square with four moving registers and one stationary register. Use the prescribed fixed widths and $n$ full steps. The library may again contain every permutation. Write $\kappa_2=b_{\rm reg}+\log_2 L$. Use the same grouped circuit on five aligned operands, with the very same convention for the Toffoli gate in the first layer after the optional pause.

Use the same storage with $\kappa_2$ replacing $\kappa$, horizontal rows of at most $W$ logical sites, and at most $H_0$ rows in a block. Partition the two axes into the least even counts $G_x,G_y$ at least $n/W,n/H_0$ respectively, each time using lengths differing by at most one. Each rectangle has $(1-o(1))WH_0$ real sites and all widths align in a column, all heights in a row of rectangles. A block is a cube of modules. Use $G_x,G_y$ blocks in a slab with one block in the vertical direction. Fold the cycles of lengths $G_x b$ and $G_y b$ \emph{at module resolution} independently by the even-odd construction of \cref{sec:layout}. Each required lateral edge then still has length at most two. The four sets of cross-boundary permutations operate on disjoint ports or separately held fields. The marked test neighborhoods have bounded size. Recompute $c_g$ for the five registers and the chosen library. This gives \eqref{eq:dense} with the new information count.

There is now almost an entire row of outgoing data to send at a boundary. We specify how that cost is paid.
\begin{itemize}
\item A north or south side has at most $W$ outgoing symbols. It fits a fixed number of lanes by grouping $g$ adjacent positions. An east or west side has at most $H_0$ symbols, which also fit since $H_0=p^{O(1)}=o(m^d)$. Use its row number as its lane index within the logical message. Pad sides with fixed zeros. Keep the four-residue slots for each side, initialized and maintained as in the ring.
\item Transfer \emph{all} their encoded positions between corresponding modules of the two blocks by the $2b$ line permutations. Each module has only a constant number of boundary bits to hold per slot. An advancing block captures the needed four incoming sides after the same guarded testing procedure with four conjuncts. Restore them with the identity sweep, and hold them on temporary lanes through the local sweep with bounded-interval renewals. This includes bad old or new captures on $Fp^{O(1)}$ modules.
\item Within the block process one whole horizontal row at a time from top to bottom. For the row below the frontier, keep the old downward array of the last completed row as the carry. The inputs from above come from that array or the exterior capture. Inputs from below are still present in their own unprocessed row, or in the opposite capture. Left and right motion within a row is a grouped shift with supplied endpoints. The new carry and any new outward values are computed before the row transition. Each horizontal side needs one new entry per row. At the start of a side fill a new generation slot with zeros except for the first entry, and at subsequent changes use a projection and insertion at the appropriate row number. These operations are on a fixed number of lanes.
\end{itemize}

Publish the row, carry, affected exterior slots and count together. The old downward output and the previous and current exterior slots supply all live edges by the same count test as for the ring. No older horizontal carry within a row is needed because the row moves as a unit. The constant $c$ in the publication proof is larger but fixed. Four directional tests have the same bounded transition interval from the last enabling event. Thus the same latest-announcement proof charges $O(n L_f)$ time. It does not use a serial scan of $W$ positions through one port.

For the optional choice, place the same input line above the first block of one row of blocks. Pass the permanent choice along this row, then down the columns starting at the informed row. Use a directed path in each case and independent held controller fields. Every block except the first has one assigned predecessor, so the guarded publication argument applies unchanged. The propagation time is $O((G_x+G_y)L_f)$, within the deadline. The extra sites and input charges are $o(n^2)$. This proves the square assertion.

\paragraph{Which feature transfers.}
The common resource is a cut with few long-lived lanes of crossing data relative to the number of processed rows. The raw tensor need only support a bounded number of such lane changes in one publication. One can spend long-distance communication and a temporary low-rate representation for each affected lane without reserving a full second generation of the machine. This says nothing yet about a graph whose successive cuts force a nonvanishing fraction of the data into additional long-lived lanes, or about eliminating the growing duration of an axis exchange.

For both geometries the inputs to each circuit are the retained, shifted outputs, including the boundary captures. Instruction lanes, when present, are ordinary protected lanes at every cut. With one rule the decoder supplies the publicly known instruction without reading a lane. The tests on clocks, marks, coding coefficients and delivery already cover every possible content, throughout the deadline and for both continuations. There is no union bound over programs or over launches. This completes the construction for \cref{cor:library}.

This proves all four implementations in \cref{prop:test}. The comparisons of \cref{sec:law} now give \cref{th:law}.
\clearpage
\begingroup
\small\raggedright

\endgroup

\begin{thebibliography}{99}
\phantomsection\addcontentsline{toc}{section}{References}
\bibitem{gacs86} P. G\'acs. \href{https://www.cs.bu.edu/faculty/gacs/papers/GacsReliableCA86.pdf}{Reliable computation with cellular automata}. J. Comput. System Sci. 32 (1986), 15--78.
\bibitem{gacs} P. G\'acs. \href{https://arxiv.org/abs/math/0003117}{Reliable cellular automata with self-organization}. J. Stat. Phys. 103 (2001), 45--267. Theorem numbers refer to arXiv:math/0003117.
\bibitem{gr} P. G\'acs and J. Reif. \href{https://cs-web.bu.edu/faculty/gacs/papers/Gacs-Reif88.pdf}{A simple three-dimensional real-time reliable cellular array}. J. Comput. System Sci. 36 (1988), 125--147.
\bibitem{mccann} M. McCann and N. Pippenger. \href{https://arxiv.org/abs/0709.0967}{Fault tolerance in cellular automata at high fault rates}. arXiv:0709.0967.
\bibitem{spiel} D. A. Spielman. \href{https://web.mit.edu/6.454/www/papers/focsfault.pdf}{Highly fault-tolerant parallel computation}. FOCS (1996).
\bibitem{rsavage} E. Rachlin and J. E. Savage. \href{https://cs.brown.edu/people/erachlin/papers/isit2008.pdf}{A framework for coded computation}. ISIT (2008).
\bibitem{abgnv} A. Anshu, N. P. Breuckmann, L. Golowich, Q. T. Nguyen and U. Vazirani. \href{https://arxiv.org/abs/2608.16860}{Classical adversarial fault-tolerance and PCPs}. arXiv:2608.16860.
\bibitem{expander} S. K. Chilappagari and B. Vasi\'c. \href{https://arxiv.org/abs/0705.0044}{Reliable memories built from unreliable components based on expander graphs}. arXiv:0705.0044.
\bibitem{dimakis} A. G. Dimakis, P. B. Godfrey, Y. Wu, M. J. Wainwright and K. Ramchandran. \href{https://arxiv.org/abs/0803.0632}{Network coding for distributed storage systems}. IEEE Trans. Inform. Theory 56 (2010), 4539--4551.
\bibitem{elishco} O. Elishco and A. Barg. \href{https://arxiv.org/abs/1908.09900}{Capacity of dynamical storage systems}. arXiv:1908.09900.
\bibitem{luby} M. Luby. \href{https://arxiv.org/abs/2002.07904}{Repair rate lower bounds for distributed storage}. arXiv:2002.07904.
\bibitem{tanabe} K. Tanabe. \href{https://arxiv.org/abs/2611.35518}{Thermodynamic limits of information storage under persistent noise}. arXiv:2611.35518.
\bibitem{es} W. Evans and L. J. Schulman. \href{https://users.cms.caltech.edu/~schulman/Papers/evansS99.pdf}{Signal propagation and noisy circuits}. IEEE Trans. Inform. Theory 45 (1999), 2367--2373.
\bibitem{pw} Y. Polyanskiy and Y. Wu. \href{https://arxiv.org/abs/1508.06025}{Strong data-processing inequalities for channels and Bayesian networks}. arXiv:1508.06025.
\bibitem{gp} Y. Gu and Y. Polyanskiy. \href{https://arxiv.org/abs/2005.05444}{Non-linear Log-Sobolev inequalities for the Potts semigroup and applications to reconstruction problems}. arXiv:2005.05444.
\bibitem{marton} K. Marton. \href{https://doi.org/10.1109/TIT.1986.1057176}{A simple proof of the blowing-up lemma}. IEEE Trans. Inform. Theory 32 (1986), 445--446.
\bibitem{kk} O. Kosut and J. Kliewer. \href{https://arxiv.org/abs/1706.08172}{Strong converses are just edge removal properties}. arXiv:1706.08172.
\bibitem{ff} L. R. Ford, Jr. and D. R. Fulkerson. \href{https://doi.org/10.4153/CJM-1956-045-5}{Maximal flow through a network}. Canad. J. Math. 8 (1956), 399--404.
\bibitem{ho} T. Ho, M. M\'edard, R. Koetter, D. R. Karger, M. Effros, J. Shi and B. Leong. \href{https://www.comp.nus.edu.sg/~bleong/publications/itrandom-final.pdf}{A random linear network coding approach to multicast}. IEEE Trans. Inform. Theory 52 (2006), 4413--4430.
\bibitem{haeupler} B. Haeupler. \href{https://arxiv.org/abs/1010.0558}{Analyzing network coding gossip made easy}. arXiv:1010.0558.
\bibitem{finite} B. Haeupler and M. M\'edard. \href{https://arxiv.org/abs/1102.3204}{One packet suffices --- highly efficient packetized network coding with finite memory}. arXiv:1102.3204.
\bibitem{packet} B. Haeupler, M. Kim and M. M\'edard. \href{https://arxiv.org/abs/1102.3569}{Optimality of network coding in packet networks}. arXiv:1102.3569.
\bibitem{local} E. Cs\'oka and A. Pongr\'acz. \href{https://arxiv.org/abs/1005.0513}{Local algorithms for the maximum flow and minimum cut in bounded-degree networks}. arXiv:1005.0513.
\bibitem{prox} A. Nemirovski. \href{https://doi.org/10.1137/S1052623403425629}{Prox-method with rate of convergence $O(1/t)$ for variational inequalities with Lipschitz continuous monotone operators and smooth convex-concave saddle point problems}. SIAM J. Optim. 15 (2004), 229--251.
\bibitem{phaseking} P. Berman, J. A. Garay and K. J. Perry.
\href{https://doi.org/10.1109/SFCS.1989.63511}{Towards optimal distributed consensus}. FOCS (1989), 410--415.
\bibitem{datalink} S. Dolev, S. Dubois, M. Potop-Butucaru and S. Tixeuil.
\href{https://arxiv.org/abs/1011.3632}{Stabilizing data-link over non-FIFO channels with optimal fault-resilience}. arXiv:1011.3632.
\bibitem{aghp} N. Alon, O. Goldreich, J. H{\aa}stad and R. Peralta.
\href{https://johanhastad.se/almostindep.pdf}{Simple constructions of almost $k$-wise independent random variables}. Author manuscript, 1997.
\bibitem{dppu} C. Dwork, D. Peleg, N. Pippenger and E. Upfal.
\href{https://doi.org/10.1137/0217061}{Fault tolerance in networks of bounded degree}. SIAM J. Comput. 17 (1988), 975--988.
\bibitem{daliot} A. Daliot and D. Dolev. \href{https://arxiv.org/abs/cs/0608092}{Self-stabilizing Byzantine pulse synchronization}. arXiv:cs/0608092.
\bibitem{lenzen} C. Lenzen and J. Rybicki.
\href{https://arxiv.org/abs/1705.06173}{Self-stabilising Byzantine clock synchronisation is almost as easy as consensus}. arXiv:1705.06173.
\bibitem{3dasync} M. Cook, P. G\'acs and E. Winfree. \href{https://www.cs.bu.edu/faculty/gacs/papers/3Dasync.pdf}{Self-stabilizing synchronization in 3 dimensions}. Draft, 2008.

\end{thebibliography}
\end{document}